\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage{microtype,graphicx,xcolor}
\usepackage[labelfont=bf,font=small,labelsep=space]{caption}
\usepackage{fancyhdr,titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{xurl}
\usepackage[unicode,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{18304B}
\definecolor{link}{HTML}{085974}
\definecolor{accent}{HTML}{08675F}
\definecolor{rust}{HTML}{A54728}
\definecolor{pale}{HTML}{EFF5F7}
\newcommand{\PaperTitle}{A Strongly Polynomial Las Vegas Algorithm for Weighted Linear Matroid Intersection over Arbitrary Fields}
\newcommand{\PaperAuthor}{Kazuki Matoya}
\newcommand{\ArtifactURL}{https://github.com/tomabou/WMI_strong_nr32}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
 pdfsubject={Exact combinatorial optimization and formal verification},
 pdfkeywords={weighted matroid intersection, strongly polynomial algorithms, Lean 4, Las Vegas algorithms, matrix multiplication},
 colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\titleformat{\subsubsection}{\normalsize\bfseries}{\thesubsubsection}{0.5em}{}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.65em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\K}{\mathbb K}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\softO}{\widetilde{O}}
\newcommand{\code}[1]{{\small\color{link}\nolinkurl{#1}}}

\newcommand{\E}{\mathbb E}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}

\newcommand{\MSTitle}{A Strongly Polynomial Las Vegas Algorithm for Weighted Linear Matroid Intersection over Arbitrary Fields}
\newcommand{\MSPaperTitle}{A Strongly Polynomial Las Vegas Algorithm for Weighted Linear Matroid Intersection over Arbitrary Fields}
\newcommand{\MSDisplayTitle}{A Strongly Polynomial Las Vegas Algorithm for\\Weighted Linear Matroid Intersection\\over Arbitrary Fields}
\newcommand{\MSShortTitle}{Las Vegas Weighted Linear Matroid Intersection}
\newcommand{\MSRecord}{Hexagon 2612.05444}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.05444}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.05444v2}{v2}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{31 December 2026}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:audit}
\newcommand{\MSProofURL}{https://github.com/tomabou/WMI_strong_nr32/tree/d7cf401f7be6f7259050771471047ce02cb5deed}
\newcommand{\MSProofID}{d7cf401f7be6}
\newcommand{\MSDeclaration}{WLMI.uniform\_rational}
\newcommand{\MSProofFile}{https://github.com/tomabou/WMI_strong_nr32/blob/d7cf401f7be6f7259050771471047ce02cb5deed/WLMI.lean\#L120}
\newcommand{\MSTextWidth}{162.6mm}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
For two matrices with $r$ rows, finding a heaviest common basis takes only $\widetilde O(\sqrt r)$ expected operations per entry, even for arbitrary signed real weights. With $2r$ columns this yields a subcubic bound of $\widetilde O(r^{5/2})$. Given two $r\times n$ matrices over any common field with exact zero tests, our Las Vegas algorithm finds a heaviest common basis of size $r$ or reports infeasibility. It also maximizes weight over all common independent sets and, separately, over those of maximum size. For $n,r>0$, the algorithm uses $O(nr^{3/2}\log^{O(1)}(2r))$ unit-cost arithmetic, comparison and indexing operations in expectation. Every random tape gives exact answers within $O(nr^3)$ operations. Refining price classes removes dependence on weight precision. Lean 4 verifies these guarantees and polynomial intermediate bit lengths for rational data, even in rejected trials.
\end{abstract}
\MSGuide{Table~\ref{tab:comparison} compares models, Section~\ref{sec:bits} treats rational data and Section~\ref{sec:audit} gives the formal scope.}

\section{Introduction}\label{sec:intro}
How much work beyond reading two $r\times n$ matrices is needed to find
a maximum-weight common basis? Reading the entries takes $\Theta(nr)$
operations. With fast matrix multiplication, Frank's algorithm takes
$O(nr^\omega)$ operations \cite{Frank,Furue}, where $\omega$ is an admissible
exponent for square matrix multiplication. Per input entry, this gives a
bound of $O(r^{\omega-1})$. Theorem~\ref{thm:main} brings this down to
\emph{$\softO(\sqrt r)$ expected operations per entry} for arbitrary
signed real weights over any common field.

\begin{table}[!ht]
\centering
\small
\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
\textbf{Algorithm} & \textbf{Type} & \textbf{Field} & \textbf{Weights} & \textbf{Time bound}\\
\midrule
Frank, standard \cite{Frank,Furue} & Deterministic & Arbitrary & Real & $O(nr^3)$\\
Frank, fast products \cite{Furue} & Deterministic & Arbitrary & Real & $O(nr^\omega)$\\
\textbf{This work} (Thm.~\ref{thm:main}) & Las Vegas & Arbitrary & Real &
  {\boldmath$\softO(nr^{3/2})$} expected\\
\midrule
Gabow and Xu \cite{GabowXu,Terao} & Deterministic & Arbitrary & Integers & $\softO(nr^\alpha\log(nW))$\\
Harvey \cite{Harvey} & Randomized & Arbitrary & $\{0,\ldots,W\}$ & $\softO(nr^{\omega-1}W^{1+\varepsilon})$\\
Matoya \cite{Matoya}, word RAM & Deterministic & Fixed finite & $\lvert w_e\rvert\le(n+2)^b$ & $O_{\K,b,\varepsilon}(nr^{3/2+\varepsilon})$\\
\bottomrule
\end{tabular*}
\caption{Selected bounds for exact weighted linear matroid intersection.
The field is that of the input matrices. The bottom three rows require
integer weights. Here $W\ge2$ bounds $|w_e|$, $\alpha=(7-\omega)/(5-\omega)$
and $\varepsilon>0$ is fixed. The last row counts word instructions for
fixed $b$. Our expected bound hides only powers of $\log(2r)$. Our
algorithm returns correct answers in $O(nr^3)$ operations on every tape.}
\label{tab:comparison}
\end{table}

For $n=2r$, the first two bounds in Table~\ref{tab:comparison} become
$O(n^4)$ and $O(n^{1+\omega})$. Our expected bound is
$\softO(n^{5/2})$. Since $\omega\ge2$, the exponent drops by at least
$1/2$ even against the faster implementation.

\subsection{Problem and theorem}
Bipartite matching illustrates the problem. Give each edge a column in each of
two matrices, with a single one at the row of its endpoint on the
corresponding side. The common independent sets are exactly the matchings.
For general matrices the feasible exchanges depend on the current bases.

Let $A,B\in\K^{r\times n}$, where $\K$ is a field, and put
$E=\{0,\ldots,n-1\}$. For $w\in\R^E$, write $w(I)=\sum_{e\in I}w_e$ and
\[
 \mathcal I=\{I\subseteq E:\rank A_I=\rank B_I=|I|\},
 \qquad \mathcal B=\{I\in\mathcal I:|I|=r\}.
\]
Here $A_I$ is the restriction to columns in $I$. The primary problem is
\begin{equation}\label{eq:primary}
  \max_{I\subseteq E}\{w(I): |I|=r,\ \det A_I\det B_I\ne0\}.
\end{equation}
A common permutation of the selected columns does not affect this test.
The empty determinant is one. We use the term \emph{basis} in
\eqref{eq:primary} for a set of size $r$, even when one representation
has deficient row rank. We impose no promise of feasibility.

\begin{theorem}[Uniform arithmetic bound]\label{thm:main}
There exist natural numbers $C,d,D$ and one finite randomized program such
that the following holds for every $r,n\in\N$, every common field $\K$
with exact zero testing, and every input $(A,B,w)$. Write $N=\max(1,n)$,
$R=\max(1,r)$ and $L_R=\ceil{\log_2(2R)}$. For every possible tape of
fair bits, the program terminates and returns the three answers
\begin{enumerate}[label=\textup{(\roman*)}]
\item a maximizer of \eqref{eq:primary}, or an infeasibility indication
exactly when $\mathcal B=\varnothing$,
\item a lexicographic maximizer of $(|I|,w(I))$ over $\mathcal I$,
\item a maximizer of $w(I)$ over $\mathcal I$.
\end{enumerate}
The cost $T$ in the model of Section~\ref{sec:cost} satisfies
\begin{equation}\label{eq:time}
              T\le DNR^3\quad\text{on every tape},
       \qquad \E T\le CNR\sqrt R\,L_R^d .
\end{equation}
The program and constants are fixed before the dimensions and field.
\end{theorem}
The expectation is over independent fair bits. The expected cost is
linear in $n$ at fixed $r$. As $r$ grows, the bound is $o(nr^2)$
uniformly in $n$, since for positive dimensions
\[
 \frac{\E T}{nr^2}\le C\,\frac{\ceil{\log_2(2r)}^d}{\sqrt r}
 \longrightarrow 0\qquad (r\to\infty).
\]
Throughout the paper, $\softO$ for our result suppresses
powers of $\log(2r)$ only. Theorem~\ref{thm:main} counts operations
with exact field and real arithmetic. For rational data a second issue
is the amount of space needed to write the numbers that occur during
these operations.

\begin{theorem}[Strong polynomiality on rational data]\label{thm:strong}
One can choose the program and the constants of Theorem~\ref{thm:main}
together with a polynomial $p$ so that the same program also has the
following property. If $\K=\mathbb Q$ and $w\in\mathbb Q^E$, let $\ell_{\rm in}$
be the length of the explicit binary input. On every tape all
intermediate rational numbers have a signed reduced numerator and
positive denominator of combined length at most $p(\ell_{\rm in})$ bits.
The same bound holds for integer registers, indices and time limits. It includes code
generation, unsuccessful trials, verification and the deterministic
fallback. With binary arithmetic the worst-case running time is
polynomial in $\ell_{\rm in}$.
\end{theorem}

\paragraph{What changed in the second version?}
\href{https://hexagonmath.org/2612.05444v1}{Version~1} gave the
arithmetic bounds and left the sizes of intermediate rationals open.
Version~2 added Theorem~\ref{thm:strong}. The key point is that a
single choice of program satisfies both the arithmetic bounds and
the bit-length bound, even on trials that are interrupted or rejected.
The Lean declaration \code{WLMI.uniform_rational} proves these
guarantees together. The last sentence of Theorem~\ref{thm:strong}
then follows by the multitape simulation in Section~\ref{sec:bits},
which is a separate mathematical argument.

There is no test for rational input. The extra checks in
Section~\ref{sec:bits} are field operations, comparisons and index
tests used over every field. In particular the two bounds
in~\eqref{eq:time} still hold for this choice of program. The bit
bound depends on the input length. No logarithmic word-size
assumption is made.

\paragraph{Why the three answers differ.}
Take $A=(e_1,e_1,e_2)$, $B=(e_1,e_2,e_1)$ and $w=(7,4,2)$ over any
field. The only two-element common independent set consists of the last
two labels, of weight six. The first label alone has weight seven.
Deleting the last column leaves no common basis and changes the answer
to (ii). This example also shows why a certificate for one cardinality
needs an additional argument to settle (iii).

\subsection{Comparison with prior work}
The matroid intersection min--max theorem and its algorithmic development
are due to Edmonds and others \cite{Edmonds,Lawler,Schrijver}.
Frank's weight splitting \cite{Frank} provides the dual viewpoint for
weighted augmentation. Furue and Hirai \cite[pp.~2--3]{Furue} report the
first two bounds in Table~\ref{tab:comparison} and relate weight
splitting to determinant degrees. Our deterministic fallback keeps two
pivoted matrices with row prices. Proposition~\ref{prop:det} proves its
$O(nr^3)$ bound for all three objectives in the same cost model as
Theorem~\ref{thm:main}.

\paragraph{Where the improvement comes from.}
A pivot can change many exchange tests at once. We keep pending changes
in factored form and search for exchanges in batches. To make the number
of batches independent of weight precision, we measure progress by how
often a class of exchanges can split. Random choices help produce a
candidate and supporting prices. Checking them on the original matrices
allows us to charge failed trials to the running time while preserving
correctness on every tape.

\paragraph{The role of weight magnitude.}
Gabow and Xu \cite{GabowXu} use scaling and fast algebra to group work
across exchanges. In the analysis quoted by Terao \cite{Terao}, their
rank exponent is $\alpha=1+2/(5-\omega)\ge5/3$ for $2\le\omega<3$.
Our expected bound lowers this exponent by at least $1/6$ and removes
the dependence on $W$.
For small integers, other methods can be faster. With $W$ constant
and $\omega<5/2$, Harvey's bound \cite{Harvey} has rank exponent
$\omega-1<3/2$. Huang, Kakimura and Kamiyama \cite{HKK} reduce the
positive integer case of~(iii) to $W$ unweighted instances.
The objective matters here. Adding $2rW+1$ to each weight makes a gain
of one column outweigh any possible change in original weight. This
reduces~(ii), and hence~(i), to~(iii), but can increase the weight
bound by a factor of order $r$.

\paragraph{Determinism and the machine model.}
Matoya's word-RAM algorithm~\cite{Matoya} assumes
full row rank, a fixed finite field and polynomially bounded signed
integer weights. It counts instructions on logarithmic words. We build
on its scaling, ordered exchange searches and representatives of tensor
columns. With random bits and exact arithmetic, the overhead above
$nr^{3/2}$ is polylogarithmic in $r$ and the constants are independent
of the field. We use the thin-product ideas of Tunc \cite{Tunc}.
Section~\ref{sec:products} accounts for construction, indexing and
coefficient handling.

\paragraph{When the columns describe edges.}
For a bipartite graph with $r$ vertices per side and $n$ edges,
the unit columns above give a special case. Negating the weights
in~\eqref{eq:primary} finds a minimum-cost perfect matching, whereas
objective~(iii) with the original weights gives a maximum-weight
matching of unrestricted size. With the endpoints as input, the
specialized deterministic algorithms of~\cite{Bipartite,Isolation}
solve both objectives in one run, in $O(1+n\sqrt r)$ and
$O_\varepsilon(1+n^{1+\varepsilon})$ operations, respectively.
The first relates its price fitting rule to
Lemma~\ref{w:quantile}. The second uses binary costs to recover a
matching. Neither needs to form two dense matrices.

\paragraph{Approximation and oracle access.}
Terao \cite{Terao} obtains a $(1-\varepsilon)$-approximation for
nonnegative weights in time $\softO_\varepsilon(\operatorname{nnz}(A)+
\operatorname{nnz}(B)+r_*^\omega)$, where $r_*=\max_{I\in\mathcal I}|I|$.
Here the logarithms may depend on the input dimensions.
Ene and Nguyen \cite{Ene} and Terao \cite{TeraoQuery} give randomized
bounds on independence queries for integer weights with logarithmic
dependence on the weight bound. For matrices, implementing these queries
can dominate the running time. Eliminating numerical parameters is also
central to strongly polynomial linear programming \cite{Tardos}.

\subsection{Organization of the proof}
For ordinary aspect ratios, a fast paired problem produces a candidate and
its supporting prices. For very wide inputs, it is affordable to run a
slower certified solver on a short list of columns. Both paths use tests on
\emph{all} original columns. Even a low probability of missing a single
valuable column would otherwise invalidate a Las Vegas guarantee.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 every node/.style={align=center},box/.style={draw=ink!65,rounded corners=2pt,inner sep=5pt},
 route/.style={->,draw=ink,semithick}]
\node[box,fill=pale] (start) at (0,0) {Positive dimensions $r\le n$};
\node[box,minimum height=1.48cm,text width=5.55cm] (a) at (-3.4,-1.75)
 {Ordinary width\\Paired recursion and search\\Sections~\ref{sec:bridge}--\ref{sec:field}};
\node[box,minimum height=1.48cm,text width=5.55cm] (b) at (3.4,-1.75)
 {Very wide input\\Restriction by tensor columns\\Section~\ref{sec:aspect}};
\node[box,fill=pale] (c) at (0,-3.45) {Check labels and prices over $\K$};
\node[box,draw=accent,minimum height=1.15cm,text width=5.55cm] (yes) at (-3.4,-5.32) {Return certified answers};
\node[box,draw=rust,minimum height=1.15cm,text width=5.55cm] (no) at (3.4,-5.32) {Deterministic augmentation\\Section~\ref{sec:fallback}};
\draw[route] (start.west) -| (a.north);
\draw[route] (start.east) -| (b.north);
\node[left] at (-3.4,-.46) {$n\le r^6$};
\node[right] at (3.4,-.46) {$n>r^6$};
\draw[route] (a.south) |- (c.west);
\draw[route] (b.south) |- (c.east);
\draw[route] (c.south) -- ++(0,-.48) -| (yes.north);
\draw[route] (c.south) -- ++(0,-.48) -| (no.north);
\node[text=accent,fill=white,inner sep=2pt] at (-1.70,-4.28) {accepted};
\node[text=rust,fill=white,inner sep=2pt] at (1.70,-4.28) {trials exhausted};
\end{tikzpicture}
\caption{The two randomized branches. The program goes directly to
augmentation when the deterministic cost is within the ordinary budget.
Zero and tall dimensions are handled separately.}
\label{fig:plan}
\end{figure}

Figure~\ref{fig:solve} gives the complete solver. Names in
\code{typewriter} refer to declarations in the companion proof,
whose joint theorem is \code{WLMI.uniform_rational}. The arithmetic
part alone is \code{WLMI.uniform}.

\subsection{How the rank enters the running time}

A useful way to read the proof is to follow one ordinary trial from
the desired certificate back to the operations needed for producing it.
Let $m$ denote the number of pairs at a recursive call. Each pair
offers two columns, one blue and one red. We need one column from each
pair, and the selected columns must form a basis. At the top the
red columns have rank at most $r$ even though adding a partner for
each input label raises the basis size to $m=\Theta(n)$. We retain
a factorization through $a=O(r)$ coordinates. This distinction is
important when $r$ is much smaller than $n$.

\paragraph{How many weight scales?}
A certificate bounds the price of any column that can enter a basis by
the price of the column it replaces. At equality an exchange is still
possible after we restrict to the best bases for these prices. On the
restricted family a common change to all prices in any one equality
class has no effect on which transversal is better. We use this freedom
to fit the current weights. A few large residuals can be handled by a
smaller recursive call. If many residuals resist the fit, the next
restriction must split many classes. Section~\ref{w:round} makes this
alternative quantitative. Each endpoint can pay for only logarithmically
many halvings of the size of its class. This bounds the total size of the
bounded-precision problems even for weights with arbitrarily small gaps.

\paragraph{How much work per scale?}
For a single signed digit, Proposition~\ref{s:bound} bounds the number
of price adjustments by $O(\sqrt a)$ and the total number of pivots by
$O(a\log(2a))$. This leaves about $ma$ operations per adjustment and
$m\sqrt a$ per pivot, up to logarithms. The first budget allows a
scan of the two factors. The second is too small for that scan.
We keep pending pivots as rank-one changes and batch the work of
searching the resulting supports. The subtle case is a search stopped
by the first successful path. Lemma~\ref{s:pull} pays for the additional
rows computed in partially used batches.

\paragraph{Which steps require random bits?}
The choices of coefficient values for projecting subproblems, the
sampling of residuals, and the tests for nonzero entries can all fail.
The estimates of Section~\ref{sec:field} apply to one entire recursive
execution. Once a candidate returns, the verifier needs only the
original arithmetic. This is why the chance of a faulty internal
computation affects the time bound alone.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{.99\linewidth}{@{}lXr@{}}
\toprule
\textbf{Proof component} & \textbf{Result used in the composition} & \textbf{Page}\\
\midrule
Execution & Proposition~\ref{prop:run}, both projections of a run & \pageref{prop:run}\\
Certificates & Propositions~\ref{prop:det} and~\ref{prop:inspect}, acceptance and fallback & \pageref{prop:det}\\
Weight recursion & Section~\ref{w:time}, total work and tape & \pageref{w:time}\\
Search & Proposition~\ref{s:total}, cost of a digit & \pageref{s:total}\\
Algebra & Theorem~\ref{p:thin}, both thin products & \pageref{p:thin}\\
Arbitrary fields & Proposition~\ref{f:trial}, one bounded trial & \pageref{f:trial}\\
Very wide inputs & Proposition~\ref{prop:wide}, a short restriction & \pageref{prop:wide}\\
Composition & Section~\ref{sec:assembly}, generation and the two time bounds & \pageref{sec:assembly}\\
Rational data & Theorem~\ref{thm:strong}, heights on every tape & \pageref{sec:bits}\\
\bottomrule
\end{tabularx}
\end{center}
\section{A costed arithmetic language}\label{sec:cost}
We use two nested programs. The outer program reads $(r,n)$ and builds
a description of the random tape and a tree of commands. The inner
program executes the tree with the given input and tape. The separation
makes uniformity an explicit obligation. An efficient tree for each
dimension, chosen without paying for its construction, would not suffice.

\subsection{Values and operations}
A scalar is a field element, a real weight, an index, a signed counter or
a Boolean. We also use pairs, tagged alternatives, stacks and finite arrays.
An operand denoting such a structure is a handle. A read retrieves one
entry or handle. Every new array is constructed entry by entry. Passing
a handle to two subcomputations shares the existing value. In particular,
changing a view of an array of pairs between a two-color indexing
convention and the original indexing convention moves no entries.

Constants in the field and weight sorts are zero and one. We charge one
unit for an addition, subtraction, multiplication, comparison of weights,
zero test in $\K$, or basic index operation. Inversion costs two units,
allowing for a zero test and returning zero on zero. We charge for
quotient and remainder on indices, scalar reads and writes, control and
each fair bit. Stack push and pop, testing and packaging a bounded
index, forming a product index and separating a sum index cost two
units each. The remaining single instructions cost one unit. Lexicographic prices store a real and a signed counter
separately. Comparing them uses scalar tests. No instruction converts the
digits of a weight or a field element to an index. Matrices and sets
have no primitive arithmetic or comparison operations.

The outer language has indices, Booleans and handles for the tree and
tape constructors. It has bounded iteration and a binary recursion of
computed depth. The two children are charged separately. A constructor
for a command with up to three operands costs at most four units, including
the tag. Static constants belong to the finite program. The dimensions
and all variable parameters of instructions must be constructed by that
program. The closed instruction families appear in \code{Setup.Prim}
and \code{Twin.Instruction}.
\subsection{Evaluation and interruption}
Write $\langle P,x\rangle\Downarrow(y,t)$ when running $P$ on $x$
returns value $y$ at cost $t$. For instance, the rules for composition
and tabulation are
\[
\frac{\langle P,x\rangle\Downarrow(y,s)\quad
      \langle Q,y\rangle\Downarrow(z,t)}
     {\langle Q\circ P,x\rangle\Downarrow(z,s+t)},\qquad
\frac{\langle P,(x,i)\rangle\Downarrow(y_i,t_i)\quad (0\le i<h)}
     {\langle\operatorname{tab}_h P,x\rangle\Downarrow
      ((y_i)_{i<h},1+\sum_{i<h}(t_i+3))}.
\]
The three units at a cell pay for control, index advancement and the
store. A conditional pays for the condition, one branch instruction
and the selected branch. The syntax also includes bounded early exit,
unwinding a stack and generating consecutive entries from a state.
A proof annotation can relax a time bound without modifying the command
(\code{Build.limit}).

A time limit must apply even to a computation that would be prohibitively
slow if run to completion. We schedule the tree as a finite inductive
object with alternatives $\operatorname{done}(y)$ and
$\operatorname{step}(f)$, where $f$ is a suspended continuation.
Binding a continuation at a step suspends the bind in the next step.
\begin{lemma}[Clock]\label{lem:clock}
Let a schedule have value $y$ and duration $t$. Monitoring it for $b$
steps returns $y$ with a success tag if $t\le b$ and a failure tag
otherwise. The monitor costs $3+3\min(t,b)$, and the enclosing alarm
takes two more units.
\end{lemma}
\begin{proof}
At a completed node return the value. At a step with budget zero return
failure without forcing its continuation. These cases cost three units
each. At a step with positive budget, pay three, force one continuation
and recurse with budget reduced by one. Induction on the budget gives
both assertions, including equality at the boundary
(\code{Model.Log.eval_watch}).
\end{proof}

\subsection{The probability space and the complete cost}
For a tape description $D$, the sample space $\Omega_D$ is a singleton
for an empty tape, $\{0,1\}$ for a fair bit, a product for a pair
and a function space $[h]\to\Omega_{D'}$ for an array of $h$ copies.
Here $[h]$ denotes a set of $h$ indices. Induction gives
$|\Omega_D|=2^{b(D)}$ where $b$ counts bit leaves with multiplicity.
A uniform element of this space gives independent draws, including
when the descriptions of the subtrees are shared. Sampling costs one
for either leaf, the sum plus one for a pair, and $1+h(t+3)$ for an
array with entry cost $t$. In particular the cost is at least $b(D)$.

\begin{proposition}[One execution]\label{prop:run}
For any outer program $p$ and input $x$, let $(D,P)$ be its generated
tape description and tree. Write $g$ for the construction cost, $s$
for sampling and $t(x,\xi)$ for the duration of $P$ on the loaded input
and tape $\xi$. Then the cost returned by \code{run} is
\begin{align}
 T(x,\xi)&=g+t_{\rm in}+s+1+t(x,\xi)+t_{\rm out},\label{eq:cost}\\
 t_{\rm in}&=9+2r(5+4n)+4n,\qquad
 t_{\rm out}=9+3(1+n(4+6r)).\nonumber
\end{align}
The expectation is $2^{-b(D)}\sum_{\xi\in\Omega_D}T(x,\xi)$.
\end{proposition}
\begin{proof}
A row costs $1+4n$ including the input reads. A matrix therefore costs
$1+r(5+4n)$. Two matrices, a row of weights and six handle operations
give the first formula. The drive operation samples $D$, pairs the
result with the input in one step, and executes the tree. A solution
is stored internally as $r$ slots, each empty or holding a column label.
For each of the $n$ output positions, the readout visits all $r$ slots,
paying six per slot for the counter test and decrement, read, tag
selection, equality test and Boolean combination, plus one final test.
Tabulation and nine outer operations give the second formula. When the
basis is absent a spare pass over the size-prioritized answer keeps the
duration constant. Addition along binds proves \eqref{eq:cost}.
The mean now follows by counting. The decomposition
(\code{run_cost}, \code{Twin.steps_eval}) is independent of any
hypothesis about the solver.
\end{proof}

Most constructions below are proved first with types retained. An
instruction carries its prescribed function as a type index. A derivation
of \code{Build} exhibits a command, equality to the intended function,
and a time upper bound. There is no command that takes an arbitrary
function as executable input. Erasing types preserves both projections
of evaluation. For an atom this follows from its fixed interpretation
on represented values. At a branch the same Boolean selects the same
child. At a loop one inducts on the remaining iterations, and at an
alarm Lemma~\ref{lem:clock} transfers the equality of durations. Tape
products and arrays transport the correspondence by bijections, so the
equality also holds for averages. The formal statements are
\code{Model.Cmd.schedule_eq}, \code{Twin.Program.erased} and
\code{Twin.exact_cost}. This allows us to analyze a composition by
charging the operations of its subprograms.
\section{Row prices and deterministic augmentation}\label{sec:fallback}
The same inequality will justify a pivot, certify optimality and permit
a reduction to fewer columns. We give the details because the final
verification must remain sound when every random choice was unfavorable.

\subsection{Certificates for cardinalities}
A dictionary consists of column representations $D,F$ obtained from
$A,B$ by invertible row operations, with a common selected set $I$.
Each selected label is a unit column on each side. Its two unit positions
are called mates. Each row contains at most one selected label in this
description. Rows without mates are free. A triple $(i,j,e)$ is an arc
if $D_{ie}F_{je}\ne0$. Let $p_i,q_j$ be real row prices satisfying
\begin{equation}\label{eq:dual}
 w_e\le p_i+q_j\quad\text{on every arc},\qquad
 w_e=p_i+q_j\quad\text{for matched triples}.
\end{equation}
Suppose also that $p_i\ge l,\ q_j\ge h$, with equality on the respective
free rows. The representation invariant in Lean is equality of spaces
of column relations. This formulation also applies when the original
rows are linearly dependent.

\begin{lemma}[Supporting line]\label{lem:dual}
For any common independent set $S$ and $k=|I|$,
\[
 w(S)\ \le\ \sum_i(p_i-l)+\sum_j(q_j-h)+|S|(l+h)
       \ =\ w(I)+(|S|-k)(l+h).
\]
\end{lemma}
\begin{proof}
In either matrix, any subset $U$ of the columns of $S$ has at least
$|U|$ rows in its combined support. Otherwise the rank of those columns
would be smaller than $|U|$. Hall's theorem supplies injections from $S$
into the rows on either side along nonzero entries. Sum
\eqref{eq:dual} along the injections after subtracting $l+h$, and
extend each sum of nonnegative excess prices to all rows. For $I$,
the matched rows give equality and all omitted rows have zero excess.
This is the argument of \code{Indep.support}, \code{Dual.upper} and
\code{Dual.attained}.
\end{proof}

Thus $I$ is optimal among sets of size $k$. A second dual for unit
weights with $l=h=0$ proves maximal cardinality. Two supporting lines
at the same set with slopes of opposite weak signs certify unrestricted
optimality, by using the nonnegative slope to the left of $k$ and the
nonpositive slope to its right. At maximum cardinality the second
line is unnecessary. For verification one can test all arcs for a
fixed label in $O(r)$ time. If either support is empty there is no arc.
Otherwise take the minimum supported price separately on each side
and compare the sum to the weight.
\subsection{A shortest augmenting path}
Start with no labels, $p_i=\max(\{0\}\cup\{w_e:e\in E\})$ and $q_j=0$.
During a search work in $\R\times\mathbb Z$ in lexicographic order.
Replace a weight by $\widehat w_e=(w_e,-1)$ and a price $v$ by
$\bar v=(v,0)$. The forward length
\[
 c(i,j,e)=\bar p_i+\bar q_j-\widehat w_e
\]
is strictly positive, even for a tight real arc. A matched right row
can return to its left mate at zero length. Give all free left rows
distance zero. Repeatedly choose a least offer $d_i+c(i,j,e)$ from a
reached left row to an unreached right row. Record its predecessor and
settle the right row at this distance. Stop on a free right row.
Otherwise settle its left mate at the same distance.

Until termination, mates are reached together. Every newly settled
left row has distance equal to the last chosen offer, so it can produce
only larger offers. Old offers that remain available have not decreased.
Consequently the settled distances are nondecreasing. If no offer exists,
put price one on unreached left and reached right rows and zero elsewhere.
There is no arc from a reached left to an unreached right row. Each matched
pair has total price one and every free row has price zero. This certifies
maximum cardinality by Lemma~\ref{lem:dual} applied to unit weights.

Otherwise let $z$ be the terminating offer. Complete all missing distances
by $z$, writing $d_i$ on the left and $d'_j$ on the right. Set
\begin{equation}\label{eq:cap}
  P_i=\bar p_i+d_i-z,\qquad Q_j=\bar q_j+z-d'_j .
\end{equation}
On every arc $d'_j\le d_i+c(i,j,e)$. Indeed, an earlier reached tail
made an offer when the head was settled, and a later or missing tail has
distance at least the head's. The same comparison at termination covers
an unreached head. Thus $P_i+Q_j\ge\widehat w_e$, with equality on
predecessor arcs. Matched triples retain equality of the real parts.
The new real floors are $l-\Re z$ and $h$, attained on free rows, since
all distances lie between zero and $z$. Here $\Re$ denotes first
projection. Along a predecessor path the second component of distance
increases by one on each forward arc. The path is therefore finite.

\begin{lemma}[Backward pivots]\label{lem:pivots}
The predecessor path can be applied from its free right end. The
result is a dictionary with one more label satisfying \eqref{eq:dual}
for the real parts of \eqref{eq:cap} and the new floors.
\end{lemma}
\begin{proof}
Let $j$ be the current free right row and $(i,j,e)$ its predecessor arc.
Pivot on $D_{ie}$ and $F_{je}$, making $e$ a unit column at both rows.
The label $e$ is new since no selected unit column has support at $j$.
If $i$ has an old mate $v$, remove their old label and leave $v$ free.
Otherwise finish. Other selected columns remain unit columns since their
pivot row entries vanish.

Here are the two reasons why later pivots remain legal. First, a new
nonzero entry at $(u,f)$ on the left requires $D_{ue}D_{if}\ne0$,
by the row subtraction formula. Tightness at $(i,j,e)$ implies
$P_i\le P_u$. Thus the new support entry is witnessed by an old one
at no larger price. The right argument is identical. Combining the
two witnesses preserves the lexicographic bound on all arcs
(\code{Bounded.change}).

Second, consider an earlier tight predecessor $(u,v,f)$. The second
component of $Q_v$ is strictly larger than that of $Q_j$, by the hop
counts in \eqref{eq:cap}. Loss of its left entry would again require
$D_{ue}D_{if}\ne0$. Tightness at the two predecessors would give
$P_i=P_u$ and hence equal second components of $Q_j,Q_v$, since all
lifted weights have second component $-1$. Loss of the right entry
would directly imply $Q_j=Q_v$. These contradictions prove
\code{Tight.survives}. The same strict order keeps earlier path rows
distinct from the rows already filled. Induction down the path now
proves the claim. Only the moving free row is temporarily exempt from
the free-row price condition, and the last insertion fills it
(\code{Trail.run}).
\end{proof}
\begin{proposition}\label{prop:det}
For $n,r>0$ deterministic augmentation gives all three answers in at
most $96000nr^3$ operations. The variant that also retains dual
certificates costs at most $6000(n+1)(r+1)^3$.
\end{proposition}
\begin{proof}
There are at most $r$ successful searches and one terminal search.
Lemma~\ref{lem:dual} certifies the optimum for each successive size and
the final cut certifies maximum cardinality. Test whether this size equals
$r$ and retain a largest weight seen during the run.

For the variant, the new real prices support both the old and the new
dictionary by \eqref{eq:cap} and Lemma~\ref{lem:pivots}. Subtracting the
two equalities in Lemma~\ref{lem:dual} shows that the gain equals the
new slope. The initial slope is nonnegative. Keep the dictionary just
before the first strict drop in weight, together with its prices and
the new prices, or the final dictionary if there was no drop. This gives
the two supporting lines described above whenever both are needed.

For each label, minimize $d_i+\bar p_i$ over its reached left support,
then scan its unreached right support, adding $\bar q_j-\widehat w_e$.
A least offer and predecessor thus cost $O(nr)$ per iteration, including
an $O(r)$ scan for a mate and rebuilding the row arrays. There are at
most $r+1$ iterations. Each of at most $r$ pivots divides the pivot
row and subtracts a multiple at every other row, using a bounded number
of scalar operations per cell. The certificate variant allows
$4500(n+1)(r+1)^2$ per search with pivots, and
$5000(n+1)(r+1)^2$ per round including tracking. Initialization and
readout of the internal slots fit the remaining allowance. The exact
instruction bounds are \code{deterministic_bound} and
\code{Cert.generateCode}.
\end{proof}
\section{From two objectives to a checkable basis}\label{sec:bridge}
Suppose $1\le r\le n\le r^6$. We describe one trial, leaving the
implementation and probability of its paired solver to
Sections~\ref{sec:weights}--\ref{sec:field}. For any weights $w$ put
\[
 H=1+\max(0,\max_e w_e)+\max(0,\max_e(-w_e)),\qquad
 \Delta=(2r+1)H .
\]
The difference between any two feasible scores has absolute value at
most $2rH$. Thus maximizing $\sum_{e\in I}(w_e+\Delta)$ over $\mathcal I$
first maximizes size and then weight. This gives answers (i) and (ii).
Maximizing the original score gives (iii). Computing the extrema by
a scan and the multiple by repeated addition costs $O(n+r)$.

\subsection{Zero-weight columns}

Add the same $r$ identity columns on the two sides. Independently for
each of $4r$ groups, sample twelve vectors $v_1,\ldots,v_{12}$ of
$r$ independent uniform bits, interpreted as field elements. In that
group add the $144$ labels $(v_i,v_j)$, $1\le i,j\le12$, using the first
vector on the left and the second on the right. The new matrices
$D,F$ have $m_0=n+577r\le578n$ columns. Both objectives assign zero to
all the added columns. Filling them costs $O(r^2)$ including the
$48r^2$ bits. The identities ensure feasibility. The groups will force
a sign condition on prices.

\begin{lemma}[Simultaneous support]\label{lem:hits}
With probability at least $15/16$, in every pair of invertible row
changes and for every pair of rows, some group label has nonzero entries
in both rows.
\end{lemma}
\begin{proof}
A nonzero linear form vanishes on one bit vector with probability at
most $1/2$. Flip a bit with a nonzero coefficient to pair the masks.
It therefore kills an entire fixed group with probability at most
$2^{-12}$. We claim that simultaneously every such form kills fewer
than $2r$ groups, except with probability $2^{-4r}$ or less.

Indeed, if a form kills $2r$ groups, the vectors in those groups span a
proper subspace. Select a basis from their union. Its vectors lie in at
most $r$ groups. At least $r$ remaining groups have all their vectors
in the span of these selected groups. Fix two disjoint index sets for
the selected and remaining groups. There are at most $2^{8r}$ choices.
Expose the selected groups. If their span is proper, fix one nonzero
annihilator of it. The probability that all the remaining groups lie
in the span is at most $2^{-12r}$. A union bound proves the claim,
including for infinite fields. Two rows of the respective row changes
are nonzero forms. The strict majorities of groups they hit intersect,
and all ordered pairs within a group are available
(\code{Dummy.Hits}, \code{Dummy.hit}).
\end{proof}

\subsection{The verifier}

Let $u$ denote either padded objective. A proposal consists of two
ordered lists of $r$ labels and two row-price vectors $p,q$. Recompute
the dictionaries by applying the generalized inverse of each listed
square submatrix to its entire matrix. Check that the selected columns
are the corresponding unit vectors, that the lists specify the same set
$I$, and that the recomputed coordinates satisfy
\begin{align}
 u_e&\le p_i+q_j &&\text{on every arc},\label{eq:inspect}\\
 \sum_i p_i+\sum_j q_j&\le u(I),&
   \qquad p_i+q_j&\ge0\quad\text{for all }i,j.\nonumber
\end{align}

\begin{proposition}\label{prop:inspect}
Every accepted proposal, after deleting all added labels, is a free
optimum of the corresponding unpadded objective. On the event of
Lemma~\ref{lem:hits}, the last test in \eqref{eq:inspect} follows
from the first one. The check takes $O(nr^{3/2})$ operations.
\end{proposition}
\begin{proof}
The unit tests imply that the computed row changes are left inverses
of square matrices, hence invertible. In particular there are no repeated
labels in either list. Inject any original common independent set into
the rows on each side as in Lemma~\ref{lem:dual}. Pair the unused rows
arbitrarily. Every added price sum is nonnegative, so the full sum bounds
the score from above. Trimming $I$ keeps independence and its entire
score. This proves optimality. On the simultaneous support event, a
zero-weight label supplies the last inequality for each row pair.
These are \code{Border.sound} and \code{Border.enough}.

Two eliminations of order $r$ and two products with $m_0$ columns
cost $O(r^{5/2}+(1+m_0/r)r^{5/2})$ by
Lemmas~\ref{p:fixed} and~\ref{p:elim}, using
$r^{2.251}\log(2r)=O(r^{5/2})$ for the eliminations. The unit and sign tests use
$O(r^2)$ operations. Scanning the two lists for each possible label
and minimizing the two supported prices take $O(m_0r)$ more.
\end{proof}

\subsection{Where the two price vectors come from}

A pair has a blue and a red endpoint. A transversal takes one endpoint
from every pair. The bordered matrix has $m_0+r$ rows and $m_0+r$ pairs of columns given by
\[
\begin{array}{ccll}
 &\text{index}&\text{blue}&\text{red}\\ \midrule
 \text{ordinary}&e&(\mathbf e_e,0)&(0,D_e)\\
 \text{auxiliary}&j&((F^{\mathsf T})_j,0)&((F^{\mathsf T})_j,0).
\end{array}
\]
Here $\mathbf e_e$ denotes a unit vector. A nonsingular transversal
must have exactly $r$ ordinary red columns by the two block dimensions.
If their labels form $I$, expansion at the ordinary blue columns gives
determinant $\pm\det D_I\det F_I$. The auxiliary columns can be fixed
and factored out by taking the quotient by their span. They give the
low-rank representation in \eqref{w:pack} below.

Call a transversal \emph{certified} if it is nonsingular and has a
real price $z$ on every endpoint with red minus blue difference $u_e$
on ordinary pairs and zero on auxiliary pairs, such that replacing any
selected column by any endpoint while preserving nonsingularity cannot
increase the price sum. The replacement may destroy transversality.
A certificate for the quotient extends by setting both prices of each
auxiliary pair equal to a common upper bound on the other prices.
Indeed, an ordinary replacement in the quotient is legal precisely
when the corresponding replacement with the auxiliary columns fixed
is legal. Replacing an ordinary column by an auxiliary one repeats
a column. Replacing an auxiliary column cannot increase its price
(\code{Skin.restore}).

\begin{lemma}[Decoding]\label{lem:decode}
List the red labels of a certified transversal as $b_1,\ldots,b_r$.
In this order the choice
\[
            p_i=z(b_i,\mathrm{red}),\qquad
            q_i=-z(b_i,\mathrm{blue})
\]
passes the first two tests in \eqref{eq:inspect}.
\end{lemma}
\begin{proof}
A replacement is possible precisely when the corresponding coordinate
in the selected basis is nonzero. The coordinates of a red column $e$
in the selected red positions are $D_I^{-1}D_e$, by the lower block.
Thus a nonzero entry in row $i$ implies $p_i\ge z(e,\mathrm{red})$.
For $e\notin I$, the coefficient of the selected blue column $e$ in
the expansion of the blue column $b_j$ is $-(F_I^{-1}F_e)_j$.
Indeed the auxiliary coefficients $c$ solve
$F_I^{\mathsf T}c=\mathbf e_j$ on the rows $I$, and on row $e$ the
blue coefficient cancels $F_e^{\mathsf T}c$. A nonzero entry therefore
implies $z(e,\mathrm{blue})\ge z(b_j,\mathrm{blue})$. For $e\in I$
the same implication follows from the identity submatrix. Addition
proves the arc inequalities, and summing the price differences for
the selected red labels gives equality of the totals
(\code{Border.offer}). Packing the red labels can use a scan per slot
within $O(m_0r)$.
\end{proof}

Consequently a trial can solve both objectives with one draw of the
padding and independent paired computations conditional on that draw.
For each objective it tries the three scalar constructions in
Section~\ref{sec:field}, stopping at the first accepted proposal.
A timeout or rejection has no effect on soundness. The trial reports
success only if both objectives pass. This separation lets us study the
paired routine on the event that its algebraic tests are reliable.
\section{Removing the dependence on weight magnitudes}\label{sec:weights}

A call on arbitrary real weights will invoke the bounded-precision
algorithm of Section~\ref{sec:search} on several different sets of
pairs. Two issues arise. A restriction to a set of pairs has to remember
which choices extend to the rest. Also, the number of different scales
examined cannot depend on the ratio of two input weights. We address the
first issue by passing faces of the set of bases between calls. For the
second we charge a change of scale to a refinement of price classes.

\subsection{Paired matrices and faces}

Write $U_i,V_i$ for the blue and red columns of pair $i$, respectively,
in an $m$-row matrix $D$ over the working field. An endpoint is a column
index $e=(i,c)$, with $c=0,1$ for blue and red. Let $P$ consist of the
ordered $m$-tuples $f$ for which $D_f$ is invertible. A transversal
has $f_i=(i,c_i)$ and value $w(f)=\sum_i c_i w_i$. We use arbitrary
tuples in $P$ for exchange arguments, even when the optimization is over
transversals. Write
\[
 p[f]=\sum_i p(f_i),\qquad
 (\partial p)_i=p(i,1)-p(i,0).
\]
An arc $(i,e)$ at $f$ means $f[i\gets e]\in P$. Its slack for $p$ is
$p(f_i)-p(e)$.

The representation maintained in wide instances is
\begin{equation}\label{w:pack}
 V=XY,\qquad U=I-V\operatorname{diag}(x),
 \qquad X\in\K^{m\times a},\quad Y\in\K^{a\times m}.
\end{equation}
Here $a$ bounds the red rank and the field notation includes the
extension used for sampling. To see how this arises, consider two
$a\times m$ matrices $A,B$ admitting a common basis. Put
$C=A\operatorname{diag}(x)B^{\mathsf T}$. In the event $\det C\ne0$
take $X=B^{\mathsf T}C^{-1}$ and $Y=A$ (\code{Skin.initial}).
For indeterminates $y_i$,
\[
 \det(U+V\operatorname{diag}(y))
 =\det(I+C^{-1}A\operatorname{diag}(y-x)B^{\mathsf T})
 =\frac{\det(A\operatorname{diag}(y)B^{\mathsf T})}{\det C}.
\]
The first equality follows by eliminating either diagonal block of a
block matrix with identity diagonal and off-diagonal blocks $X$ and
$-Y\operatorname{diag}(y-x)$. Comparing square-free coefficients by
multilinearity and Cauchy--Binet proves that the red sets of transversal
bases are exactly the common bases. The indeterminates serve only in
this identity. The computation uses the two factors in
\eqref{w:pack}.

\begin{lemma}[Filtration]\label{w:cut}
A tuple $f\in P$ maximizes $p[f]$ over $P$ if and only if every arc
at $f$ has nonnegative slack. In coordinates $D_f^{-1}D$ of such a
tuple, erase each entry whose row and column prices differ, where row
$i$ has price $p(f_i)$. The resulting family $P'$ is precisely the set
of maximizers. It retains the arcs of zero slack at every $g\in P'$.
\end{lemma}
\begin{proof}
An entry $(i,e)$ of this chart is nonzero precisely on an arc, by
expansion of the determinant after changing one column. For $g\in P$,
a nonzero term of $\det(D_f^{-1}D_g)$ matches all columns of $g$ to
distinct rows by arcs. Summing the slacks proves sufficiency. Necessity
follows by one exchange. More generally, suppose all nonzero entries
in some representation satisfy $s_i\ge p(e)$ for row bounds $s_i$.
Every nonzero term of a tuple determinant uses only equalities when
$p[g]=\sum_i s_i$. At any other total the determinant after erasure
is zero. Thus erasure preserves the entire determinant at equality,
including any cancellations. The assertion on arcs follows by comparing
the totals before and after an exchange.
\end{proof}

Call $p$ aligned on a family if all its bases maximize $p$ there, and
$u$ flat for $p$ if $u$ is constant on each class of equal prices.
The matching in the proof pairs equal prices between any two maximizing
bases. Consequently $u[f]$ is constant on this face and replacing $w$
by $w-\partial u$ preserves differences of transversal values.
Two successive faces for $p$ and $p'$ are a single face for the ranks
of the lexicographically ordered pairs $(p(e),p'(e))$. Indeed, match
from a final basis to any original basis. Each arc weakly decreases
the first price and, on equality, weakly decreases the second. Equality
of rank sums forces equality in both components on every matched arc.
Conversely, equality of both totals forces termwise equality in the same
order. This proves the composition rule \code{Filter.trans}. The ranks
are computed by comparisons and range from $1$ to $2m$.

\subsection{The recursive contract}

Fix parameters $A_0,E,M,F\ge1$ and tolerance $\tau\ge0$. The analysis
fixes a reference transversal $f^*\in P$ satisfying
\[
   w(f)-w(f^*)\le A_0\tau
   \quad\text{for every transversal } f\in P .
\]
The program receives a hint $h$, an arbitrary choice of colors. A
successful call returns a transversal $b$, a face $P'$ exposed by $p$
containing both $b$ and $f^*$, and a flat vector $u$ for $p$ with
$\|w-\partial u\|_\infty\le F\tau$. The prices $p$ lie in $[1,2m]$
with distinct values separated by at least one. If $h=f^*$, the
returned certificate $z$ must also satisfy
\begin{equation}\label{w:bonds}
 \partial z=w,\qquad
 z(f_i^*)-z(e)\ \ge\
 \begin{cases}
  -E\tau & \text{on arcs of }P',\\
   M\tau & \text{on arcs of }P\text{ absent from }P'.
 \end{cases}
\end{equation}
All these arcs are at $f^*$. These are \code{Feeds}, \code{Answers}
and \code{Bonds}. At $\tau=0$ the first call returns an optimum since
$w=\partial u$ is constant in total on the retained transversals.
A second call may use this optimum as both reference and hint. The
analysis of that call conditions on the first answer.

For $\|w\|_\infty\le 2^g\tau$, the interface required from
Section~\ref{sec:search} is a transversal $b$ and prices $z$ such that
$\partial z=w$ and
\[
 z[f]\le z[b]+3m\tau \qquad(f\in P).
\]
Thus every arc at $b$ has slack at least $-3m\tau$, and at $f^*$ at
least $-(A_0+3m)\tau$, since $z[b]-z[f^*]=w(b)-w(f^*)$.
Split the sorted endpoint prices at consecutive gaps strictly larger
than $M\tau$. If $E,M\ge A_0+3m$, the class ranks have nonnegative
slack at both bases, so the face contains both. An arc lost at $f^*$
crosses a gap in the decreasing direction. Taking $u$ equal to the
lowest price of each class gives $0\le z(e)-u(e)\le 2mM\tau$.
Hence $F\ge2mM$ suffices for the contract
(\code{terrace}, \code{Response.success}). Ties and zero tolerance
require no perturbation.

\subsection{Projection and lifting}\label{w:lift}

Let $T$ index $t$ internal pairs and let $c=m-t$ be the number of
external pairs. The projected family $P_T$ consists of all $t$-tuples
of internal endpoints that can be completed by choosing one color in
each external pair. It is convenient to reason about this family even
though the program works with a specialization. Replace the external
pairs by $U_j+x'_j V_j$ and quotient by their span. For any fixed
internal tuple $f$, the determinant obtained by adjoining these mixed
columns is a multilinear polynomial whose coefficients are the pure
completion determinants. Thus the specialized family is contained in
$P_T$. An invertible mixed completion gives coordinates for the quotient
by keeping its internal rows. In \eqref{w:pack}, after changing the
external mixing coefficients and normalizing all mixed columns to
identity, restriction to the internal rows and pairs simply restricts
the two factors.

Use the events of Lemma~\ref{f:local} with alphabet size $Q>2c$.
Any two fixed members of $P_T$ survive together for some specialization,
since their joint failure probability is at most $2c/Q$. Applying the
matching argument in that specialization gives the exchange matching
in $P_T$. For an actual call protect $f^*|_T$ and all its legal
one-column exchanges. The cost in failure probability is at most
$(1+2t^2)c/Q$. If the returned face in the quotient contains $f^*|_T$,
its price $p$ has nonnegative slack at that tuple in $P_T$ as well.
Its returned transversal $b$ has the same total and therefore also
maximizes $p$ in $P_T$. The same protection transfers
\eqref{w:bonds} at the reference, since membership in the face on each
arc is exactly equality of prices. If the external weights have
absolute value at most $\rho\ge\tau$, the input loss on $T$ is at most
$A_0\tau+c\rho$. Indeed a better internal transversal has a completion,
and changing each external choice loses at most $\rho$.

\begin{lemma}[Extension of a price]\label{w:ext}
Use fresh mixed coefficients on the external pairs and let $H$ be
the chart of $D$ at the internal basis $b$ together with the new mixed
columns. On the reliable event of Lemma~\ref{f:local}, set
\[
 l_j=\max\bigl(\{0\}\cup
    \{p(e): e\text{ internal},\ H_{je}\ne0\}\bigr)
       \quad(j\notin T).
\]
Extend $p$ by giving both external colors price $l_j$. If $p\ge0$
and $b$ maximizes $p$ in $P_T$, the cut of $H$ with row prices
$p(b_i)$ internally and $l_j$ externally is a face of $P$. It contains
every completion of every internal maximizer.
\end{lemma}
\begin{proof}
An internal column in an internal row satisfies the upper bound by
the exchange test, since any nonzero specialized determinant has a
pure completion. In an external row the bound is the definition of
$l_j$. If $H_{i,(j,1)}\ne0$ for an external $j$, every internal $e$
with $H_{je}\ne0$ also has $H_{ie}\ne0$ by the shortcut property.
Hence row $i$ has price at least $l_j$. The blue column is the $j$th
unit vector minus $x'_j$ times the red column, so it satisfies the same
bound. A pure completion of an internal maximizer attains the sum of
the row bounds. The general erasure argument of Lemma~\ref{w:cut}
now applies. The hit property of the reliable event identifies the
support used in each maximum with possible pure completions after
replacing external slot $j$ by $e$. Thus these levels depend only on
the family and the chosen internal tuple.
\end{proof}

Extend a flat correction by looking up its value on the class of
$l_j$ and using zero for a missing class. This adds zero color
difference externally. The new error is at most $\max(F'\rho,\rho)$
for child span $F'$. Each $l_j$ is zero or an internal price, so the
lifted price $\bar p$ has separation at least one and range $[0,2t]$.
A final lexicographic composition restores positive ranks.

\paragraph{Keeping the factors small.}
The chart at $b$ and mixed external columns uses at most $a$ pure red
choices because they are independent. Its basis matrix has the form
$I+LR$ with inner dimension at most $2a$. The changes to mixed
coefficients and the red parts of pure columns lie in the span of $X$,
and the missing unit columns are supported at the pure red choices.
Multiplying out gives
\[
 (I+LR)^{-1}=I-L(I+RL)^{-1}R .
\]
Invertibility of the small matrix follows by the same block elimination
as in \eqref{w:pack}. In these coordinates red columns still have
factors $X'Y$. Blue columns have form $e_j-\beta_j V'_j$ except at
the pure red positions, where the transformed $e_j$ is stored in a
separate panel of width at most $a$.

For a nonnegative red price vector $q$, take a maximum-price column
basis $N$ of $[Y\ I_a]$ with the added columns priced zero, and let
$d$ be its column prices. Every nonzero of $N^{-1}Y$ satisfies
$d_k\ge q_j$ by exchange. For nonnegative row bounds $s$ on $X'Y$,
a nonzero of $X'N$ gives $s_i\ge d_k$ because the selected column
comes from $Y$ or has price zero. Consequently the equality cut of
$X'Y$ equals the product of the equality cuts of $X'N$ and $N^{-1}Y$.
In any term with equal outer prices both inequalities are equalities.
For the blue part cut the exceptional panel at the blue price and
keep $\beta_j$ only for equal blue and red prices. This works because
a pure red selection gives a unit red column, while elsewhere either
$\beta_j=0$ or the two prices coincide. Freshly mixing the cut pairs
and applying the inverse formula again returns \eqref{w:pack}
(\code{Respect.trim_ok}, \code{Board.rebase_ok}). The same column
basis calculation evaluates row maxima without forming $X'Y$. For
any row of $X'$, the maximum price of a nonzero product with $Y$
or zero is the corresponding maximum on $N$, by the two inclusions
just proved. For internal blue columns the exceptional panel is
handled separately. These operations use comparisons, rank-revealing
elimination, and products with inner or outer blocks of size $O(a)$.

\subsection{Returning a certificate through many cuts}

A cut at tolerance $\rho\gg\tau$ need not give accurate prices at
scale $\tau$. The useful property is a gap large enough to survive
subsequent changes. Suppose the child parameters carry primes and
choose $C_0$ so that
\begin{equation}\label{w:policy}
\begin{split}
 A_0+m&\le A'_0,\qquad F'\le F,\qquad 2mC_0\le M',\\
 M+m(E'+2+M)&\le C_0-(E'+2).
\end{split}
\end{equation}
The first line permits projection and bounds the change of internal
prices. When $h=f^*$, replace the child certificate $z'$ temporarily by
\[
 z_0(e)=z'(e)-C_0\rho\,p(e)
       +E'\rho\,{\bf1}_{e\in f^*|_T}+c_0 ,
\]
where a common constant $c_0$ makes all entries nonnegative.
On an internal exchange kept in the child face, $p$ is unchanged
and every nontrivial entering column is unselected. The bonus therefore
covers a possible deficit $E'\rho$. On a removed exchange the subtraction
costs at most $2mC_0\rho$. Hence $z_0$ is dominant at $f^*|_T$.
Use Lemma~\ref{w:ext} for this tuple and $z_0$, and separately for
$b,p$. Both reliable events can be requested on the same fresh sample
by a union bound. The first lifted price has nonnegative slacks at
$f^*$, as does the second, $\bar p$, with slacks at least one on
arcs removed by its cut. Add $C_0\rho\,\bar p$ to the first, remove
the internal bonuses, and add $w_j$ on external red columns. The result
$z$ has $\partial z=w$. The last changes have range of width at most
$H=(E'+2)\rho$, so every slack is at least $-H$ and removed arcs have
slack at least
\begin{equation}\label{w:reserve}
 B_0=C_0\rho-H\ \ge\ M\tau+m(H+M\tau).
\end{equation}
When using shifted weights, restore the flat correction as well. It
changes no exchange slack in the current family. On branches where
the hint differs, only the face and approximation are needed.

\begin{lemma}[Repair, \code{repair_labels}]\label{w:repair}
Suppose a cut $P\supseteq P_1$ gives $z,H,B_0$ as above and the
remaining calls on $P_1$ give a face $P_2$ and prices $v$ satisfying
\eqref{w:bonds} there. Then one shortest-path computation produces
\eqref{w:bonds} for $P\supseteq P_2$.
\end{lemma}
\begin{proof}
Both price differences are $w$. Put $s_i=z(f_i^*)-v(f_i^*)$,
which is the same difference on the other color of $i$. For each
nontrivial arc of $P_1$ at $f^*$ entering the other color $e$ of pair
$j$, use an edge $i\to j$ of length
\[
 \lambda_{ij}=v(f_i^*)-v(e)-G_{ij},\qquad
 G_{ij}=\begin{cases}
 -E\tau & \text{if the exchange remains in }P_2,\\
 M\tau & \text{otherwise}.
 \end{cases}
\]
The lengths are nonnegative. Initialize distances with the possibly
negative seeds $s_i$ and take their shortest-path closure $d$.
The inequalities $d_j\le d_i+\lambda_{ij}$ give the desired slacks
in $P_1$ for $v(e)+d_j$ on endpoints of pair $j$.
Also $\lambda_{ij}\ge s_j-s_i-H-M\tau$ by the old slack bound.
A minimizing path can be simple, hence
$s_i-m(H+M\tau)\le d_i\le s_i$. Compared with $z$, an arc removed
in the first cut loses at most $m(H+M\tau)$, covered by
\eqref{w:reserve}. Equal shifts on a pair preserve the difference.
\end{proof}

A dense chart permits ordinary array-based shortest paths in $O(m^2)$
time by scanning all unsettled vertices and one row per extraction.
For a wide matrix the chart at the hint has red part of rank at most
$a$. Its alternative blue columns occupy at most $a$ exceptional
positions. Thus the matrix of alternative columns factors through
dimension $2a$. The two edge lengths are distinguished by equality
of the final price classes. This is the implicit graph used by
\code{Recover.sew_ok} in the search of Section~\ref{sec:search}.

\subsection{A quantile of the residuals}\label{w:quant}

For $3m\le2^j$, put $q_j=1500j$ and $D_m=4m+2$. Let
$N(v,d)=|\{i:|w_i-(\partial v)_i|>d\}|$. We need a quantitative
inconsistency test for fitting $w$ by differences of class values.

\begin{lemma}[Quantile, \code{Ball.quantile} and \code{Flag.fitter}]
\label{w:quantile}
For aligned $p$ and $0\le b\le m$, a deterministic computation returns
a flat $v$ and $\delta\ge0$ with
\begin{align*}
 N(v,\delta)&\le bq_j,\qquad
 \|v\|_\infty\le 2m\|w\|_\infty,\\
 \delta>0&\ \Longrightarrow\
 N(v',\delta/D_m)>b\quad\text{for every flat }v'.
\end{align*}
Its cost is $O(m^2+(b+1)m(j+1)^2)$.
\end{lemma}
\begin{proof}
Identify equal prices to form at most $2m$ vertices and use a directed
edge of prescribed difference $w_i$ from blue to red for each pair.
Paths may traverse an edge backwards with the sign reversed. A rooted
forest gives a candidate by summing along root paths. These paths have
at most $2m$ edges, giving the magnitude bound. If an edge within a
tree has residual $\Delta>0$ in absolute value, its two root paths
and the edge give a closed walk of at most $4m+1$ edge occurrences
with absolute signed sum $\Delta$. Any assignment has an error
strictly larger than $\Delta/D_m$ on this walk by telescoping. For
$b=0$ a spanning forest and the largest residual suffice.

For $b>0$ give the edges lengths $l_e=1$ initially. In each of $8bj$
rounds let $U_0=\sum_e l_e$, $h_0=U_0/(96b)$ and $R=4j/h_0$.
Build disjoint rooted trees of radius at most $h_0$ in these lengths,
with at most $R(2m+U_0)$ edges between trees. We give the construction
below. Ignore intertree edges and edges longer than $h_0$. The number
ignored is at most
\[
 R(2m+U_0)+U_0/h_0\le(12j+1)96b\le bq_j,
\]
since $U_0\ge m$. Take the maximum absolute residual on the remaining
edges, or zero if empty, and retain the best round, minimizing this
maximum. For a positive maximum double the lengths of all distinct
edges on its witnessing walk. The walk length is at most $3h_0$, so
after $k$ updates $U_0\le m(1+1/(32b))^k\le m\exp(j/4)$.
If the best maximum $\delta$ is positive, a proposed fit with at most
$b$ exceptions at $\delta/D_m$ must meet every walk in an exceptional
edge. The product of lengths on those exceptions is at least $2^{8bj}$
and at most $(m\exp(j/4))^b$, a contradiction.

To construct the trees, start at an unassigned vertex and grow in
the graph induced by the remaining vertices, using shortest arrival
times. At time $t$ let $d$ count frontier edges to unreached vertices.
Start a volume $V_0$ at one, increasing it by $d\,\Delta t$ between
events. Stop if $d\le R V_0$ at the next arrival or radius limit,
testing before admitting the arriving vertex. If the test fails,
$V_0$ at the end of the interval is at least the initial volume times
$\exp(R\Delta t)$, because
$1-R\Delta t\le \exp(-R\Delta t)$. Thus failure through $h_0$
would give $V_0\ge\exp(4j)>2m+U_0$. This is impossible. Each edge
contributes to the integrated frontier for at most its length and
only in the first tree reaching one endpoint. Summed over trees the
volumes are at most $2m+U_0$, which proves the boundary bound.
Exponentials enter only the analysis.

One can assign class representatives by $O(m^2)$ scalar comparisons.
Store incidences in lists and maintain the minimum scheduled arrival
in a binary tree with one leaf per edge. Admission updates incident
leaves, and closing a tree clears its frontier. Each edge is examined
a bounded number of times per round, each update changing $O(j+1)$
tree nodes. Predecessors and signed path sums take constant work per
admission. Scanning the edges and marking the two chosen paths takes
$O(m)$ additional work. This yields the claimed bound, including
all unsuccessful trials.
\end{proof}

\subsection{Sampling the quantile on a wide matrix}

The quadratic term in Lemma~\ref{w:quantile} is too large when $m$
greatly exceeds $a$. The following reduction uses the rank of $V$.
Call red $i$ visible if column $i$ of $V$ is nonzero, and blue $i$
visible if row $i$ of $V$ is nonzero. An invisible red column is a
loop, and an invisible blue position has its unit row supported only
there. Every basis must include the latter. Thus making each invisible
endpoint a singleton, by a lexicographic refinement, preserves alignment.

\begin{lemma}\label{w:visible}
At most $2a$ aligned price classes contain visible endpoints.
\end{lemma}
\begin{proof}
Use a transversal basis as a chart. A nonzero red entry identifies the
row price with the column price. Choose at most $a$ spanning red
columns. Any row with a red nonzero has a nonzero in one of these
columns. Thus all visible reds and all selected columns in these
rows have one of at most $a$ prices. Add the prices of the at most
$a$ unselected blues. If a selected visible blue $i$ is not yet
accounted for, its row has no red nonzero and no other blue nonzero.
Multiplying this chart row by the mixed identity in \eqref{w:pack}
shows that row $i$ of the inverse basis matrix is the $i$th unit row.
The original row $i$ of $V$ must then vanish, a contradiction.
This is the argument of \code{Survey.few}. The visibility tests use
spanning panels for $V$ and its transpose.
\end{proof}

Call a pair active if both endpoints are visible. An inactive pair can
be fitted exactly by changing a singleton, choosing blue value zero
if both are singletons. Consider all possible sets of active exceptions
as the flat vector and threshold vary. Each is determined by the signs
of $2m$ strict affine inequalities in at most $2a+1$ variables, the
visible class values and one threshold. Their number is at most
$(3m)^{2a+1}$. Indeed more than $d=2a+1$ linear parts have a nonzero
dependence. Orient its coefficients to have at least one positive
coefficient. Requiring precisely the positive coefficients' inequalities
to be strict and the rest nonpositive makes the corresponding weighted
sum positive. The complementary prescription makes it nonpositive.
Both cannot hold for different parameters because the sum is constant.
Thus no $d+1$ tests are shattered. On deleting a test, patterns that
occur with both outcomes have shattering dimension at most $d-1$,
and the projected patterns have dimension at most $d$. Induction gives
at most $\sum_{i=0}^d\binom{2m}{i}\le(2m+1)^d$ patterns.

For $3m\le 2^J$ and $b>0$, take $s<m$ independent samples with
replacement satisfying
\[
 sb\ge m\bigl(J(2a+1)+\ell+1\bigr).
\]
Reduce a uniform $\lceil\log_2 m\rceil$-bit index modulo $m$.
Each pair has probability between $1/(2m)$ and $2/m$.
Set $z=\lfloor sb/m\rfloor+1$ and $\beta=\min(s,8z)$.
With failure probability at most $2^{-\ell}$, every possible active
exception set $T$ satisfies, for its sample count $X_T$,
\begin{equation}\label{w:typical}
 |T|\le b\ \Longrightarrow\ X_T\le\beta,\qquad
 X_T\le\beta q_J\ \Longrightarrow\ |T|\le b q_{128J}.
\end{equation}
In the first case its mean is at most $2z$. When
$|T|>bq_{128J}$ the mean is at least $32zq_J$ since $z\le2sb/m$.
For a sum of independent indicators of mean $\mu$,
$\mathbb E\,2^{X_T}\le e^\mu$ and
$\mathbb E\,2^{-X_T}\le e^{-\mu/2}$ by multiplication of the
one-trial factors. Markov's inequality therefore bounds each forbidden
tail by $2^{-z}$. Summing over the patterns proves \eqref{w:typical}
(\code{Survey.universal}).

Run Lemma~\ref{w:quantile} on the sampled pairs with budget $\beta$.
Extend by equal class values, using zero on missing classes, then fit
inactive pairs exactly. The magnitude bound is preserved because
$2s+1\le2m$. The second implication of \eqref{w:typical} bounds the
full exception count. Conversely a full fit with at most $b$ errors
at $\delta/D_m$ could first fit inactive pairs exactly, then restrict
to the sample with at most $\beta$ errors at $\delta/D_s$, contradicting
sample hardness if $\delta>0$. This gives the lemma with index $128J$.
Computing on $s$ pairs and extending by scalar lookups costs at most
$O(ms(J+1)^2)$ in addition to finding visibility. When $s=m$ use the
full deterministic fit. Simultaneity in \eqref{w:typical} justifies
using the same sample for the successive tests of a fixed residual,
by a union bound over their budgets.

\subsection{A round and its progress bound}\label{w:round}

For a partition into price classes write
\[
 \Phi(p)=\sum_e \lceil\log_2 |[e]_p|\rceil\le 2mj .
\]
Refining prices cannot increase $\Phi$. Suppose every flat vector for
$p$ has more than $b$ errors at radius $d$. If a refinement $p'$
admits a flat vector fitting all pairs at $d$, then
\begin{equation}\label{w:potential}
 \Phi(p)-\Phi(p')\ge b+1 .
\end{equation}
Indeed, in each old class copy the value on the unique new subclass
of strictly more than half the size, using zero if there is none.
Every new error uses an endpoint in a subclass of at most half the
old size. Each such endpoint loses at least one in the potential and
belongs to just one pair. This proves \code{Hard.progress}.

We give the round explicitly. Take $j=L$ for local calls and $j=128J$
for wide calls, with $L\ge128(128J+4)$. Put
\[
 D_0'=112(L+4),\qquad g=D_0'(L+2),\qquad
 2^{D_0'}\ge D_m F.
\]
The last inequality holds for the parameters below. The initial
partition has one class. Each round starts with aligned prices $p$
and the original weights of this call. Let $H_0=\Phi(p)$.
\begin{enumerate}
\item Fit the weights with budget $k$, obtaining $v,\delta$, and set
$\rho=\max(\tau,\delta)$. Recursively solve the unrestricted problem
on the $\min(m,kq_j)$ largest absolute residuals of $w-\partial v$
at tolerance $\rho$. All outside residuals are at most $\rho$.
Lift, restore $v$ and compose the prices. For $k=0$ skip the projected
call. Either way there is now an aligned refinement $p_1$ and a flat
$u$ with $\|w-\partial u\|_\infty\le F\rho$.
\item Set $b=k+1$ and $\sigma=\rho/2^{D_0'}$. If $\sigma\le\tau$,
finish on all pairs at tolerance $\tau$ with the bounded-precision
routine on $w-\partial u$. Otherwise, if $b\ge m$ accept $u$ at
$\sigma$. For $b<m$ fit $w-\partial u$ on $p_1$ with budget $b$.
If its threshold is at most $\sigma$, accept $u$ plus this correction.
On failure double $b$, divide $\sigma$ by $2^{D_0'}$, and repeat this
step with the same $p_1,u$.
\item For accepted correction $\hat u$, let $s$ count residuals
exceeding $\sigma$ in absolute value. Choose the largest residuals
up to the next power of two covering $\max(1,s)$, capped at $m$.
On that projection run the bounded-precision routine at $\sigma$.
Lift and restore $\hat u$. Continue on the new face, and repair the
two saved certificates in reverse order on return.
\end{enumerate}

These steps describe a round on a successful history. The checks in
Section~\ref{sec:heights} also specify the behavior on other histories.
A singular dense projection passes the zero matrix to the child.
A rejected factored projection skips the child call and returns the
saved parent dictionary with three zero price arrays. A failed lift
in either representation gives the same return value.

There are at most $j$ failed tests since $2^j\ge m$. The candidate
residual norm is at most $(4m+1)F\rho$ by the magnitude bound in
Lemma~\ref{w:quantile}. As $\sigma\ge\rho/2^{D_0'(j+1)}$, this is
at most $2^g\sigma$, including when $\rho=0$. The terminal case
uses the larger tolerance $\tau$. Each projection and repair has
the required input by \eqref{w:policy} and the preservation of
transversal value differences under flat shifts.

For a continuing round let $p_2$ be its final refinement. It has a
flat correction fitting all weights within $F\sigma$. Since
$\sigma>\tau$, we had $\rho=\delta>0$ and $F\sigma\le\delta/D_m$.
Apply \eqref{w:potential} to the first fit to get
$H_0-\Phi(p_2)\ge k+1$. Also $b\le2(H_0-\Phi(p_2))$. For the
initial budget this follows at once. Otherwise the last failed fit
had budget $b/2$ and threshold greater than $2^{D_0'}\sigma$.
Subtracting $u$ from the final correction and applying
\eqref{w:potential} at $p_1$ proves the claim. Thus
\[
 s\le 2q_j(H_0-\Phi(p_2)),\qquad
 R_j\le 1+\left\lfloor\frac{2mj}{k+1}\right\rfloor,\qquad
 \sum_{\rm continuing} s\le4mjq_j ,
\]
where $R_j$ counts all rounds. Any singleton refinements for sampling
only decrease the potential. These inequalities are the accounting in
\code{GoalScale}, \code{Flag.pays_next} and \code{Flag.combine}.
They also cover repeated zero residuals. No ratio of input magnitudes
enters the bound.

To conclude correctness, induct on the remaining number of rounds,
assuming correctness of the unrestricted child call. The terminal
digit call supplies the transversal and the final approximation.
On returning across a cut, the final transversal and the reference
belong to the smaller family, hence also to the larger one. Compose
the two exposing prices by lexicographic ranks. The correction is
still flat because every new class lies in a class of each constituent
price. If the suffix solved shifted weights, add the shift back to
both the correction and the certificate before applying
Lemma~\ref{w:repair}. This preserves the suffix error bound and gives
the two certificates identical color differences. Induction therefore
returns the full contract at the original tolerance, even when several
successive cuts used much larger tolerances.

\subsection{Closing the time recurrence}\label{w:time}

Hereafter $u$ denotes an integer size parameter, with
$a\le u^{20}\le2^{30}a$. Assume $3m\le2^J$, $a\le m$,
$L\ge128(128J+4)$, and $\ell=200(L+4)$. In the wide regime we
also assume $a\ge 2^{1000}$ and $u\ge30000\cdot128J$. The reduction
to these dimensions and the accounting of failure events are given
separately. We suppress polynomial factors in $L+4$ in this subsection.

For clarity, the following are the base-two logarithms of the four
parameters $(A_0,E,M,F)$. Put $x=L+4$ and $y=128J+4$. In local
calls use
\[
 ((8-d)x,10x,(100-10d)x,110x),\qquad 0\le d\le4,
\]
where $d=0$ is available for projected digit calls and unrestricted
children have smaller $d$. In wide calls of depth allowance $i$ use
\[
 (4x-iy,10x,60x-2iy,110x),\qquad 0\le i\le100.
\]
The local parameters at $d=4$ cover the wide ones whenever the smaller
problem enters the local regime. For a local parent take
$C_0=M2^x$, and for a wide parent take $C_0=M2^y$.
Indeed $2^x,2^y\ge8(m+1)$, the ratio of child to parent margins is
at least $2^{2x}$ or $2^{2y}$ respectively, and the allowed input
loss increases by a factor of at least $2^x$ or $2^y$.
Since $M\ge E'=E$, these inequalities imply \eqref{w:policy}.
The exponents also give $E,M\ge A_0+3m$, $F\ge2mM$, and the asserted
stride bound. The powers are constructed by successive doublings
(\code{Tiers.fits}, \code{Scale.bridge}).

For a per-pair allowance $W$, suppose the work in a round apart from
projected solves is bounded by $(k+1)W$ up to logarithmic factors.
If each projected solve costs its size times $W$, the first projections
cost at most $R_j k q_j W$ in total. The continuing digit solves cost
at most $2W\sum(s+1)$, and the terminal one costs $mW$. Thus the total
is $\softO(mW)$ by Section~\ref{w:round}. Tapes must be bounded even
for branches whose success was not proved. For each possible dyadic
size the digit routine has its own tape bound, and we pay for all
$O(j+1)$ options in each round. A bound $(k+1)W$ per option is enough.
The explicit recurrence for both resources uses the multiplier
$10^5(j+4)^2$ on $W$ (\code{Local.round_bound},
\code{Local.tape_bound}).

\paragraph{Dense calls.}
Use an auxiliary parameter $v$ with $m\le v^{10}$. For $d=3,2$
take $k=\lfloor m/v^2\rfloor$ and $j=L$. The respective unrestricted
child sizes are at most $v^8 q_L$ and $v^6 q_L^2$. At $d=1$ use
$k=0$. The square products and elimination of Section~\ref{sec:products}
cost $\softO(m^2 v^3)$ per round, since $m^{0.251}\le v^3$.
This covers the full quantiles and graph scans. At the upper two
levels $m^2 v^3\le(k+1)v^{15}$, and at the bottom it is at most
$q_L^4v^{15}$. A digit solve on $s\le v^{10}$ costs
$\softO(s^{5/2})\le\softO(sv^{15})$ by Section~\ref{sec:search}.
Its random input for the search is bounded by $\softO(s)$.
Starting at the bottom proves a bound
$O(mv^{15}(L+4)^{17})$ for the dense routine
(\code{Tiers.paired}).

\paragraph{Near the rank.}
If $m^{10}\le a^{11}$, then $m\le u^{22}$. At $d=4$ use
$k=\min(m,\lfloor m/u^2\rfloor+1)$, $j=L$. The first projection
has size at most $2u^{20}q_L$ and so admits the dense algorithm with
$v=3000(L+4)u^2$. This gives cost $\softO(u^{30})$ per projected
pair. The full matrix work is bounded by
$\softO(m^2u^6)\subseteq\softO(mu^{28})$ since
$m^{0.251}\le u^6$. For a digit solve of size $s\le a$ one may
materialize the restricted matrix and use the dense search.
For $s>a$ use the rank-sensitive search of Section~\ref{sec:search}.
Both give time $\softO(su^{30})$ and tape at most
$\softO(mu^{28}+u^{30})$ including the change of representation.
As $m\le(k+1)u^2$, the recurrence proves $\softO(mu^{30})$
for both resources (\code{Skin.Local.run}).

\paragraph{Far above the rank.}
Suppose $m^{10}>a^{11}$ and $m\le au^i$ for $1\le i\le100$. Set
\[
 j=128J,\qquad k=\min(m,a+\lfloor m/u^2\rfloor+1),\qquad
 s_0=\min(m,u^2[J(2a+1)+\ell+1]).
\]
Use $s_0$ samples for fits with budget $b\ge k$. We have $m\le ku^2$,
so the sample requirement holds when $s_0<m$. Also
$(u^2a)^{10}\le2^{30}a^{11}<8^{10}m^{10}$, whence $ku^2\le17m$.
The first projection has size at least $a$ and at most
$kq_{128J}\le m/u\le au^{i-1}$. Thus induction reaches the near
case, since $m\le a$ at depth allowance zero.

The sample size is $\softO(u^{22})$. Thus the sampled tests cost
$\softO(mu^{22})$ plus the visibility calculations. Matrix products
and elimination for the factors use $O(1+m/a)$ blocks of side $O(a)$,
up to logarithmic factors, costing $\softO(ma^{1.251})$.
The implicit graph repair and the operations on the factors together
fit within $\softO(mu^{28})$ per round
(\code{Rates.repair}, \code{Rates.auxiliary}, \code{Rates.lifting}).
Digit calls use the same bounds per pair and per tape as above, now
using the wide search for sizes above the near range. In particular
$mu^{28}\le(k+1)u^{30}$ pays even for unused options.

More explicitly, for a sufficiently large fixed multiple $B$ of $L+4$
and the thin-product exponent $D$ of Section~\ref{sec:products},
the induction uses $W_i=B^{D+50+3i}u^{30}$ per pair.
The nonrecursive allowance $mB^{40}u^{28}$ fits in $(k+1)W_{i-1}$
and $10^5(128J+4)^2W_{i-1}\le W_i$. This proves the bound $mW_i$
on good executions and on the unconditional tape allocation
(\code{Skin.Long.Rates.solve}). Since $u^{30}\le 2^{45}a^{3/2}$,
the dependence on rank is as claimed. The independent check and the
time limit in Section~\ref{sec:field} handle unsuccessful executions.
\section{Priced search on pairs}\label{sec:search}

The search used by the weight reduction of Section~\ref{sec:weights} has
two resources, the number of times the prices change and the number of
pivots between price changes.  Both must be bounded in terms of the red
rank.  Charging even one full dense dictionary scan to every price change
would lose this distinction.

Write $m$ for the number of groups and $a$ for the red rank bound,
$1\le a\le m$.  A label $e$ is a choice of color in group $g(e)$.
In blue, red order, the factored search uses
\[
 D=[\,I-X Y\operatorname{diag}(s)\mid XY\,],
 \qquad F=[\,I\mid I\,],
 \qquad X\in\K^{m\times a},\quad Y\in\K^{a\times m}.
\]
Here $s$ denotes the vector $x$ of~\eqref{w:pack}, reserving $x$
below for row prices.  The dense search allows any $m\times 2m$
matrix $D$ and takes $a=m$.  A transversal is a common basis.  We assume one
exists.  Write
$u(S)=\sum_{e\in S}u_e$, and lift a group price $\pi$ to labels by
$\bar\pi_e=\pi_{g(e)}$.  Orders used to select an extremum break ties by
index.  Suppressed factors are polynomial in the logarithmic scale $J$
of the enclosing construction.

\subsection{A digit and its initial dictionary}\label{s:digit}

The digit invariant consists of a transversal $S$ and integral group
prices $\pi$ such that, for every basis $T$ of $D$,
\begin{equation}\label{s:mild}
 (u-\bar\pi)(T)-(u-\bar\pi)(S)\le |T\setminus S|.
\end{equation}
Initially $u=\pi=0$ and any transversal witnesses the inequality.  Its
identity need not be supplied to the algorithm.  To obtain an explicit
initial solution, the algorithm first runs the refinement below at zero
weights, with zero perturbation.  Its proof uses only $|\eta_e|\le1$.
For real weights $w$
with $|w_e|\le W=2^j\rho$, start at $(u,t)=(0,w)$ and repeat $j$ times
\[
 \eta_e=\begin{cases}1&t_e>0,\\-1&t_e\le0,\end{cases}
 \qquad (u,t)\longleftarrow (2u+\eta,\,2t-W\eta).
\]
After $i$ steps $2^iw=Wu+t$ and $|t_e|\le W$, by substitution on either
side of zero.  Thus $|w_e-\rho u_e|\le\rho$ at the end.  This takes a
constant number of scalar operations per label per step, including when
$W=0$.  We now show how to restore~\eqref{s:mild} for $z=2u+\eta$.

\begin{lemma}\label{s:warm}
In the factored search let $v=z-2\bar\pi$.  If $T$ maximizes $v$
among the left bases, then
\[
 V_0:=v(T)+2\sum_g\pi_g\le z(S)+8a .
\]
There is an initial pair of dictionaries with at most $a$ unfilled slots
on either side and total row price $V_0$.
\end{lemma}
\begin{proof}
An independent set has at most $a$ red labels, by factorization through
$Y$.  The union of two independent sets contains at most $m$ blue and
$2a$ red labels.  Consequently $|S\setminus M|\le 2a+f$ for any left
independent $M$ of size $m-f$.  In particular each of $T\setminus S$ and
$S\setminus T$ has size at most $2a$.  Twice~\eqref{s:mild} costs at most
$4a$ and the digit perturbation costs at most another $4a$.  On $S$ the
group prices sum to $\sum_g\pi_g$, proving the bound.

Here is a way to construct $T$ using only narrow matrices.  Add a common
constant $c$ making all original scores $v_e+c$ positive.  Select a
decreasing-score greedy basis $G$ of $[\,Y\mid I_a\,]$, using shifted red
scores on $Y$ and zero on the auxiliary columns.  Let $\tau$ be its vector
of selected scores.  In $B=G^{-1}Y$, a nonzero $B_{ig}$ implies
$\tau_i\ge v_{\mathrm{red},g}+c$, since replacing the $i$th basis
column by $Y_g$ is then possible.  Put $Z=XG$ and
$H=B\operatorname{diag}(s)$.  Consider
\[
 P=[\,I-ZH\mid Z\,],\qquad
 P^*=[\,Z^{\mathsf T}\mid (HZ-I)^{\mathsf T}\,].
\]
Their row spaces are orthogonal and have dimensions $m,a$ respectively.
Indeed the columns of $P$ span the identity, and $Zb=0$ and
$(HZ-I)b=0$ force $b=0$.  Give the columns shifted blue scores followed
by $\tau$.  Select a minimum-score greedy basis of $P^*$.  Its complement
is a basis of $P$, as is seen by ordering columns so that the normalized
dual reads $[\,N\mid I\,]$.  The normalized primal then reads
$[\,I\mid -N^{\mathsf T}\,]$.  Each nonzero primal entry has row score at
least its column score, by the minimum-basis exchange inequality in the
dual.  This property persists on substituting $ZB$ for the red block
$Z$, by the inequality for $B$.  Every row meets an original column since
$D$ has full rank.  Thus every selected row score is positive and no
auxiliary column was selected in the primal.  We have obtained an actual
basis $T$ of $D$.  Subtracting $c$ preserves domination, which proves
optimality by matching each column of any competing basis to a distinct
nonzero row in its determinant expansion.

Keep all selected blues as common labels.  Their columns are unit vectors
in the normalized left dictionary and occupy distinct groups on the right.
Leave the other slots unlabeled, including the left slots of selected
reds.  Give left rows their selected $v$-scores $x_i$, and right rows
$y_j=2\pi_j$.  There are at most $a$ unlabeled rows on each side.
\end{proof}

The two greedy passes use sorting and ordered elimination with only $a$
rows.  One can keep the blue identity contribution separate from the
product in the normalized dictionary.  The narrow products, basis
inversions and ordered profiles cost $\softO(m a^{1.251})$ by the
bounds of Section~\ref{sec:products}.  The formal steps are
\code{Copanel.difference}, \code{Mild.energy} and \code{Fit.real_basis}
in the warm initialization, and \code{Rounded.more} for signed digits.

\subsection{Repricing and blocking}\label{s:phase}

Let $C$ and $R$ be the current row-equivalent versions of $D$ and $F$.
The common labels $M$ are distinct unit columns on both sides.  Join the
two slots of each matched label by a link from right to left.  The
deficiency $f=m-|M|$ counts free slots on either side.  We maintain the
following conditions for split prices $p_e+q_e=z_e-1$ and integer heights
$A_i,B_j,c_e$.
\begin{align*}
 C_{ie}\ne0 &\ \Longrightarrow\ x_i\ge p_e,
       && x_i=p_e\ \Longrightarrow\ A_i>c_e
          \quad\text{on this support},\\
 R_{je}\ne0 &\ \Longrightarrow\ y_j\ge q_e,
       && y_j=q_e\ \Longrightarrow\ c_e>B_j
          \quad\text{on this support}.
\end{align*}
For a match $(i,e,j)$, we require $x_i=p_e$, $y_j=q_e+1$,
$A_i=B_j$ and $c_e=0$.  In the factored search start each digit
from Lemma~\ref{s:warm} with $p=v$, $q=z-v-1$, all row heights
one and all label heights zero.

The dense search starts the zero-weight pass with the supplied
matrices and $x=y=p=0$.  At each subsequent digit keep the left
dictionary and take $x=2x^{\rm old}$ and $v=p=2p^{\rm old}$.
Normalize the right dictionary at a maximum-score basis for $z-v$,
giving each row its selected score $y_j$.  This only permutes the
rows of the partition matrix.  In every dense pass clear the matching,
set $q=z-p-1$ and give rows and labels heights $3m+3$ and $3m+2$,
respectively.  The left domination follows by doubling, and the right
one holds with slack at least one by basis exchange.
For the new initial total row price $V_0$ we have
\[
 V_0\le 2u(S)+3m\le z(S)+4m .
\]
Indeed $z_e-2p_e^{\rm old}\le 2y_j^{\rm old}+3$ on each old right
support.  The chosen basis uses each old right row once, and the old
full matching gives $\sum_i x_i^{\rm old}+\sum_j y_j^{\rm old}=u(S)$.
The zero-weight pass satisfies the bound directly with $v=0$.
These initializations are \code{Layer.origin_budget} and
\code{Layer.begin_budget}.

Give the arcs $i\to e$
and $e\to j$ the corresponding nonnegative slacks, and links length zero.
A tight path uses only zero lengths.  Call the state closed if no tight
path runs from a free left row to a free right row.  The initial state is
closed since all right slacks are positive.

\begin{lemma}\label{s:adjust}
In a closed state of positive deficiency a shortest-path adjustment of
positive integral size $\delta$ makes a tight path available.  It reduces
$V=\sum_i x_i+\sum_j y_j$ by $f\delta$.
\end{lemma}
\begin{proof}
Ignore lengths for the moment.  If no free right row were reachable, the
reachable left and right sets $U,V'$ would satisfy $|U|=f+|V'|$, since
every reached right row is linked and all other reached left rows are
sources.  A transversal has nonzero permutation terms in both dictionaries.
Composing the two permutations injects $U$ into $V'$, a contradiction.

Let $d$ be the distances from all free left rows and $\delta$ the least
distance of a free right row.  Then $\delta\ge1$ by integrality and
closure.  Put $\lambda_h=(\delta-d_h)_+$, zero for unreachable vertices.
Linked rows have identical distances because the link is the only way
to enter the matched left row.  Set
\[
 x'_i=x_i-\lambda_i,\qquad y'_j=y_j+\lambda_j,\qquad
 p'_e=\min\bigl(\{p_e\}\cup\{x'_i:C_{ie}\ne0\}\bigr),\qquad
 q'_e=z_e-1-p'_e .
\]
For an arc pair $i\to e\to j$ the triangle inequality gives
$\lambda_i-\lambda_j\le x_i+y_j+1-z_e$, with equality on a shortest
source-to-sink path.  This proves both dominations and tightness on that
path, using also $y'_j\ge y_j$.  Unit support gives the match equalities.
The changes on linked rows cancel, leaving $f$ decreases of $\delta$.

To restart the height order use lexicographic keys
$(x_i-x'_i,A_i)$, $(p_e-p'_e,c_e)$ and $(y'_j-y_j,B_j)$.
A tight half-arc after the change weakly decreases the first coordinate,
and equality implies old tightness, hence strict decrease in the second.
Linked keys coincide.  Only right row keys need to be counted to compress
the order.  For a key $h$ write $n(h)$ for the number of right keys
strictly below it.  Use $L+2n(h)+1$ on rows and $L+2n(h)$ on unmatched
labels, where $L=3m+2$.  On a tight right arc its endpoint itself
contributes to the difference of the counts.  Matched labels retain zero.
This proves the required inequalities with room above for a height
$T_*=L+2m+2$.
\end{proof}

A blocking search begins with these heights.  Call heights at least $L$
active.  Start at the highest active free left row.  At a left row take
the highest active tight label and at that label the highest active tight
right row.  Follow a link if present, keeping the chosen triples on a
stack.  If a choice fails, retire its source at the next unused low
height, in increasing order starting at one.  Retiring a matched left row
also lowers its right mate.  Backtrack to the preceding choice.  The
outgoing tight neighbors of the retired vertex are already lower, and
decreasing a target preserves its incoming inequalities.  Each failure
uses up a row or a label, so the low heights suffice.

\begin{lemma}\label{s:pivot}
When a free right row is reached, the chosen triples can be pivoted in
reverse order.  A path of $b$ triples increases $V$ by $b$ and reduces
$f$ by one.  The blocking search terminates closed, with strictly smaller
deficiency than at its start.
\end{lemma}
\begin{proof}
For $(i,e,j)$ pivot both dictionaries on the indicated entries, matching
the new unit columns, displacing any previous match in the slot and
raising $y_j$ by one.  Assign $A_i=B_j=T_*$ and $c_e=0$.  A new nonzero
in a different left row comes from the correction in
\[
 C'_{uh}=C_{uh}-C_{ue}C_{ih}/C_{ie}\qquad(u\ne i).
\]
Thus $x_u\ge p_e=x_i\ge p_h$.  If it is tight, both inequalities
are equalities and maximality gives $c_h\le c_e<A_u$ in the old order.
The corresponding right calculation gives
$y_v\ge q_e=y_j\ge q_h$ and, in case of equality, $B_v\le B_j<c_h$.
There is no tight incoming arc to the boosted row.  The pivot column
has unit support, so the new match satisfies all conditions.

For an earlier stacked triple $(u,h,v)$, we have
$c_h>B_v\ge A_i>c_e>B_j$.  Losing its left pivot would require
$C_{ue}C_{ih}\ne0$.  Domination and tightness of the two chosen entries
would force $x_i=p_h$, hence $A_i>c_h$, impossible.  The right
cancellation would likewise require $c_e>B_v$.  Any newly tight choice
at the earlier row or label has height bounded by the corresponding
later choice, by the fill calculation above.  Thus the earlier triple
remains maximal.  Induction unwinds the entire stack.  Every internal
displacement is filled by the next pivot and the two free ends are
consumed.  Only the $b$ unit boosts change the price sum.

For termination, twice the number of active left rows and active labels
combined, less the stack depth, decreases strictly on advancing or
retiring and also pays for unwinding, since each pivot retires its label.
There are at most $6m+1$ search steps up to the final test.  At termination
free roots are low and free sinks still high, excluding a tight path.  If
no augmentation had occurred, only heights would have changed, preserving
the tight path of Lemma~\ref{s:adjust}.
\end{proof}

These are the local invariants \code{Layer.Good} and
\code{Layer.BestArc}.  The formal pivot argument separates fill
(\code{Good.afterL}, \code{Good.afterR}) from cancellation
(\code{BestArc.preserve}) and from stack progress
(\code{Running.progress}).

\subsection{Bounding the entire digit}\label{s:account}

\begin{proposition}\label{s:bound}
Write $f_t$ for the deficiency entering phase $t$, $\delta_t$ for its
adjustment and $b_t$ for its total number of pivot pairs.  The number
$P$ of phases is $O(\sqrt a)$, and
$\sum_t(f_t+b_t)=O(a\log(2a))$.  The final prices and transversal
satisfy~\eqref{s:mild} with $z$ in place of $u$.
\end{proposition}
\begin{proof}
Let $\Delta_t=\sum_{i=1}^t\delta_i$.  Immediately after repricing, before
the first pivot of phase $t$, we claim
\begin{equation}\label{s:envelope}
 z(S)-3a\ \le V\ \le V_0-f_t\Delta_t .
\end{equation}
For the lower bound match the columns of $S$ to nonzero rows on each
side by determinant terms.  Matches in $S\cap M$ are forced and contribute
exactly $z_e$.  Each remaining pair contributes at least $z_e-1$, and
$|S\setminus M|\le 2a+f_t\le3a$.  In the dense search use the
sharper lower bound $z(S)-m$, since $|S|=m$.

For the upper bound regard each free slot of the initial dictionary as
a private unit column.  At the end of an augmentation, the remaining free
slots are a subset of the previous free slots.  Their private columns
remain units since pivoting in another row preserves those columns.
Consequently $M$, completed by the surviving private columns, is a
basis in each initial dictionary.  This follows also by undoing the
invertible row operations in the current completed dictionary.
In a nonzero permutation term for the left completion the initial
row prices outside the surviving free slots therefore sum to at least
$v(M)$.  On the right the corresponding sum is at least $(z-v)(M)$
by the initial right domination with slack at least one.
The current matched rows contribute exactly $z(M)$.  The surviving free
right prices are unchanged and every surviving free left price has
fallen by $\Delta_t$.  Adding proves the upper bound, which holds also
after the last augmentation with deficiency zero.

Thus $f_t\Delta_t\le U$, with $U=11a$ by Lemma~\ref{s:warm}
in the factored search and $U=5m$ by the two dense bounds above.
The $f_t$ strictly decrease and $\Delta_t\ge t$.  At most
$\lceil\sqrt U\rceil$ phases have index at most $\sqrt U$, and all later
deficiencies are at most $\sqrt U$.  Also
$\sum_t f_t\le U H_P$ where $H_n=\sum_{i=1}^n1/i$.  Since the final
price sum is at most $V_0$, Lemmas~\ref{s:adjust} and~\ref{s:pivot} give,
with $f_{P+1}=0$,
\[
 \sum_{t=1}^P b_t
 \le\sum_{t=1}^P f_t\delta_t
 =\sum_{t=1}^P(f_t-f_{t+1})\Delta_t
 \le U\sum_{t=1}^P\frac{f_t-f_{t+1}}{f_t}
 \le U H_{f_1}.
\]
The last inequality charges the integers $f_{t+1}+1,\ldots,f_t$ once
each.  Empty sums cover an initially complete dictionary.

At termination take $\pi_g$ to be $y_j$ for the row matched to
group $g$.  The right matrix remains a row permutation of the
partition matrix because the right pivots are on unit columns.  In a
nonzero permutation term of a competing left basis, each common label
uses its matched row at equality.  Every other label satisfies
$z_e-\pi_{g(e)}\le p_e+1\le x_i+1$.  Summing gives~\eqref{s:mild}.
\end{proof}

The bound on the price sum is \code{Layer.Anchor.main}.  The formal
accounting uses \code{At.debit}, \code{Joint.balance} and
\code{Layer.digit}.  In particular, no per-phase bound on the number
of pivots is substituted for the sum over the digit.

\subsection{Implementing the price adjustment}\label{s:oracle}

In the factored search suppose that, on unmatched columns,
$C_{ie}=\langle u_i,v_e\rangle$
in dimension $d$.  The partition matrix allows a direct shortest-path
implementation.  A matched label leads only back to its own row with
cost one.  Discard these loops.  A settled left row offers the key
$d_i+x_i$, where $d_i$ is its distance, and an unmatched label offers
$y_{g(e)}+1-z_e$.  The sum is the length of the tentative path through
that label, provided the dot product is nonzero.  The destination is the
group, which either is free or routes to a unique left mate.  Use a hop
count as a secondary coordinate, incremented once per row-to-group
step.  This order is compatible with adding a common suffix.

Settle the cheapest available crossing from a settled source to an
unsettled destination, starting with all free left rows.  The first
crossing of a shortest path proves the correctness of this rule by
induction, since the remaining arcs have nonnegative length.  A group
settlement can remove its incident targets or pass through an
intermediate label event.  Each event is processed once, and each
routed row becomes a source once.  After the first minimum free group is
found, distances at least $\delta$ give zero adjustment.  The
implementation in \code{Portal.run_ok} reconstructs the row prices and
then recomputes the split prices and compressed heights.  For a column,
the minimum incident row price is obtained by the same ordered support
query described below, with a matched column handled directly.
Sorting and binary searches implement all counts of smaller keys.

\paragraph{An ordered support query.}
Sort targets by key, keeping only the currently enabled ones in a
balanced tree.  For each of $\ell$ independent bit masks store at each
node the sum of the enabled vectors in that node selected by the mask.
Test a node against $u$ by taking $\ell$ dot products and accepting if
one is nonzero.  For a fixed nonempty support, condition on all bits in
one mask except the bit at a fixed nonzero dot product.  The two sums
differ by a nonzero element of $\K$, so at most one vanishes.  This works
in characteristic two as well.  Thus the probability of missing the
support is at most $2^{-\ell}$, and an empty support always tests empty.
Descent to the first supported target and changing a leaf each cost
$O((d+1)\ell\log(2m))$ scalar operations.  The construction at $b$
leaves costs $O(b(d+1)\ell+b\log(2b))$ by summing children and sorting.
The tests sharing masks can be dependent.  For fixed inputs consider the
queries on the ideal execution with exact support tests.  Any first
error occurs at one of these fixed queries.  A union bound on this
trace suffices, as in \code{Sketch.detection}.

\paragraph{Maintaining the minimum crossing.}
Use the incremental closest-pair idea of Eppstein~\cite{Eppstein}.
Sources are inserted and targets deleted.  A binary counter stores
blocks of source registrations.  To rebuild a block, process its sources
in a fixed order.  A source $u$ claims the best supported target $v$
still unclaimed in this block, if one exists.  Store at $v$ both its
claimant and a minimum incoming edge to $v$ from the \emph{entire}
block.  The latter is found with a second ordered tree on the sources.
Temporary deletions for the claims are local to the rebuild.

For any supported pair $(u,v)$ at build time, either $v$ was already
claimed when $u$ acted, or $u$ claimed a target of cost at most that of
$v$.  In the first case the stored incoming minimum at $v$ suffices.
In the second case the incoming minimum at the target claimed by $u$
suffices.  Thus deletion of a target can destroy coverage of a surviving
pair only for its claimant, at most one source per block.  Reinsert all
such claimants with the next batch.  Old registrations are harmless
because sources persist.  A merge rebuilds coverage for all registrations
in its blocks.  This proves that the least stored incoming edge is an
actual minimum crossing.

There are $O(m)$ events, each inserting a padded batch of logarithmic
size, including displaced claimants.  At each binary level each
registration participates in at most one rebuild.  The work of a
rebuild is proportional, up to logarithms, to its block size times
$d+1$, since each claim and incoming minimum uses one tree descent.
The minimum of occupied cells is maintained by tree updates.  This proves
a cost $\softO(m(d+1))$ per price adjustment, including construction and
price readout.  The coverage condition is \code{Conga.Covers}, the
counter is developed in \code{Conga.amortized}, and the bound including the
restart is \code{Portal.time_le}.

\subsection{Two levels of delayed pivots near full rank}\label{s:near}

For $m^{10}\le a^{11}$ we use a representation that relies only on
$m^9\le a^{10}$.  Let $K_0=\Theta(m^{6/10})$ and
$K_1=\Theta(m^{3/10})$ be powers six and three of a rounded tenth
root.  In particular $K_0K_1=O(a)$.  We describe the two levels because
a representation permitting fast entry queries alone would not provide
the ordered support queries needed for blocking.

Let $A$ be the last fully materialized dictionary.  Store a list of at
most $K_0$ pivot records, defining $U$ with $K_0$ columns and $V$ with
$K_0$ rows by references to columns and rows of $A$.  Blank records give
zero vectors.  Using matrices $L_0$ of size $K_0\times K_1$ and
$W_0$ of size $K_1\times K_0$, maintain
\begin{equation}\label{s:delay}
 C=A+PV=A+UQ,\qquad
 P=P_0+U(L_0W_0),\qquad Q=Q_0+(L_0W_0)V .
\end{equation}
Unused coordinates of the saved and pending corrections are zero.
Initially all corrections vanish.  For a pivot $(i,e)$ of value
$\gamma=C_{ie}\ne0$, put $h=-1/\gamma$ and $b=1/\gamma$.
Gauss--Jordan elimination, including normalization of the pivot row, is
\[
 C\longleftarrow C+(hC_{:e}+b\mathbf e_i)C_{i:}.
\]
Use a fresh outer slot $t$ to record
$U_{:t}=hA_{:e}+b\mathbf e_i$ and $V_{t:}=A_{i:}$.  Append to
$L_0$ and $W_0$ a column and a row respectively,
\[
 \alpha=hQ_{:e}+\mathbf e_t,\qquad
 \beta=P_{i:}+\mathbf e_t^{\mathsf T}.
\]
Before appending, $U\alpha=hC_{:e}+b\mathbf e_i$ and
$\beta V=C_{i:}$.  The extra term $U\alpha\beta V$ in either formula
for $C$ proves~\eqref{s:delay} for the new table.  This works also
when the same physical row occurs in several records
(\code{Delay.attach_ok}).  By parenthesizing $U_{i:}L_0W_0$ and
$L_0W_0V_{:e}$ from the narrow end, a row of $P$, a column of $Q$ and
the pivot value cost $O(K_0K_1)$.

When $K_1$ corrections have accumulated, save $P,Q$ as $P_0,Q_0$ and
clear the inner corrections.  The small product $L_0W_0$ takes
$O(K_0^2 K_1)$ by scalar loops.  The other shapes, up to constant
factors, are $m\times K_0$ by $K_0\times K_0$ and its transpose.
After $K_0$ pivots form $A+PV$ and clear all records.  In the
factored search, for
$u=\Theta(m^{1/20})$ rounded up so that $u^{20}\ge 2m$ and
$u^{12}\ge K_0$, the three shapes of \code{Spine.supply} in
Section~\ref{sec:products} bound these respective costs by
$O(u^{35}),O(u^{35}),O(u^{41})$.  Zero padding and reading the results
fit these bounds by the matrix dimensions.  The amortized cost per pivot
is therefore
\[
 O(m^{35/20}/K_1 + m^{41/20}/K_0)
   = O(m^{29/20})=O(m\sqrt a).
\]
The counters persist between phases.  Initialization of the dense
dictionary once per digit fits the bound since even an $O(m^{2.251})$
square computation costs $O(ma^{3/2})$ here.

In the dense search use delayed storage on both sides.  The three
shapes of \code{MM.shapes} in Lemma~\ref{p:fixed} give checkpoint
cost $O(m^{9/5})$ and materialization cost $O(m^{21/10})$, hence
$O(m^{3/2})$ amortized work per pivot pair.  For each dictionary
$A+UQ$, concatenate the rows of $I,U$ and the columns of $A,Q$
to obtain a dot product in dimension $m+K_0$.  Use disjoint
coordinates for the two sets of half-arcs in the minimum crossing
structure.  A label settled on the left becomes a source on the
right.  The ordered trees thus give $\softO(m^2)$ work per phase.
Including normalization and final materialization once per digit
gives $\softO(m^{5/2})$ by Proposition~\ref{s:bound}
(\code{Rapid.work_time}, \code{Rapid.bill_time}).

For support queries in the factored search, choose at most $a$ actual
red columns spanning all red columns and keep their coefficients.
The relations persist under every row operation.  At a phase
boundary the number of unmatched blues
is at most $f+a\le2a$.  Use their individual coordinates in addition to
the red coordinates.  For a queried row take these at most $3a$ entries
of $A$ and append $P_{i:}$.  For a target take its fixed coefficients
and append $V_{:e}$.  Their dot product is $C_{ie}$ by~\eqref{s:delay}.
The same construction applies to the currently active targets when the
outer records are cleared.  Within a phase, targets becoming matched
leave the active order and displaced labels stay retired.  The fixed red and blue coordinates remain valid between
outer resets.  New coordinates of $V$ are installed separately.

More explicitly, an ordered tree over active targets can store the masked
sums for the $3a$ fixed coordinates and one further coordinate per
installed row of $V$.  A new row is read from $A$ and its entire tree
built by summing children in $\softO(m)$ time.  A deletion changes a
logarithmic path, and a query uses the row vector just described.
The ordering is by price and then descending height and index.  One
restricts to the equal-price interval or tests the first supported price
using domination.  The partition side requires only the group and its
mate.  Thus queries and removals cost $\softO(a+K_0K_1)=\softO(a)$
each.  Even rebuilding all coordinates at every outer reset costs
$\softO(ma/K_0)$ per pivot, within $\softO(m\sqrt a)$.
These representations are related by \code{Spine.Covers.recover} and
\code{Spine.Kept.after}.  By Proposition~\ref{s:bound}, the phase work
$\softO(ma)$ and the amortized pivot work $\softO(m\sqrt a)$ give
$\softO(ma^{3/2})$ per digit.

\subsection{Wide instances and intervals of pivot heights}\label{s:wide}

Consider now $m^{10}>a^{11}$ above the fixed small-rank cutoff.  Take
$k$ to be the next power of two at least $\lfloor\sqrt a\rfloor+1$.
The parameter inequalities used below are
\begin{equation}\label{s:widepar}
 a\le k^2\le 16a,\qquad k^2\le m,\qquad (2k)^{200}\le m^{93}.
\end{equation}
Indeed the last left side is at most $8^{200}a^{100}$ while
$m^{93}>a^{102.3}$, so a fixed cutoff suffices.
Take $d=100(h+2)k^2$ with $h$ a logarithmic bound on the index sizes.
The room in $d$ pays for both a growing factorization and padding.
We use the thin products of Section~\ref{sec:products} over the field
and alphabet provided to this search.

\paragraph{Recording a pivot.}
The current table has the form
\begin{equation}\label{s:journal}
 C_{ie}=[\,\sigma(i)=e\,]+\langle X_i,Y_e\rangle+
 \sum_{t<k} U_{it}V_{et}.
\end{equation}
Here $\sigma$ is a partial assignment of unit columns, initially
supplied by the selected blue columns.  The first two terms are the
saved representation.  The last sum is a buffer of pending pivots, with
unused terms zero.  If $i_t$ is the row of record $t$, let
\[
 l_i=(X_i,([\,i_t=i\,])_t),\qquad
 r_e=(Y_e,([\,\sigma(i_t)=e\,])_t).
\]
Undefined indices contribute zero.  Two arrays of $k$ rows $P_t,Q_t$
of length $d+k$ represent
$U_{it}=\langle l_i,P_t\rangle$ and $V_{et}=\langle r_e,Q_t\rangle$.
The entries in coordinates reserved for future records are zero.

On the ideal trace, when pivoting at $(i,e)$, $e$ is active and hence
absent from $\sigma$.
Write $\gamma=C_{ie}$.  In fresh slot $t$, record row $i$, the current
height $c_e$ and the two vectors
\[
 P_t=\gamma^{-1}\left((-Y_e,\mathbf e_t)
                  -\sum_{s<t}V_{es}P_s\right),\qquad
 Q_t=(X_i,\mathbf e_t)+\sum_{s<t}U_{is}Q_s .
\]
For any row $u$ and label $g$, these give
$U_{ut}=([\,u=i\,]-C_{ue})/\gamma$ and $V_{gt}=C_{ig}$ in the
pre-pivot dictionary.  Thus their product is precisely the elementary
correction, including the pivot row.  This proves~\eqref{s:journal}
inductively at a cost $O(k(d+k))$ per pivot for the dot products and
linear combinations, plus $\softO(m)$ for the search state.

To clear the buffer, compute all of $U,V$ by two thin products and
append their $k$ coordinates to $X,Y$.  Remove the entries of $\sigma$
at recorded rows and restore their unit contributions by appending
another $k$ coordinates, one per record.  A row occurring repeatedly
uses a single selected record for this last contribution.  This is the
identity \code{Panel.spike_split}.  Unremoved entries of $\sigma$
still belong to matched labels, so the next adjustment can use the
product alone on unmatched columns.  A full buffer or the end of a
phase triggers a save.  With $P$ phases and $B$ total pivots the space
increment is at most $2B+2kP$, within the stated dimension by the
harmonic bound in Proposition~\ref{s:bound} (the explicit allocation is
\code{Menu.space}).  The products at a save have long side $m$ or $2m$,
short side $k$, and other side $d+k$, so~\eqref{s:widepar} gives
$\softO(mk^2)$ work per save.  Over the digit the saves cost
$\softO(mk^2(P+B/k))=\softO(mk^3)$.

The program checks each proposed pivot during the unwind.  With $s$
coordinates allocated and $u$ records pending, it requires
$s+2u+2\le d$, absence of $e$ from $\sigma$ and $C_{ie}\ne0$ using
the entire buffer.  On rejection the unwind continues with the
incoming header and journal unchanged.  At phase end a save requires
$s+2k\le d$.  Otherwise the current header is retained with the last
saved base and allocation, discarding the pending records.
The preceding bounds ensure that these checks pass on the ideal trace.
Section~\ref{sec:pivotbits} treats arbitrary search outcomes.

\paragraph{Freezing a search.}
An epoch begins at an empty search stack.  Until the next success the
dictionary and prices are fixed, and all unsuccessful actions are
retirements.  Make a directed graph on root rows and labels.  A root
uses its own left row.  A label with an active tight right arc to a
matched group uses that group's left mate as its row.  A label reaching
a free group by an active tight right arc is a goal.  A label with no
such continuation and no goal has no outgoing edges.  From an assigned
row use its active tight labels in decreasing priority.  The graph is
acyclic by strict descent of heights.  Each matched group has at most
one other label, so a matched row can be reached through at most one
active label.

Traverse the free roots in priority order by depth first search, ignoring
repeated visits.  On a first visit emit an entry and after all children
emit an exit.  Stop at the first goal entry, or at exhaustion.  To see
that this gives the required prefix, maintain the current recursion
stack of entries without exits.  Entering a viable label adds precisely
its triple to the search stack.  An exit of a failed such label retires
its mate and then the label, in that order.  A failed label without a
mate retires alone, and a root exit retires the root.  Earlier exits
therefore account for exactly the skipped neighbors, since a repeated
visit cannot be to a strict ancestor.  The first goal supplies the
stack to pivot.  This is the replay used in \code{Chase.replay}.
Rebuild the traversal after the pivots.  There are at most $1+f-f'$
epochs if the phase reduces deficiency from $f$ to $f'$.  The sum of
their visible prefix lengths is $O(m)$ since each completed visit
retires a vertex and the pending labels at a success are pivoted and
retired.

\begin{lemma}\label{s:interval}
Sort the $k$ recorded heights $h_t$ in increasing order, with fixed tie
breaking.  Give a root level $k$ and a label $e$ level
$\nu(e)=|\{t:h_t<c_e\}|$, using its phase-start height if retired.
Edges weakly decrease level.  For a vertex of level $v$ with assigned row
$i$ and an active label $e$ satisfying $x_i=p_e$, all nonzero pending
terms of~\eqref{s:journal} have sorted positions in $[\nu(e),v)$,
numbered from zero.
\end{lemma}
\begin{proof}
Surviving active labels keep their original height.  For the pivot
creating term $t$, let its row and label be $u,g$.  A nonzero factor
$V_{et}$ implies $C_{ue}\ne0$ at that pivot.  A nonzero $U_{it}$
requires $i=u$ or $C_{ig}\ne0$.  Hence $x_i\ge p_g=x_u\ge p_e$,
with equality throughout.  The maximal choice at $u$ gives
$c_e\le c_g=h_t$.  For $i\ne u$ the tight arc gives $h_t<A_i$ at that
time.  If $i=u$, its new height is $T_*>h_t$.  A row still active at
the query can only have kept its height or been raised to the top.
Thus $h_t<A_i$.  For a nonroot vertex $z$ with assigned row $i$ one has
$A_i<c_z$, proving the upper endpoint.  The same strict descent along
actual edges proves monotonicity of levels.  The stored invariant is
\code{Panel.Tracks.between}, and the interval equality is
\code{Bands.Scene.piece_ok}.
\end{proof}

In an interval $I$ containing both endpoints it therefore suffices to
construct the query vector
\begin{equation}\label{s:transform}
 (X_i,0)+(l_iP_I^{\mathsf T})Q_I
\end{equation}
and test it against $(Y_e,0)$ in the equal-price range.  Active labels
have no unit contribution.  The target tree can be reused because only
the query vector depends on the interval.  An entire batch of these
vectors uses two matrix products.  The remaining issue is obtaining
batches large enough without computing the unused suffix of every
epoch.

\subsection{Bounding work beyond the consumed prefix}\label{s:prefix}

Set parameters once for a phase entering at deficiency $f>0$.  Let $M_0$
be the smallest power of two at least $\max(1,f/k)$, and put
\[
 2^j=2k/M_0,\qquad b=\left\lfloor m2^j/k^2\right\rfloor+1 .
\]
The dimension generator prepares the choices in advance.  At run time
the program counts vacant left slots and uses the count capped at $k^2$
as the deficiency parameter, allowing zero (\code{Menu.index},
\code{Menu.tableOf}).  On the ideal trace this gives $f$.  The
following bounds hold for every table entry with $0\le f\le k^2$
since $m\ge k^2$.
\begin{equation}\label{s:menu}
 f\le kM_0\le k+2f,\qquad m2^j\le bk^2,\qquad bM_0^2 2^j\le8m .
\end{equation}
For the last inequality use $b\le2m2^j/k^2$.
Start with levels $[0,2k)$ and recursively bisect down to intervals of
width $M_0$.  At height $t$ above the leaves put $x=2^t$.  An interval
has width $M_0x$, and the batch capacity is $B=bx$.  Split the interval
of pivot positions in~\eqref{s:transform} into $M_0$ tiles of width $x$.
For each tile the two products have shapes
\[
 (bx,d+k,x),\qquad (bx,x,d+k),
\]
where the middle entry is the contracted dimension.  Indeed $x^2\le d+k$
and
\[
 x^{14} k^{186}\le (2k)^{200}\le m^{93},\qquad
 mx\le bk^2\quad\Longrightarrow\quad x^{107}\le b^{93}.
\]
Thus $x^{200}\le(bx)^{93}$, as required for the thin product in both
orders.  A full batch costs $\softO(BM_0 k^2)$, including assembly,
zero padding, and the summation of the tile results.  At a leaf a single
row can be transformed directly for $\softO(M_0 k^2)$.
The size calculations are \code{Menu.Choice.thin} and
\code{Menu.Supply.products}.

\paragraph{Producing visits in order.}
View a depth first traversal as a stream.  A request for an unvisited
vertex marks it, emits its entry, requests its neighbors in order,
and emits its exit.  A request for a visited vertex has empty visible
output.  Subintervals pass through data that belong elsewhere.  In a
split into high and low levels, high vertices have their high neighbors
before all low ones, by the priority order.  Low vertices cannot return
to the high interval.  Hence one can traverse high levels first,
replacing each high exit by requests for its low neighbors followed by
that exit, and then process the low interval.  This preserves the
visible stream by induction on the requests.  In the replacement step,
delete a low target locally when first requested.  Any later identical
request would be ignored by the low traversal, even if the first request
itself was redundant.  A separate visited set in the low traversal
handles overlaps with its other requests.  This is the splitting
argument underlying \code{Flow.Run} and \code{Bands.assemble}.

A reader at a split obtains the transformed vectors for high exits in
batches.  It uses them to enumerate available low targets in priority
order, removing each by a point update.  A batch may be only partly
consumed at the time a goal is reached.  The following bound accounts for
all of its work, including operations done by its upstream readers.

\begin{lemma}\label{s:pull}
For an epoch with $Q$ visible events consumed, including a possible final
goal entry, the cost of the traversal is
\[
 \softO\bigl(mk+k^2 M_0(Q+b2^j)\bigr).
\]
\end{lemma}
\begin{proof}
Count entries, exits, local requests and skipped requests as local
events of their vertex.  Inert markers do not count.  A reader collecting
a batch stops at the first applicable barrier or its capacity.  At a
split a gate after the crossing enumeration passes external barriers,
deactivates old internal barriers, and inserts a new barrier after every
$B$ local events.  All of these markers are invisible.  For every prefix
at the gate let $F$ count external barriers and $y$ count barriers
including those just inserted.  If $v$ is the local volume, the gate
counter gives
\[
 By\le BF+v\le By+B .
\]
This follows by adding one to the counter on each local event and
resetting at $B$.  If one prefix has, before its last event, at most
as many applicable barriers as a second prefix, it can be ahead by at
most $B+1$ local events.  Indeed apply the inequalities to the first
prefix without its last event and to the second, using monotonicity of
external barrier counts when the first is longer.  The same bound holds
on any subset of the interval by taking the difference of the nested
prefixes.  This is \code{Flow.Regulated.gap}.

In units of $\softO(M_0 k^2)$ per charged event, an upper bound on the
local work at height $t$, including both children, is
\[
 W(t,B,v,F)=8(t+1)^2v+2(t+1)BF+64(t+1)^3B .
\]
Here $v,F$ refer to the output prefix demanded at this interval.  The
leaf case follows from single-row evaluation.  For a split let the
two child volumes be $s,c$ and their barrier counts $x',y$.  Let $u$
be the volume charged in packing, $z$ the number of barriers encountered
there, and $w'$ the crossing volume.  The prefix comparisons give
\begin{align*}
 s+c&\le v+2B+3, & x'&\le F+1, & By&\le BF+v,\\
 u&\le v+B+3, & z&\le F+1, & w'&\le v+B+2.
\end{align*}
For clarity, follow the pulls backwards from the low reader through the
gate and crossing reader.  The gate bound permits one extra group of
$B$ events and the last event.  A pending crossing or packed record
contributes at most one further event at each of these two interfaces.
The high child may have been read through one additional batch.
The two child regions are disjoint, so their volumes on the demanded
prefix sum to $v$.  The two extra groups give the first inequality.
No reader passes an external barrier except as its last pull.  This gives
the two bounds by $F+1$.  The gate counter gives the bound for $y$,
since processing the low part retains earlier high events and accounts
for each low request by an entry or skip.  These prefix comparisons are
formalized together in \code{Flow.bill_branch}.

Charge a full batch for each partial group ending at a barrier and for
the possible unfinished group.  The induction now requires
\begin{align*}
 &W(t-1,B/2,s,x')+W(t-1,B/2,c,y)\\
 &\hspace{20mm}{}+u+B(z+1)+w'\ \le\ W(t,B,v,F).
\end{align*}
To check it, use $(B/2)(x'+y)\le BF+v+B/2$ and the displayed volume
bounds.  The coefficient of $v$ on the left is at most $8t^2+2t+2$,
that of $BF$ at most $2t+1$.  The remaining terms are bounded by
$64t^3B+8t^2(2B+3)+tB+4B+5\le64(t+1)^3B$.
This proves the recurrence of \code{Flow.rate}.

At the root the distinct list of free roots ends with one external
barrier.  Each local event in the consumed prefix belongs to a vertex
whose entry is already visible.  Each vertex contributes at most one
initial request, two visits counting entry and exit, and one additional
request per level by the local deletions.  Hence $v\le(j+3)Q$ and
$F\le1$, giving $W\le100(j+1)^3(Q+b2^j)$
(\code{Flow.Shape.bound}).  For the inexpensive work of forwarding
tokens, the number of reader stages satisfies $S_0=1$,
$S_t=2S_{t-1}+3$, hence $S_j=4\cdot2^j-3$.  Even the full stream has
$\softO(m)$ tokens per stage, since each level adds at most one request
per target and the gates add at most one marker per local event.
This costs $\softO(mk)$ in all and proves the claim.
\end{proof}

\subsection{Total cost and return to real weights}\label{s:finish}

\begin{proposition}\label{s:total}
A digit on $m$ pairs of red rank at most $a$ has cost
$\softO(ma^{3/2})$ on the ideal trace.  The support tests agree with
that trace except with probability at most the sum of their individual
error bounds.
\end{proposition}
\begin{proof}
The near case was proved in Section~\ref{s:near}.  In the wide case
the visible work in Lemma~\ref{s:pull} sums over a phase to
$\softO(mk^2M_0)=\softO(m(k^2+kf))$ by~\eqref{s:menu}.
The remaining work per epoch is
\[
 \softO(mk+k^2 M_0 b2^j)=\softO(mk^2/M_0).
\]
For $1+f-f'$ epochs this is at most
$\softO(mk^2+mk^3(f-f')/f)$ since $f\le kM_0$.
The adjustment, initial target trees and all target removals cost
$\softO(mk^2)$ per phase.  The pivot records cost
$\softO((m+k^3)\sum_t b_t)$ over the digit, within $\softO(mk^3)$
since $k^2\le m$.  The same bound holds for their saves.
By Proposition~\ref{s:bound}, the number of phases is $O(k)$,
$\sum_t f_t=\softO(k^2)$ and
$\sum_t(f_t-f_{t+1})/f_t\le H_{f_1}$.  Summing proves the assertion.
The split by deficiency is implemented in \code{Menu.program_ok}.
The probability statement follows from the first erroneous support test
argument of Section~\ref{s:oracle}, including tests inside batches that
are only partially consumed.
\end{proof}

Finally extend the pair weights to labels by zero on blue and $w_g$ on red in group $g$.  After the initial pass and $j$ digits let $b$ and $\pi$ be the returned transversal and
group prices.  Set $z_e=w_e-\rho\pi_{g(e)}$ for these extended weights.
Then $\partial z=w$.  For every left basis $T$,~\eqref{s:mild} and the
two rounding errors give
\[
 z[T]-z[b]\le \rho|T\setminus b|+2m\rho\le3m\rho .
\]
This is the interface of Section~\ref{sec:weights}, with $\tau=\rho$.
The formal composition \code{Copanel.publish_ok} also carries the
reference gap through the subsequent price-class construction.  The
number of signed digits contributes a factor $j+1$ to work and to the
error budget.
\section{From tensor identities to costed matrix algorithms}\label{sec:products}

Write $[m,n,w]$ for the product of an $m\times n$ and an $n\times w$
matrix, with sizes local to this section. For fixed shapes a strict
exponent gap pays for all linear operations in a recursive algorithm.
For the largest arrays even a small fixed power loss would change the
final bound, so we need a second construction.

\subsection{Fixed shapes and column elimination}

\begin{lemma}[Fixed shapes]\label{p:fixed}
Over every field the cost of $[u^a,u^c,u^b]$ for $u\ge 1$ is $O(u^s)$
for each row of the following table.
\[
\begin{array}{rrrrr}
\toprule
a& b& c& U(a,b,c)& s\\ \midrule
2&2&2&9/2&5\\
1000&1000&1000&2250&2251\\
10&6&6&169/10&18\\
6&10&6&169/10&18\\
10&10&6&121/6&21\\
20&12&12&169/5&35\\
12&20&12&169/5&35\\
20&20&12&121/3&41\\
\bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
We use the integral witness theorem of the tensor-exponent
development~\cite{OAI}, imported as \code{Integral.witness}.
For the positive exponents here, cyclically permute $(a,b,c)$ to
$(\alpha,\beta,\gamma)$ with a smallest exponent last. The threshold is
\[
 U=\alpha+\beta+
 \frac{\max\{(\alpha+\beta)\gamma-\alpha\beta,0\}^2}
 {4\alpha\beta\gamma}.
\]
For $s>U$ the theorem supplies a fixed integer $t\ge 2$ and an exact
integral bilinear formula with $d<t^s$ multiplications for dimensions
at least $[t^a,t^c,t^b]$. Restriction to these dimensions is by zero
extension. An integer coefficient can be implemented with a fixed number
of additions and subtractions. The identity specializes to every
characteristic.

Use the formula on blocks, preserving left-to-right order in each
product. At level $h+1$ the two input block areas and the output block
area are $t^{(a+c)h},t^{(b+c)h},t^{(a+b)h}$. For each cell of each
linear combination there are constantly many reads, arithmetic and
index operations, and one write. The number of combinations depends
only on the fixed formula. With $G=t^s$ this gives
$T_{h+1}\le dT_h+C G^h$.
Induction gives $T_h\le C' G^h$ for
$C'\ge\max\{T_0,C/(G-d)\}$. Taking $h=\lceil\log_t u\rceil$ and
padding and cropping cell by cell costs $O(u^s)$ in total.
The witnesses and their recursion are separated in \code{MM.seed},
\code{MM.shapes}, \code{Spine.supply} and \code{MM.Family.ofScale}.
\end{proof}

For example, taking $u=2^{\lceil\log_{1024}r\rceil}$ gives
$r\le u^{10}\le 1024r$. The three rows with largest exponent $10$ cost
$O(r^{9/5}), O(r^{9/5}), O(r^{21/10})$, respectively. An outer
dimension $n\ge r$ can be divided into at most $2n/r$ strips of
width at most $r$. Transposing, copying and joining strips visit
each stored cell a constant number of times.

\begin{lemma}[Ordered elimination]\label{p:elim}
Suppose a square product of side $q\le 2r$ costs at most $Lq^2$,
where $r\ge1$. For $A$ of size $m\times n$ with $m,n\le r$, one
can compute an $n\times m$ matrix $B$ with $ABA=A$ and $BA$
upper triangular. For each $i$, either row $i$ of $B$ vanishes or
column $i$ of $BA$ is the $i$th unit vector. The cost is at most
\[
 (1000+4(4000+24L))(\lceil\log_2 r\rceil+1)r^2.
\]
\end{lemma}

\begin{proof}
Call the triangular and row conditions properness. Start with $B=0$
and put $P=BA$, $S=A-ABA$. If $E$ is proper for $S$, append it by
setting $B'=B+(I-BA)E(I-AB)$. Expansion gives
\[
 B'A=P+ES-PES,\qquad A-AB'A=S-SES.
\]
The first expression is upper triangular. Unit columns of $P$ have
zero residual and persist. A unit column of $ES$ is a unit column
of $B'A$ since the two $P$ terms cancel there. At any remaining
index both rows of $B,E$ vanish and so does the row of $B'$.

Pad to a square of side $2^{\lceil\log_2 r\rceil}$. Visit the
quadrants of the current residual in the order top left, bottom
left, top right, bottom right. For quadrant $(i,j)$ recursively
compute the answer $E_{ji}$ for $S_{ij}$ and extend by zeros to $E$
in the transposed position. This is proper for $S$. Indeed the
only possible nonzero block row of $ES$ is $j$, the earlier block
columns there are already clear, and its diagonal block is the
recursive product $E_{ji}S_{ij}$. The update changes $S_{ab}$ to
$S_{ab}-S_{aj}E_{ji}S_{ib}$. It clears $S_{ij}$ by recursion and
preserves every previously cleared quadrant, since either $S_{aj}$
or $S_{ib}$ then vanishes. At side one use the reciprocal with zero
sent to zero. Trimming preserves all the stated conditions by the
zero padding.

Each visit uses two products for the residual and four for the
append operation. Forming the blocks, embedding, subtracting,
adding and writing the result take a bounded number of cell
operations per position. The four visits together have nonrecursive
cost at most $(4000+24L)q^2$ at side $q$, including loop overhead.
The four children of side $q/2$ have total squared side $q^2$.
Summing over levels and allowing $1000r^2$ for padding and trimming
gives the claim (\code{Gauss.sweep_full}, \code{Gauss.eliminate}).
\end{proof}

The indices with $(BA)_{ii}\ne0$ are precisely the greedy column
basis in the given order, obtainable by one more padded product
and a scan of its diagonal. Applying $B$ proves their independence,
and $A=A(BA)$ expresses each omitted column in terms of earlier
selected columns. Thus every prefix has the correct rank. For a
nonsingular square matrix this also proves $B=A^{-1}$.

\subsection{The thin products needed by the search}

\begin{theorem}[Two orientations]\label{p:thin}
There are constants $D,J_0$ such that if $J\ge J_0$ and
\[
  1\le m,n\le 2^J,\qquad w\ge1,\qquad
  w^{200}\le m^{93},\qquad w^2\le n,
\]
then each of $[m,n,w]$ and $[m,w,n]$ has a common field program
of cost at most $J^Dmn$. The programs take an additional alphabet
of $\ell\ge 2J$ field elements. Correctness requires that all its
subset sums be distinct. The cost bound holds on every alphabet.
\end{theorem}

The formal statement is \code{Design.generated_products} with
interface \code{Weave.JointFast}. Section~\ref{sec:field} supplies
the alphabet. For $m,n>1$ the hypotheses imply
$\log_m w+\log_n w\le 193/200$. This lies within the range of
Tunc's theorem~\cite[Theorem~3]{Tunc} giving circuits of
$O(mn\log(2w))$ gates with fixed integer scalings and free copying.
Here we adapt the tensor construction to include the cost of
generating coefficients, finding addresses and moving data. We
keep the map on the largest array sparse in layers, then arrange
for many uses of the other two maps to share a single set of
generated tables.

\begin{lemma}[Small formulas]\label{p:small}
There are fixed positive integers $a,b,c,E$ with
\[
 93(a+1)\le 200c,\qquad b+1\le 2c
\]
and a bounded search of cost $2^{O(h)}$ at each sufficiently large
height $h$. Given $h$ alphabet elements with distinct subset sums,
it obtains integers $x,y,z,H$ satisfying
\[
 z=2^{ch}\le\min(x,y),\qquad x\le 2^{ah},\qquad y\le 2^{bh},
 \qquad xy\le H\le h^E xy.
\]
It also obtains maps $U,V,W$, padded to $H\times H$, satisfying
\begin{equation}\label{p:id}
 \sum_{\rho<H}U_{\rho,iy+j} V_{\rho,j'z+k} W_{\rho,i'z+k'}
 =\delta_{ii'}\delta_{jj'}\delta_{kk'}
\end{equation}
for all zero-based indices in the corresponding ranges. The map
$U$ is given as a product of $h^E$ layers of at most $H$ nonzero
entries each.
\end{lemma}

We prove Lemma~\ref{p:small} in the next four subsections.

\subsection{Generated substitutions and separation of blocks}

Use $X,Y,Z$ for the three arguments of a trilinear form. Write
$A(s),B(s),C(s)$ for equality of two indices of length $s$ on
$XY,XZ,YZ$, respectively, with a singleton on the unused argument.
Let $D(s)$ impose equality of all three. Juxtaposition denotes tensor
product and powers denote tensor powers. Thus \eqref{p:id} is the
substitution $D(H)\to B(x)A(y)C(z)$. A substitution $P\to Q$ means
that applying three linear maps to the arguments of $Q$ and evaluating
$P$ gives $Q$.

We track two properties of substitutions at height $h$. First, their
dimensions are $2^{O(h)}$ and their entries are generated by fixed
expressions with bounded loops and finitely many integer parameters
of size $2^{O(h)}$. We eliminate these parameters below. Second, on
$X$ the target dimension is at most the source dimension. The map
uses polynomially many layers in $h$, and the
sum of rows, columns, and nonzeros over its layers is
at most the source dimension times a polynomial in $h$. Composition
concatenates the layers. For tensor products apply one map at a time
on disjoint slices. A layer's cost is multiplied by the current
dimension of the other factor, at most that factor's source size.
Thus normalized costs add. In particular, powering a fixed substitution
uses one sequence of layers per digit. Coordinate permutations have
one nonzero per row. Digit tuples use quotient and remainder, and
a filtered list is indexed by counting preceding admissible tuples.
These operations have bounded loops even when repeated for every
entry (\code{Efficient.kr}, \code{repeat_step}).

Put $\mathcal H(v)=D(v)A(v)B(v)C(v)$. For fixed tensors write
$P\Rightarrow Q$ if for every integer $e\ge1$ there are positive
$v=2^{O(h)}$, $f=h^{O(1)}$, $u^e\le 2^h$ and generated substitutions
as above for all sufficiently large $h$,
\begin{equation}\label{p:arrow}
 P^h D(f)C(u)\mathcal H(v)\ \longrightarrow\ Q^h\mathcal H(v).
\end{equation}
For composition or tensor product use $2e$ in each component.
One can cancel a common $A(s)$, $B(s)$, $C(s)$ or $D(s)$ from an
arrow by adjoining identities on the other three factors and absorbing
$\mathcal H(s^h)$ into $\mathcal H(v)$. An equality index can always
be shortened by restriction. Interchanging $Y,Z$ preserves the
conditions, since it fixes $C$ and exchanges $A,B$.

\begin{lemma}[Separation]\label{p:split}
Suppose a generated fixed-size substitution from $U_0$ produces a tensor product
of two arrays of blocks with a common argument, either $X$ or $Y$.
On the other two arguments each array has $q$ row and column labels,
with types $0,1$ assigned to the labels. A diagonal block is $P$ or
$Q$ according to type, and types are complementary in the second
array. Off the diagonal a nonzero requires strictly larger row type
than column type. Put $V_0=PQ$ and $M=q^2$. Assume the intermediate
$X$ dimension lies between the $X$ dimensions of $V_0 E(M)$ and
$U_0$, where $E=C$ for common $X$ and $E=B$ for common $Y$.
Then $U_0\Rightarrow V_0 E(M)$.
\end{lemma}

\begin{proof}
Take $h$ copies and retain label words from a largest class by number
of type-one positions in the first array. Use the same class in
the second array. Distinct retained words cannot have a nonzero
cross term, by strict increase at every differing position. The pairs
of words give $L$ sectors, $M^h/(h+1)^2\le L\le M^h$, each containing
$V_0^h$ after permuting digits. Their common argument may still mix.

Set $\zeta=2h+2$, $p=e(M+1)$, $A_0=\zeta^p$,
$k=\lceil\log_{A_0} M^h\rceil$, $u=\zeta^k$. Use
$B_0=A_0/\zeta$ for common $X$, and $B_0=A_0\zeta$ for common $Y$.
Assign distinct $k$-digit base-$A_0$ words to the sectors. Tensor
with $k$ ordinary convolutions of lengths $A_0,B_0$ computed by
evaluation and interpolation at $A_0+B_0$ points per digit. On the
common argument use the sector word $x$, on the row use a base-$B_0$
word $y$, and on the column use $x'+v'$ digitwise, where $x'$ is
the row and column sector and $v'$ is another base-$B_0$ word.
A nonzero requires $x+y=x'+v'$ digitwise. Multiply the respective
variables by powers of an indeterminate with exponents summed over
digits, given in each digit by
\[
 x_i^2,\qquad (x'_i)^2+2x'_iy_i,\qquad
 L_0-2x'_i(x'_i+v'_i),\qquad L_0=3(A_0+B_0)^2.
\]
The total exponent on surviving terms is
$kL_0+\sum_i(x_i-x'_i)^2$. Extracting degree $kL_0$ therefore forces
$x=x'$ and $y=v'$. The exponent calculation is in the integers,
so the argument applies also in characteristic two. Interpolation
uses at most $3kL_0+1$ points. All grids have polynomial size in $h$
and can be drawn from the $2^h$ distinct subset sums. Products of
linear factors and reciprocals of differences generate the Lagrange
coefficients. This proves the extraction of $D(L)V_0^h E(B_0^k)$.

For large $h$, $k\le h$, $(1+1/\zeta)^k\le 2$ and
$u^{e(M+1)}=A_0^k\le A_0 M^h\le 2^{(M+1)h}$. With common $X$,
the convolution rank is at most $2A_0 M^h$ and $B_0^ku\ge M^h$.
Use $C(u)$ in \eqref{p:arrow} to reach $C(M^h)$. With common $Y$,
the rank is at most $2A_0 M^h u$ and $B_0^k\ge M^h u$. The extra
$B(u)C(u)$ restricts to $D(u)$ by equating the two indices on $Z$.
In both cases $D(L)D((h+1)^2)$ supplies $D(M^h)$. This restores
the diagonal factor borrowed from $\mathcal H$ for the convolution,
up to the polynomial factor $2A_0$ covered by $f$. The interpolation
copies also cost only a polynomial factor. Each convolution digit
acts through polynomial-size layers, and the extraction maps each
target coordinate to a single source coordinate per interpolation
point. The dimension hypothesis thus gives the required bound on
$X$. These steps implement \code{Design.arrow_split}.
\end{proof}

\subsection{Polynomial identities and the choice of aspect ratio}

For this subsection $a,b,d$ denote degrees. Define
\[
 F(a,b)=\sum_{i=0}^a\sum_{p=0}^b X_iY_{i+p}Z_p,\qquad
 G(a,b)=F(a,b)^{\rm flip},
\]
where flip exchanges $Y,Z$. Let $O,M$ denote $F,G$ with $X,Y$
exchanged, respectively. Put
\[
 R_{ab}=O(a,b)M(a,a+b),\qquad
 L_{ab}=O(a,b)M(b,a+b)^{\rm flip}.
\]
Flipping $R_{ba}$ gives $L_{ab}$. We derive the starting and
transition identities used in \code{Cycle.schedule}.

\paragraph{Starting identity.}
Write $s=a+b+1$. At $2s$ distinct interpolation points $\theta_j$,
let $\lambda_{v,j}$ be coefficient $v$ of the $j$th Lagrange
polynomial and $\lambda_{*,j}=\lambda_{2s-1,j}\ne0$. In summand $j$
take coefficient $\theta_j^i$ on $X_i$. On two blocks of $Y_v$ take
$\lambda_{v,j}$ and $\lambda_{*,j}\theta_j^v$, and on two blocks of
$Z_p$ take $\theta_j^p$ and $\lambda_{p,j}/\lambda_{*,j}$. The
diagonal blocks are $F(a,b)$ and $G(a,a+b)$ by reconstruction of
monomials. The lower left vanishes since $v+i+p\le 2s-2$ there.
Pair two copies with complementary types, exchanging $X,Y$ so that
$Y$ is common. The $X$ dimension is $(2s)^2$ throughout.
Lemma~\ref{p:split} and its flipped version give
\[
 D((2s)^2)\Rightarrow R_{ab} B(4),\qquad
 D((2s)^2)\Rightarrow L_{ab} A(4).
\]

\paragraph{A telescoping change of variables.}
Set $l=a+b+d+2$. Start with $l$ copies of $F(a,b+1)$ sharing $X$.
In rows $Y_{j,k}$ and columns $Z_{j,k}$, $0\le j<l$, substitute
linear forms with the following coefficients. Ordinary target
labels have $0\le i\le l$ and a prime denotes the one additional
block. Brackets denote indicators.
\[
\begin{array}{c@{\quad}l}
\toprule
\text{target variable}&\text{coefficient in the corresponding source variable}\\
\midrule
Y_{i,v}&[j+k=i+v]\,([i+v<a+b+1]-[j<i])\\
Y'_v&[j+k+v+1=l]\\
Z_{i,p}&[j=i][k=p]-[j+1=i][k=p+1]\\
Z'_p&[j+p=a+d][k=b+1]\\
\bottomrule
\end{array}
\]
Here $v,p$ run through the row and column degrees of $F(a,b)$
on ordinary blocks and $G(a,d)$ on the additional block.
For $X_tZ_{i,p}$ take the difference of rows $(i,t+p)$ and
$(i-1,t+p+1)$, missing rows counted as zero. Both have the same
index sum. The difference of the two step functions selects
precisely $Y_{i,t+p}$. At $i=0,l$ the cutoff in the first line
gives the same result. Primed rows cancel, with no endpoint term
since $t+p+v+1<l$ for $v\le d$. For $X_tZ'_p$ the primed row
condition becomes $p=t+v$. We have obtained $l+1$ copies of
$F(a,b)$ and one of $G(a,d)$ on the diagonal, with a zero lower
left block.

Pair this with the construction interchanging $b,d$ and flipping
$Y,Z$. Apply Lemma~\ref{p:split} with $q=l+2$. For common $X$
the result is
\[
 F(a,b+1)G(a,d+1)C(l^2)
 \ \Rightarrow\ F(a,b)G(a,d)C((l+2)^2).
\]
For $d=a+b$ one can also exchange $X,Y$ throughout, replacing
$F,G,C$ by $O,M,B$. Indeed the new row lengths of the two diagonal
types coincide, both $a+b+1$, so the dimension condition holds
with equality. Since $l=2s$ in this case, cancel $B(4)$ to get
\[
 R_{a,b+1} B(s^2)\Rightarrow R_{ab} B((s+1)^2),\qquad
 L_{a+1,b} A(s^2)\Rightarrow L_{ab} A((s+1)^2).
\]
For common $X$ use $F(v,b)G(v,a)=M(a,v)M(b,v)^{\rm flip}$,
by symmetry of addition. With $v=a+b+k$ repeat the common-$X$
step $k$ times, reducing both degrees from $a+k,b+k$ to $a,b$.
The intermediate $C$ factors cancel. Adjoining the two unchanged
$O$ factors gives, for $s'=v+1$,
\begin{equation}\label{p:exchange}
 L_{a,b+k}R_{a+k,b}C((2s'-k)^2)
 \Rightarrow L_{a+k,b}R_{a,b+k}C((2s'+k)^2).
\end{equation}

\paragraph{Accumulating the gains.}
Fix positive integers $t,r$, put $h_0=t+r$, and define
\[
 T_j=(L_{jt,jr}^t R_{jt,jr}^r)^{h_0},\qquad
 F_j=A((jh_0+1)^{2th_0})B((jh_0+1)^{2rh_0})C((j+1)^{2tr}).
\]
We show $T_{j+1}F_j\Rightarrow T_jF_{j+1}$. For
$m=h_0,h_0-1,\ldots,0$ put
$b_r(i,m)=\min(i,m)+\max(m-i-r,0)$ and take $h_0$ copies of
\[
 \prod_{i=1}^t L_{jt+b_r(i,m),\,jr+m-b_r(i,m)}
 \ \prod_{i=1}^r R_{jt+m-b_t(i,m),\,jr+b_t(i,m)}.
\]
The endpoints give $T_{j+1},T_j$. From $m+1$ to $m$, first shrink
every factor. Since $b_r(i+1,m+1)=b_r(i,m)+1$, the index ranges
now begin at zero and end at $t-1,r-1$. With $s=jh_0+m+1$ the
$A,B$ lengths change from $s^{2th_0},s^{2rh_0}$ to
$(s+1)^{2th_0},(s+1)^{2rh_0}$. Apply \eqref{p:exchange} to the
two index-zero factors in each copy to replace them by the missing
last factors. The gap is $k=\min(t,m)-\max(0,m-r)$ and the gain in
$C$ is at least
\[
 \left(\frac{2s+k}{2s-k}\right)^{2h_0}
 \ge (1+1/s)^{2kh_0}\ge ((j+2)/(j+1))^{2k}.
\]
The first inequality follows by multiplying the successive ratios
of $(2s+i)/(2s-i)$ from $i=0$ to $i=k$. Each ratio is
$1+4s/((2s-i-1)(2s+i))\ge 1+1/s$ for $0\le i<k$.
The second uses $s\le(j+1)h_0$ and Bernoulli's inequality.
Ratios here are implemented by cross multiplication, restriction
and cancellation of equality indices. Summing $k$ over $m$ gives
$tr$, since $k$ counts pairs $1\le i\le t$, $0\le j'<r$ with
$i+j'=m$. Thus the lengths telescope as claimed. Since
$T_0=F_0=1$, induction and cancellation give $T_j\Rightarrow F_j$.
Combining with the starting identities yields
\begin{equation}\label{p:sched}
 D(x_0y_0)\Rightarrow B(x_0)A(y_0)C((j+1)^{2tr}),\quad
 x_0=S^{2rh_0},\quad y_0=S^{2th_0},\quad S=2(jh_0+1).
\end{equation}

\subsection{Supplying the auxiliary factors}

Apply \eqref{p:arrow} to \eqref{p:sched} with $e=1$.
Reuse the same $\mathcal H(v)$ for $g$ successive applications,
where $g$ is a fixed positive integer large enough that $v\le 2^{gh}$.
Write $k=gh$. The input now requires $C(u^g)$ with $u^g\le2^k$
and $D(f^g)$ with $f^g$ polynomial in $h$. The auxiliary factor
$\mathcal H(v)$ still needs to be produced from diagonal tensors.

\begin{lemma}\label{p:primer}
At all large $k$ there is a generated substitution
\[
 D(r')\to B(i)A(j')C(2^{2k}),\qquad
 ij'\le r'\le k^{O(1)}ij',\qquad r'\le 2^{120k}.
\]
\end{lemma}

\begin{proof}
Take $n=40k$, $m=32k$,
$i=\lfloor 2^m/(2n+1)\rfloor$, $j'=\binom nm2^m$, $r'=5^n$.
The terms $\binom ns4^s$ sum to $5^n$ and are largest at $s=m$ by
the consecutive ratio $4(n-s)/(s+1)$. Thus
$ij'\le r'\le 2(n+1)(2n+1)ij'$.

For every $m$-subset $S$ of the $n$ positions we need every one of
$i$ row colors represented among subsets of $S$, and every one of
$2^{2k}$ column colors among $4k$-subsets of the complement of $S$.
Use a global coloring in each case. For a palette of size $q$ each
neighborhood contains at least $(2n+1)q$ choices, by the definition
of $i$ or by $\binom{8k}{4k}\ge 2^{8k}/(8k+1)$. With independent
uniform colors the expected number of missing pairs of a neighborhood
and a color is at most $2^n q\exp(-(2n+1))<1$. Assign colors
successively, minimizing the conditional expectation, which is
the sum over still missing pairs of $(1-1/q)^b$ for $b$ unassigned
choices in that neighborhood. The average over the $q$ possible
next colors equals the current value, so the final integer count
is zero. These comparisons use the real arithmetic of the weight
sort in every characteristic. Each step costs a polynomial in $2^n$
by scanning neighborhoods, choices and colors and multiplying the
factors individually. This deterministically yields both colorings.

Use the following sum of five products, in which $*$ denotes absence
of a sign, and signs and bits are in $\{0,1\}$.
\begin{align*}
 &-X_*(Y_{00}+Y_{10})(Z_{00}+Z_{10})
    +(X_*+X_{00})(Y_{00}+Y_{*0})Z_{00}\\
 &\quad +(X_*+X_{10})Y_{10}(Z_{00}-Z_{01})
    +(X_*+X_{01})(Y_{00}-Y_{*1})Z_{10}\\
 &\quad +(X_*+X_{11})(Y_{10}+Y_{*1})(Z_{10}+Z_{01}).
\end{align*}
Take its $n$th tensor power. The inner index is a signed $m$-set.
On $X$ encode its signs and, on that support, the bits of a chosen
subset of the requested row color. On $Y$ encode its signs and the
bits of a $4k$-subset in the complement, chosen to have the requested
column color. On $Z$ keep exactly those bit pairs whose second word
has weight $4k$, and assign the two colors of the words as output
indices.

To verify the restriction, expansion at one position shows that a
sign on $Y$ requires one on $X$. Both signed supports have size $m$,
so they coincide. Given equal supports, the signs agree and a one
in the bit of $Y$ requires a one in the second bit of $Z$. Again
the two weights are equal. With these matches the first bit of $Z$
must be the bit on $X$ (zero at $*$), and the coefficient is one.
Conversely the prescribed matches always have coefficient one,
since the bit on $Y$ vanishes on the signed support. Hence the
restricted product has precisely the desired coefficients. The $X$
map selects distinct words and the five-term maps act one digit
at a time. These give the layer bound as well as the generated
entries (\code{Primer.supply}).
\end{proof}

Restrict the last $C$ in Lemma~\ref{p:primer} to $C(u^gv)$.
Use $D(v^3)C(v)\to\mathcal H(v)$ by dropping one equality on each
of two diagonal factors. After the $g$ applications release
$\mathcal H(v)\to B(v)A(v^2)$ by specializing $C(v)$ to a singleton
and turning $D(v)$ into $A(v)$. The resulting lengths and rank are
\[
 x=x_0^k vi,\qquad y=y_0^k v^2j',\qquad z=(j+1)^{2trk},\qquad
 H_0=(x_0y_0)^k f^g v^3r'.
\]
Thus $xy\le H_0\le h^{O(1)}xy$. Choose $t=7$, $r=8$,
$j=2^p-1$ with $p=5000$. Since $2^p\le S\le 2^{p+5}$,
the exponents
\[
 a=(240(p+5)+122)g,\qquad b=(210(p+5)+122)g,\qquad c=112pg
\]
give the claimed bounds on $x,y,z$. Direct substitution gives
$93(a+1)\le200c$ and $b+1\le2c$ (\code{Design.tune}).

\subsection{Finding and validating a formula}

\begin{proof}[Completion of the proof of Lemma~\ref{p:small}]
Let $e(h)$ be a polynomial bound on both the number and the
normalized cost of the $X$ layers. Set $H=(e(h)+1)H_0$, increasing $e$ to an integer
bound as needed. Pad the layers to square matrices of side $H$
with zeros. Their original dimensions and individual nonzero
counts are at most $H$ by the cost invariant. Pad the other two
maps to the same side, and insert identity layers so that there
are $h^E$ layers, for a fixed $E$ large enough also to give
$H\le h^Exy$. This yields \eqref{p:id}.

Each table entry is specified by a fixed expression. For composition
the expression for a dense entry is a bounded sum of products.
For a sequence of sparse layers it chooses a layer by its position.
For powers it uses the digit position and equality tests on the
unchanged digits. Sector membership is tested by counting types,
and numbering and inverting the list of sectors can both be done
by bounded scans. Grids use subset sums in binary index order, and
the color tables use conditional expectations. These operations use
tables of side $N=2^{O(h)}$ and loops of fixed nesting depth, even
when the number of digits grows. Structural induction bounds the
cost by a polynomial in $N$, since each tabulation or iteration
executes its body at most $N$ times.

The expression may still contain a fixed number $b_0$ of integer
parameters, for example intermediate lengths. Choose $N$ a sufficiently
large fixed exponential in $h$ so that every intended assignment is
below $N$. Try the at most $N^{b_0}$ assignments by nested loops.
The test first checks all dimension and padding constraints and
counts nonzeros by a scan of each layer. It then composes the layers
by ordinary scalar triple loops and checks \eqref{p:id} for every
six-tuple of indices, summing over $\rho$ for each tuple. Composing
at most $N$ layers costs $O(N^4)$ per evaluation of the composite
matrix. There are at most $N^7$ summands to check, so even
recomputing this matrix per summand takes polynomial time in $N$.
All trial loops have explicit bounds independent of the correctness
of the trial values. The intended assignment passes on a good
alphabet. Keeping a passing output therefore suffices, regardless
of which assignment produced it. This is the role of
\code{Auditor.code}, \code{Expr.lock} and \code{Capsule.builder}.
The full search still costs $2^{O(h)}$.
\end{proof}

\subsection{Amortizing generation and applying the maps}

\begin{proof}[Proof of Theorem~\ref{p:thin}]
Choose fixed positive $d,T$ so that for $h\ge T$ the preceding
construction applies and its search cost plus $N+N^2+N^3$ is at
most $q=2^{dh}$. Set
\[
 h=T+\left\lceil\frac{\log_2 w}{cd}\right\rceil,\qquad
 i=q+\lfloor m/x^d\rfloor,\qquad j=q+\lfloor n/y^d\rfloor.
\]
Now $h\le 2J$ for large $J$, so a prefix of the alphabet suffices.
We have $z^d\ge w$, $x^di\ge m$ and $y^dj\ge n$. Also
\[
 x^d q\le 2^{(a+1)dh}
 \le 2^{(a+1)d(T+1)}w^{(a+1)/c}=O(m),
\]
by $93(a+1)\le200c$ and $w^{200}\le m^{93}$. Similarly
$y^dq=O(n)$ by $b+1\le 2c$ and $w^2\le n$.
Hence $x^di=O(m)$ and $y^dj=O(n)$. Fix an a priori array bound
$P=C(2J)^{Ed}mn$ with $C$ large enough that
\[
 H^dij\le h^{Ed}(x^di)(y^dj)\le P.
\]

Tensor the formula $d$ times and combine with ordinary multiplication
of an $i\times j$ matrix by a vector. After padding, this gives
$[x^di,y^dj,z^d]$. Apply $U^{\otimes d}$ to each of the $ij$
large slices, $V^{\otimes d}$ to each of the $j$ right slices,
multiply corresponding coordinates and sum over the $j$ index,
then apply $(W^{\otimes d})^{\mathsf T}$ to each of the $i$ output
slices. For $[m,w,n]$ exchange the roles of $X,Z$ in
\eqref{p:id} and transpose the second matrix. This encodes with
$W,V$ and decodes with the transposed $U$ layers in reverse order.
It uses the same coefficient tables.

To see the price, a sparse layer applied to one digit costs
$O(H^dij)$, since there are $H^{d-1}ij$ vectors of length $H$
to transform and at most $H$ nonzeros in the
whole layer. A dense map costs $O(H^{d+1}j)$ or $O(H^{d+1}i)$
per digit. Both are $O(P)$ because $H\le N\le q\le i,j$.
Scanning each layer and its transpose yields row lists shared
across slices. Each slice uses a base address and a stride computed
from the digit position in $O(d)$ steps. Pointwise products and
additions take $O(P)$ scalar operations.

More explicitly, one application to $P$ padded positions with
total row-list length $L$ costs at most $1+50P+103L$ in
\code{Power.tasksMeter}, including addressed reads. The program
stops this traversal at $1+153P$ with a default result on overrun.
The compiled bound is $12+459P$ in \code{Power.tasksCode}.
The counts above give $L\le P$ for each valid application, so this
guard cannot change the answer on a good alphabet. Search, list
construction, input and output scans and the $O(d(h^E+1))$ layer
applications together cost a polynomial in $J$ times $mn$, absorbed
by $J^Dmn$ for large $J$ (\code{Factory.price_bound}). The separate
program-generation result \code{Setup.Offer.catalog} constructs
both orientations uniformly from the dimensions.
\end{proof}
\section{A bounded trial over an arbitrary field}\label{sec:field}

The recursive solver uses random scalars even when the input field has
only two elements.  We first quantify the guarantee needed from its
source of randomness.  We then implement three ways to supply that source
using fair bits and the operations of $\K$.  The same program runs in
every characteristic.  A time limit and a final check in $\K$ apply to
each of the three methods, including those for which the analysis gives
no probability of success on the current input.

\subsection{Specialization along an adaptive computation}

An alphabet of width $\ell$ is a list $z_0,\ldots,z_{\ell-1}$ of field
elements.  Call it distinct if the map
\[
   \{0,1\}^{\ell}\longrightarrow \K,\qquad
   \epsilon\longmapsto \sum_{i<\ell}\epsilon_i z_i
\]
is injective.  A fresh letter then has $Q=2^\ell$ equiprobable values.
For $s$ letters the tape costs $1+s(4\ell+4)$ and forming their values
costs at most $1+s(100+100\ell)$ by scanning the words and adding one
entry or zero per bit (\code{drawCode}).  The alphabet can be fixed
throughout a run.

A statement about a uniform finite tape $\Omega$ has \emph{loss at most
$b$} if $Q$ times its number of exceptions is at most $b|\Omega|$.
The statement we need includes both a postcondition and a bound on the
duration of the execution producing the output.  Tape generation has
a separate unconditional bound.  Losses add under conjunction.  They
also add for consecutive computations on fresh tapes if, for every
good first tape, the second computation on the resulting input has the
stated bound.  Indeed, for tape spaces $\Omega_1,\Omega_2$, the bad pairs
lie over either bad first tapes, with at most $|\Omega_2|$ continuations
each, or good first tapes, with at most $b_2|\Omega_2|/Q$ bad continuations
each.  This gives $(b_1+b_2)|\Omega_1||\Omega_2|/Q$ in total
(\code{Usually.fiber}, \code{Jet.Gives.link}).

There is a different use of a tape when several queries read overlapping
parts of it.  For each fixed query, count bad tapes by projection to
its coordinates, whose fibers all have the same size.  A union bound
then applies to any fixed list of such queries.  For a search following
a prescribed correct history one can list the queries on that history
and charge the first deviation to a query on the list.  Conditioning on
answers already obtained from the overlapping coordinates could change
their distribution.

\begin{lemma}[Protection and fresh specialization]\label{f:local}
Let $C$ have $m=t+c$ rows and $m$ pairs of columns.  Retain $t$ pairs
and call the other $c$ pairs external.  For a tuple $f$ of $t$ internal
columns write
\[
 B_x(f)=\big[\, C_f \ \big|\ (C_{j,0}+x_j C_{j,1})_{j\ {\rm external}}\,\big].
\]
Call $f$ feasible if it can be completed to a basis by choosing one
endpoint of each external pair.  Draw the $x_j$ independently from
a distinct alphabet.
\begin{enumerate}
\item For a fixed feasible $f$, with loss at most $(1+2t^2)c$, the
matrix $B_x(f)$ and all $B_x(f[i\gets e])$ for feasible one-column
exchanges are nonsingular.  No infeasible tuple becomes nonsingular.
\item Fix a feasible tuple $g$ after any preceding computation and
draw $x$ afresh.  With loss at most $c+2tc^2+2mtc$, $B=B_x(g)$ is
nonsingular and $M=B^{-1}C$ has both of the following properties.
For any external $j$ and internal endpoint $e$, $M_{j,e}\ne0$ exactly
when a completion exists with $C_e$ in place of the column of pair $j$.
For every row $i$ one also has
\begin{equation}\label{f:short}
 M_{i,(j,1)}M_{j,e}\ne 0 \quad\Longrightarrow\quad M_{i,e}\ne 0 .
\end{equation}
Here an external row index of $M$ refers to the position occupied by
that mixed column in $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Multilinearity expands a mixed determinant in determinants of pure
completions, proving the no-creation assertion.  Now start with a pure
completion and expose one letter at a time.  As long as a nonsingular
completion of the unexposed part exists, fix such a witness.  Holding
its other columns fixed, the next determinant is $d_0+x_jd_1$ with
at least one $d_i$ nonzero.  At most one letter loses this witness.
Summing over $c$ steps gives loss $c$.  Applying this to $f$ and at
most $t\cdot 2t$ exchanges proves the first assertion.

For the second, nonsingularity costs loss $c$.  Cramer's rule expresses
$M_{j,e}$ as a determinant with column $j$ replaced, divided by $\det B$.
The same argument on the remaining pairs gives loss at most $c$ for
each of the $2tc$ tests.  For \eqref{f:short} fix all letters except
$x_j$.  If $x,y$ agree on these fixed letters and both matrices are
invertible, the rank-one difference of the matrices gives
\[
 (M_x)_{i,e}-(M_y)_{i,e}
   =(y_j-x_j)(M_x)_{i,(j,1)}(M_y)_{j,e},
 \qquad M_x=B_x(g)^{-1}C .
\]
Indeed, multiply $B_y(g)-B_x(g)$ on the left by $B_x(g)^{-1}$ and on
the right by $M_y$.  Two violations for the same triple force $x_j=y_j$.
Thus each of the $2mtc$ triples costs loss at most one.  This proves
the claimed bound, also conditionally for every good prefix since the
letters are fresh.  The two statements are \code{Flag.shield_event}
and \code{Flag.reliable}.
\end{proof}

By Section~\ref{w:lift}, if $2c<Q$, this protection transfers the
optimality of the reference and any tied basis back to the projected
family.  This implication holds simultaneously for every price vector,
including one computed from the specialization (\code{Protect.transport}).
Hence we can use the second part for the actual returned basis without
summing over all possible answers.

\subsection{One loss budget for the full recursion}

Write $\lambda(h)=\lceil\log_2(2h)\rceil$ for $h\ge1$.  In this section
$1\le r\le n\le r^6$, the padded matrices have $m_0=n+577r$ columns,
and the rank bound for the paired routine is $a=578r$.  The initial factors can use $a$ coordinates by zero padding the inner
dimension after the inversion of order $r$. With $N$ here denoting
the fixed threshold $J_0$ of Theorem~\ref{p:thin} and $D$ its exponent,
put
\begin{align*}
 J&=\lambda(n)+10, & L&=N+128(128J+4),\\
 \ell&=200(L+4), & D_0&=D+50+3\cdot100.
\end{align*}
We use the large-rank regime of Section~\ref{w:time}, namely
$a\ge2^{1000}$ and $u\ge30000\cdot128J$ for
$u=\floor{\sqrt{2^{\ceil{\log_{1024}a}}}}+1$.
Indeed $a\le u^{20}\le 2^{30}a$ by rounding twice.  We have $m_0\le578n$, $3m_0\le2^J$,
$J\le16\lambda(r)$ and $\ell+1\le\beta\lambda(r)$ for
$\beta=201(N+300000)$.  In particular $2m_0<Q$.

\begin{lemma}\label{f:budget}
For either padded objective, a distinct alphabet gives a valid candidate
with probability at least $1/2$ within a body time bound
\[
 T_0=C_0 n r(\lfloor\sqrt r\rfloor+1)\lambda(r)^{D_0}.
\]
The tape costs at most $T_0$ on every run.
\end{lemma}

\begin{proof}
We give the loss calculation in detail because an input to a recursive
call may depend on every earlier test.  In a projection from $m=t+c$
pairs to $t$ pairs the loss, apart from the child, is bounded by
\[
  3m+(1+2t^2)c + 2(c+2tc^2+2mtc) \ \le\ 45(m+1)^3 .
\]
The three $m$ terms allow full mixed basis tests in obtaining the
quotient and normalizing the factors after return.  The middle term
protects the reference.  The last term covers the reference and returned tuples,
both fixed before the fresh lift.  These are union bounds even when
the tests use the same letters.  The guarded factored call has this
loss bound and uses at most $20(m+1)(\ell+1)$ extra tape units
(\code{Height.Local.wideCall_ok}, \code{Height.Local.wideCall_cost}).
The dense call fits the same allowances
(\code{Height.Local.denseCall_ok}, \code{Height.Local.denseCall_cost}).

Set $x=2^{L+4}$.  Two sequences of loss bounds suffice,
\[
 E_d=x^{20+6d},\qquad
 B_i=2^{44(L+4)+6i(128J+4)},\quad B_0=E_4.
\]
Here $E_d$ bounds the local recursion, and $B_i$ the recursion for
instances of size at most $au^i$.  We recall how the elementary estimates
enter these bounds.  Write $s$ for the padded search length, so
$m\le s\le x^2$, $m\le x$ and the search depth plus four is at most
$2x$.  One update of the minimum crossing structure costs loss at
most $s(6m+2s)\le8x^4$ for a block of at most $s$ registrations and
$3m$ targets.  A price adjustment uses $m$ initial updates and at most
$m+1$ triples of further updates.  Including $4m^2$ for the restart,
its loss is at most
\[
   (m+3(m+1))8x^4+4m^2\le64x^6.
\]
The sampling step for the weight reduction replaces the last term by
$1+128J$, giving at most $200x^6$.
For the large-instance digit routine of Section~\ref{sec:search}, allow
an additional $1000(2x)^2x^4$ per move.  Multiplying by the bounds for digits
and moves gives
\[
 120x^2\cdot 21x\big(64x^6+1000(2x)^2x^4\big)
 \le 11000000x^9\le E_0 .
\]
The last inequality follows already from $x\ge16$.  The dense and
compact versions have per-digit bounds $128s^4$ and $512s^4$,
respectively, so either contributes at most $120x^2\cdot512x^8\le E_0$.
These estimates and the projection bound fit in $E_0$
(\code{Tiers.digit_fail}, \code{Local.digit_fail}, \code{Scale.survey}
and \code{Scale.digit}).

For $m\ge1$ and $0\le k\le m$ the round limit at parameter $h$ is
$R_h=\lfloor 2mh/(k+1)\rfloor+1$.  Thus
$R_h(k+1)\le2m(h+1)$ and $R_h\le 2^{3(h+4)}$ when $3m\le2^h$.
This applies to $h=L$ and $h=128J$.  In a local round the opening
uses at most $2E_d$ and the two closing calls use at most $E_d$ and
$2E_d$, including their projections.  In a round at the larger scale,
allow $2B_i$ for each of the opening and the adaptive call, $B_i$ for
the digit call, and five further allowances of $B_i$ for the auxiliary
operations including restoration.  The bounds close by
\[
 R_L\,5E_d\le E_{d+1},\qquad
 R_{128J}\,16B_i\le B_{i+1}.
\]
In both inequalities the round estimate uses at most half the increment
in the exponent.  Three dense levels use $E_3$, and the additional
compact level uses $E_4=B_0$.  The sums count only the first failure along
a computation with an otherwise good prefix.

The inequality $u^{20}\ge a$ gives $m_0\le578r^6\le au^{100}$.
The outermost paired solve therefore has loss at most $B_{100}$.
Its time on good tapes and its unconditional tape cost are each at most
$m_0(C\lambda(r))^{D_0}u^{30}$ by the recursive bounds.  Since
$u^{30}=O(r(\lfloor\sqrt r\rfloor+1))$, two such calls fit in $T_0$
after adjusting $C_0$.

To initialize the factors for padded matrices $A,B$, the solver needs
$A\operatorname{diag}(v)B^{\mathsf T}$ nonsingular for independent
letters $v$.  Its determinant, up to sign, is the determinant of
\[
 \begin{pmatrix} I & B^{\mathsf T}\\ A\operatorname{diag}(v)&0 \end{pmatrix}.
\]
For each of the first $m_0$ columns write the column as
$\binom{e_j}{0}+v_j\binom{0}{A_j}$ in block notation.
Take $\binom{0}{A_j}$ on the common identity indices and
$\binom{e_j}{0}$ elsewhere.  Expanding along the latter leaves the two
identity minors, so the pure completion is nonsingular.  Initialization
therefore costs loss at most $m_0$.
The block products and elimination use the preceding matrix bounds
and fit in $T_0$ as well.  The first paired solve at tolerance zero
returns an optimal choice.  The second uses this choice as reference,
again at zero tolerance, to obtain prices certifying precisely that
choice (\code{Split.twice_ok}).  The total loss is at most
\[
 b=m_0+2B_{100},\qquad
 B_{100}\le 2^{56(L+4)},\qquad 2b\le 2^{200(L+4)}=Q .
\]
Indeed $600(128J+4)\le12(L+4)$ and $m_0\le2^J$.
This is the joint guarantee in \code{Resources.uniform_candidate}
and \code{Epilogue.half}.
\end{proof}

\subsection{Obtaining enough letters without knowing the field}

Let $q$ be the first prime greater than $\ell$.  Bertrand's postulate
gives $q\le2\ell$.  Searching this interval by trial division takes
polynomial time in $\ell$ and depends only on the dimensions.  For one
objective, the program tries the following three methods in order,
returning on the first acceptance.
\begin{enumerate}
\item Form $1,2,4,\ldots,2^{\ell-1}$ by doubling in $\K$.
\item Read the $2rm_0$ entries of the two padded matrices.  Sum a random
subset, using one independent bit per entry, and call its sum $y$.
Put $z=2$ if $y(y-1)(y+1)=0$ and $z=y$ otherwise.
Use $1,z,\ldots,z^{\ell-1}$. This costs just one extra zero test
and a constant number of field operations (\code{Uniform.nudgeCode}).
\item Generate $q$ independent strings of $3q$ fair bits.  Interpret
them in $\K$ by doubling and adding to obtain $a_i$. Use the
coefficients
\[
       c_i=\begin{cases}
            a_i,&1+1=0\text{ in }\K,\\
            4a_i+2,&1+1\ne0\text{ in }\K
           \end{cases}
\]
in the relation
\begin{equation}\label{f:relation}
  X^q=\sum_{i=0}^{q-1}c_iX^i .
\end{equation}
Use length-$q$ coordinate arrays with this relation and take the first
$\ell$ coordinate vectors as the alphabet.
\end{enumerate}
The first two preparations cost $O(\ell+1)$ and $O(rm_0+\ell+1)$,
respectively.  The third uses $3q^2$ bits.  It builds the powers of
two once by $3q$ doublings and then forms the $q$ coefficients by
scanning the words. The additional test and affine map take constant
work per coefficient (\code{Uniform.adjustCode}). The program never
needs the value of the characteristic. The purpose of the map is to
make every relation irreducible over $\mathbb Q$, even when this
method is reached only after two unsuccessful attempts.

\begin{lemma}\label{f:alphabet}
For every padded input, one of the methods produces a distinct alphabet
with probability at least $1/(4q)$, allowing in the third case a field
extension of a subfield containing the matrix entries.
\end{lemma}

\begin{proof}
In characteristic zero or characteristic $p\ge Q$, the first alphabet
works since the integers from $0$ to $Q-1$ have distinct images.

In prime characteristic $p<Q$, consider the fixed field
\[
 S=\{v\in\K:v^{p^{\ell!}}=v\}.
\]
This is a finite subfield, being the fixed set of an endomorphism and
a set of roots of a nonzero polynomial.  Its degree $h$ over
$\mathbb F_p$ divides $\ell!$, since Frobenius has order $h$ on $S$.
No computation with $\ell!$ is performed.  If any matrix entry lies
outside $S$, pair the possible subsets in method 2 by toggling this
entry.  At most one sum in each pair belongs to $S$. For $y\notin S$
we have $z=y$, since $0,1,-1$ belong to every subfield.
The elements $y^{p^i}$ for $0\le i<\ell$ are then distinct. Otherwise
injectivity of Frobenius would give a period between $1$ and $\ell$,
hence a period dividing $\ell!$.  Apply these $\ell$ Frobenius powers
to a putative collision of binary sums of $1,y,\ldots,y^{\ell-1}$.
The resulting Vandermonde matrix is nonsingular, proving that the bit
vectors agree.  This argument also covers transcendental entries.

Suppose now that all entries belong to $S$.  Every element of
$\mathbb F_{p^q}\setminus\mathbb F_p$ has degree $q$ over $\mathbb F_p$,
since $q$ is prime.  Its monic minimal polynomial specifies a coefficient
vector in \eqref{f:relation}, and a vector accounts for at most $q$
such elements.  There are at least $(p^q-p)/q\ge p^q/(2q)$ good vectors
over $\mathbb F_p$. On the prime field the map $a_i\mapsto c_i$ is
a permutation. It is the identity for $p=2$, and its slope is a unit
otherwise. Hence the same number of raw residue vectors lead to a good
relation (\code{Uniform.sealEquiv}). For $H=2^{3q}$, each residue has at least
$\lfloor H/p\rfloor$ representatives in $[0,H)$.  Consequently the
probability of a good relation is at least
\[
 \frac{p^q}{2q}\left(\frac{\lfloor H/p\rfloor}{H}\right)^q
 \ \ge\ \frac{(1-p/H)^q}{2q}
 \ \ge\ \frac{1-qp/H}{2q}\ \ge\ \frac1{4q},
\]
where $2qp\le H$ follows from $p<2^\ell$ and $\ell<q$.
Since $q$ is coprime to $h\mid\ell!$, the $p^h$-power map still has
orbit length $q$ on a root.  Thus the relation is irreducible over
$S$.  In the resulting extension $E/S$ the powers of a root up to
degree $q-1$ form a basis and the proposed alphabet is distinct.
The corresponding counts and extension argument are
\code{many_guides}, \code{enough_tickets} and \code{Uniform.generator}.
\end{proof}

\subsection{Simulation with the same branch decisions and time limits}

The third method operates on arrays over $\K$ even when the chosen
polynomial factors over $\K$.  Let $P_c$ be the companion matrix with
ones just below the diagonal and last column $(c_i)_{i<q}$.  Embed
a scalar as its multiple of the first unit vector $e_0$.  Addition,
subtraction and zero testing scan individual coordinates.  To multiply
by $v$, form
\[
  A_v=[\,v,\ P_cv,\ \ldots,\ P_c^{q-1}v\,]
\]
and apply $A_v$ to the other argument.  Use $A_v^{-1}e_0$ for the
reciprocal, taking the zero matrix on singular input.  Over $S$ for
a good relation, $P_c$ represents multiplication by the root, so
$A_v$ represents multiplication by the field element with coordinates
$v$.  This also implements the zero convention for inversion.

Each matrix-vector product uses $q$ dot products of length $q$.
The $q$ successive steps and the transpose to arrange the columns
require $O((q+1)^3)$ elementary operations.  The program bounds,
including the array and control costs, allow $300(q+1)^6$ for $A_v$,
$500(q+1)^6$ for multiplication, and
$2000(q+1)^6+T_{\rm elim}(q)$ for inversion by the square elimination
routine.  In particular a common strict upper bound for each simulated
primitive including argument routing is $U=C_1(\ell+1)^7\ge4$,
by the elimination bound and $q\le2\ell$.

An internal time limit can change which branch the computation takes.
We scale the clock of Lemma~\ref{lem:clock} exactly to preserve each
such decision.

\begin{lemma}\label{f:clocks}
With correct scalar operations of duration less than $U$, a command of
duration $s$ has a simulation of duration exactly $Ps$, where
$P=20(U+1)^2$.  It preserves the result, including outcomes of internal
time limits.
\end{lemma}

\begin{proof}
Put $v=U-1$.  For a scalar routine of duration $d\le v$, probe it with
each limit $k<v$, retaining the original input after each probe.  On
success execute $3(v-1-k)+1$ extra copy steps.  The probe costs
\[
  8+3\min(d,k)+{\bf 1}_{d\le k}\big(3(v-1-k)+1\big).
\]
Finally run the routine once to obtain its output.  As $d$ increases
to $d+1$ for $d<v$, the probes with $k>d$ cost three more each and
the final run costs one more.  The probe with $k=d$ loses exactly
$3(v-1-d)+1$ steps.  The total is therefore constant, bounded at $d=v$
by $v(8+3v)+v\le20(v+1)^2$.  A primitive costing $j\ge1$ can be padded
by copies to $Pj-2$ since $20(v+1)^2+2\le P$.

For the structural induction, the simulated command takes the companion
matrix as an extra parameter and includes two wrapper steps.
In a sequence, removing the two inner wrappers pays for retaining the
parameter by projection and pairing and for the outer wrapper.
Each control overhead of $b$ steps is supplemented by $b(P-1)$
steps, including the necessary argument rearrangements.  For instance
each loop iteration has three overhead steps, so an iteration whose
body costs $d$ now costs $Pd+3+3(P-1)=P(d+3)$.  The same tests and
therefore the same iterations are executed.  A time limit $f$ becomes
$Pf$, preserving the comparison and giving duration
\[
 5+5(P-1)+3\min(Ps,Pf)=P(5+3\min(s,f)).
\]
All padding uses executed commands.  This is the induction of
\code{Cmd.thread_run}, using \code{Cmd.uniform_run} for primitives.
\end{proof}

There is a typing detail in the formalization.  The candidate syntax
takes a field as a parameter.  To give the carrier $\K^q$ such a type,
\code{Uniform.shell} transports a field structure along a bijection,
using a finite extension when $\K$ is finite and $|\K^q|=|\K|$ when
$\K$ is infinite.  Every scalar instruction is replaced by the explicit
array code before execution.  The proof that the translated programs
agree (\code{roll_paired}) takes arbitrary auxiliary field structures
on the two carriers.  In particular, the algorithm computes neither
the bijection nor any operation of the transported structure.

When the input belongs to $S$, the array program in $\K$ is the image
of the one in $S$ under coordinatewise inclusion.  This follows by
induction on commands, since arithmetic commutes with the embedding,
zero tests are reflected, and the same real comparisons are made.  The
tapes correspond bijectively, with identical execution times.  Thus
Lemma~\ref{f:clocks} need only be applied over $S$ with a good relation.
The output consists of discrete choices and real prices.  Determinants
of matrices over $S$ vanish in $E$ exactly when they vanish in $S$,
and the same holds under $S\hookrightarrow\K$.  Hence feasibility
and the exchange tests certifying the prices transfer from $E$ to $\K$
(\code{roll_embedded}).  In particular the argument requires no embedding
of $E$ in $\K$.

\subsection{Checking the proposals and sharing the padding}

\begin{proposition}[One trial]\label{f:trial}
In the dimension regime of Lemma~\ref{f:budget}, one trial returns a
correct answer for both objectives or declares failure.  Its cost on
every tape is $O(nr^{3/2}\lambda(r)^{D_0+14})$.  The probability of
returning an answer is at least $1/M$, where
\[
 M=2(8q)^2\le512\beta^2\lambda(r)^2 .
\]
\end{proposition}

\begin{proof}
For each method impose the same cap on the computation preparing the
alphabet and running the candidate routine,
\[
 F=10000(m_0+1)(r+1)\big(U+1+(\ell+1)^2\big)+PT_0 .
\]
In the third method, forming the companion matrix and its coefficients
costs at most $2000(q+1)^2$.  The alphabet and conversion of the two
tables use at most $600(m_0+1)(r+1)(q+1)^2(\ell+1)$ by filling the
coordinate arrays.  Both costs and the constant overhead fit in the
first term by $q\le2\ell$ and the choice of $C_1$.  For a
good relation the second term pays for the simulated candidate by
Lemma~\ref{f:clocks}.  The other methods fit directly.  Generating
the alphabet tape and the candidate tape costs at most $F$ each.  A timeout
declares failure.  Otherwise decode and check the proposal in $\K$.
If $V$ bounds the cost of decoding and checking, the bound per method is
\[
 F+(F+15+3F+V)+8=5F+23+V .
\]
This includes generating the tapes and the full time-limit overhead.
Taking the first acceptance among three methods costs at most three
times this amount plus $40$.  This estimate even pays for the tapes
of skipped methods.  The verifier uses the original field matrix
bounds, so $V=O(T_0)$.  Two objectives, padding and output assembly
satisfy the claimed bound since $P=O(\lambda(r)^{14})$.
The checker is sound for arbitrary proposals, including outputs from a
reducible relation, a colliding alphabet or a failed recursive invariant.

Fix a padding mask satisfying \code{Dummy.Hits}, so each nonzero
row hits a strict majority of the groups.  A valid certificate now passes the check.
Conditional on a good alphabet, the independent candidate tape succeeds
within the cap with probability at least $1/2$.  In the three cases
of Lemma~\ref{f:alphabet}, the respective lower bounds for acceptance
of one objective are $1/2$, $1/4$ and $1/(8q)$.  An earlier acceptance
already suffices.  This proves the uniform lower bound $1/(8q)$ for
each objective (\code{single_success}).

Use one mask for both objectives and independent remaining tapes.
For each good mask the two success fractions multiply.  By the padding
estimate the good masks have mass at least $15/16$, for which $1/2$
suffices.  Averaging over the shared mask gives at least
$\tfrac12(1/(8q))^2$.  Finally $q\le2\ell\le2\beta\lambda(r)$.
The joint estimates are \code{both_safe}, \code{both_success} and
\code{Resources.oneBound}.
\end{proof}
\section{Removing restrictions on the aspect ratio}\label{sec:aspect}
When $n$ is very large compared with $r$, the number of distinct
weights alone could make a full sort too expensive. We give a trial
using only local sorting. It uses the deterministic certificates of
Section~\ref{sec:fallback} and square products. It has no need for
the auxiliary scalars of Section~\ref{sec:field}.

\subsection{A universal set of witnesses}

Order the labels by increasing lexicographic priority $(w_e,e)$ and set
$T_e=A_e B_e^{\mathsf T}\in\K^{r\times r}$. Regard $T_e$ as a vector
in dimension $r^2$. Call $e$ a member of the core if some linear form
$\varphi$ is nonzero at $T_e$ and zero on all higher-priority tensors.
The core is used only in the proof.

\begin{lemma}\label{lem:core}
There are at most $r^2$ core labels. In any pair of row transforms
$U,V$, if $(UA)_{ie}(VB)_{je}\ne0$, then the same holds for some
core label $f$ with $w_f\ge w_e$.
\end{lemma}
\begin{proof}
In a nontrivial dependence among core tensors apply a separating form
at the least priority with nonzero coefficient. This kills all other
terms, a contradiction. For the second assertion maximize priority
among labels on which $T\mapsto(UTV^{\mathsf T})_{ij}$ is nonzero.
This form separates the maximizer. These facts are \code{core_size}
and \code{core_covers}.
\end{proof}

Take any list of $s\ge r$ original labels, allowing repetitions.
Restrict the matrices to the list and add $2r$ pairs of columns
$(\mathbf e_i,0)$ and $(0,\mathbf e_i)$. These labels cannot belong
to a common independent set. Run the certifying algorithm of
Proposition~\ref{prop:det} on these $s+2r$ columns. Each retained
dictionary contains, at the added columns, the matrices $U,V$ of
its two row transformations. Indeed, a relation expressing a column
in terms of the added identity columns remains valid after every
pivot and the identity columns on each side remain independent.
Thus $U,V$ are invertible and the full dictionaries can be recovered
by forming $UA,VB$. Relabeling a selected position by its original
label keeps the unit property. Two positions bearing the same label
cannot both be selected.

Test \eqref{eq:dual}'s arc inequalities on the entire input with
the final prices, the unit-weight cut, and both prices at the saved
dictionary, using the first price twice when the second is absent.
All other certificate conditions concern selected labels or row prices
and hence are inherited. Acceptance is therefore sound for every list.
If the list contains the core, every check passes by Lemma~\ref{lem:core}
applied to the actual row changes. This also works for the unit weights,
which are constant on the original labels. Four wide products in strips
of width $r$ and four linear scans of the transformed matrices suffice.
Including restriction and generation of the certificates the cost is
at most
\[
       210000\,s r^3+C_1nr(\floor{\sqrt r}+1)
\]
for a fixed square-product constant $C_1$ (\code{Reduce.certifyCode}).

\subsection{Keeping a short list}

Suppose $n>r^6$ and $r>0$. Put
\[
 z=\floor{\sqrt r}+1,\quad g=rz,\quad M=gr,\quad h=r^3z,\quad
 W=hM,\quad b=\floor{n/W}+1,\quad l=2L_r .
\]
Take $b$ blocks of width $W$, extending the sequence of all original
labels with copies of a fixed label. Sort each block by increasing
priority, then divide it into $h$ consecutive groups of size $M$.
For $l$ independent masks $\epsilon\in\{0,1\}^M$, use the same mask
in every group of every block on that pass. Replace the group
$(e_1,\dots,e_M)$ by the vector
\begin{equation}\label{eq:aggregate}
                   v=\sum_{\nu=1}^M\epsilon_\nu T_{e_\nu}.
\end{equation}

Process the groups of each block in reverse order. Start a square
matrix $P$ of side $r^2$ at the identity. For each aggregate form
$u=Pv$. If $u=0$, skip the group. Otherwise take an $i$ with
$u_i\ne0$, record the group in slot $i$ and update
\[
                   P\gets P-uP_{i,*}/u_i .
\]
This zeroes row $i$ permanently. Include every label of every recorded
group, filling unused slots with a default group. The resulting list
has exactly $s=bl r^2 M$ entries.

\begin{proposition}\label{prop:wide}
The list contains the core with probability at least $1/2$. One complete
trial including verification costs $O(nrzL_r)$ on every tape.
\end{proposition}
\begin{proof}
Any linear form $\varphi$ vanishing on the already processed aggregates
satisfies $\varphi(Px)=\varphi(x)$ for every $x$. Initially this is
trivial, and at an update $\varphi(u)=\varphi(v)=0$ if the form also
vanishes on the new group. Thus a group separated from all earlier
processed groups is recorded (\code{Elim.history}).

Fix a core label and choose its last occurrence in a sorted block
containing it. Its separating form vanishes on every group strictly
to the right. On its own group, flipping the bit at the chosen position
changes the evaluation of \eqref{eq:aggregate} by a nonzero amount.
The probability of missing that label on one pass is at most $1/2$,
even if it occurs more than once. Independence across passes and
Lemma~\ref{lem:core} bound the total miss probability by
$r^2 2^{-l}\le1/4$. No independence across groups is needed.

We have $W=r^5z^2\le4r^6$ and $bW\le n+W\le5n$.
A binary merge sort of depth $6L_r$ suffices since
$W\le(2r)^6$. Splitting copies each entry once at a level. A merge
advances one of two cursors per output cell after a constant number of
scalar comparisons and reads. Thus sorting costs $O(bWL_r)$.
Computing \eqref{eq:aggregate} term by term as a dense tensor would
be too costly. Instead, split the group into $g$ tiles of $r$ columns
and multiply each left tile, with the masked columns set to zero,
by the transpose of the right tile. Sum the $g$ products entrywise.
Copying, masking and summation use $O(gr^2)$ operations and
Lemma~\ref{p:fixed} gives $O(gr^2 z)=O(Mrz)$ for the products.
The multiplication by $P$ and the update each visit $O(r^4)$ cells
per group, within $O(Mrz)$ since $z^2\ge r$.
The cost of all passes, including writing the list and drawing $lM$
bits, is $O(blWrz)$. Finally
\[
           sr^3=blW\,\frac{r^5}{h}
                =blW\,\frac{r^2}{z}\le blWrz .
\]
The certificate computation therefore fits the same bound
(\code{aggregateCode}, \code{wide_time}, \code{trial_ok}).
\end{proof}

\subsection{Tall matrices and empty inputs}

For $0<n<r$ handle each matrix in $\floor{r/n}+1$ consecutive blocks
of $n$ rows, padding the last with zeros. Start with an $n\times n$
zero summary. Stack the current summary with the next block to form
$X$ and replace the summary by $GX$, where $G$ is the generalized
inverse from Lemma~\ref{p:elim}. A combination killed by $X$ is killed
by $GX$, and the converse follows from $XGX=X$. By induction each
summary has exactly the column relations of the rows processed so far.
The square problem preserves both independent-set objectives. Extend
its output lists with empty slots and return infeasibility for the
original basis question since $n<r$ (\code{Tall.liftAnswer}).

Each block uses one elimination and one product of side at most $2n$,
besides $O(n^2)$ copies and tests. By the $2.251$ square exponent
in Lemma~\ref{p:fixed}, even the logarithmic factor of elimination
fits within $O(n^{5/2})$. The total reduction costs
$O(rn^{3/2})\subseteq O(nr^{3/2})$. The square solver's expected
and worst bounds are dominated by the corresponding bounds for the
original dimensions by monotonicity in the row count.

If either dimension is zero, the only common independent set is the
empty set. It is a basis exactly when $r=0$. The internal lists are
formed in $O(r+1)$ time, with input and output accounted for separately.
\section{Repetition, uniform generation and the main bound}\label{sec:assembly}
For $r\ge1$ use the integer budget
\[
  \mathcal B(c,d;n,r)=cnrz_r L_r^d,\qquad
  z_r=\floor{\sqrt r}+1,\qquad L_r=\ceil{\log_2(2r)}.
\]
The letter $D$ in the analysis of thin products is local to that
construction. We use $D_0$ from Section~\ref{sec:field} below and
reserve the final $D$ for \eqref{eq:time}.

\subsection{Choosing the branch and stopping the trials}

\begin{lemma}[Cutoff]\label{lem:cut}
Suppose each trial costs at most $t$ including its tape, is safe on
every tape, and succeeds with probability at least $1/M$ for an integer
$M\ge1$. Allocate $b=2ML_r$ independent trials. Return the first
accepted answer, using Proposition~\ref{prop:det} if all trials fail.
With $H_b=10+b(2t+26)$, the internal computation has cost at most
$H_b+96000nr^3$ and mean at most $H_b+24000nr$.
\end{lemma}
\begin{proof}
For $M>1$, $(1+1/(M-1))^M\ge 1+M/(M-1)\ge2$ by the binomial theorem.
Thus each block of $M$ trials fails with probability at most $1/2$,
also true for $M=1$. All blocks fail with probability at most
$2^{-2L_r}\le1/(4r^2)$. Allocating the full tape before execution
and charging even unused bodies gives $H_b$. Here $2t$ allows a
separate bound for sampling and execution, $26$ covers each iteration's
control, array access, tag handling and pairing, and $10$ covers the
outer constructors. Every acceptance is correct. Multiplying the
deterministic cost by the failure bound proves the expectation
(\code{LV.cutoff_exact}).
\end{proof}

For each fixed integer $k\ge0$ we have
\begin{equation}\label{eq:log}
       L_r^k\le4k^k r,\qquad
       \mathcal B(c,k;n,r)\le8c k^k nr^3 .
\end{equation}
For $k>0$ put $j=\floor{L_r/k}$. Then $L_r\le k(j+1)\le k2^j$
and $2^{kj}\le 2^{L_r}\le4r$. The case $k=0$ uses $0^0=1$.
The second inequality follows from $z_r\le 2r$.

Proposition~\ref{prop:wide} and Lemma~\ref{lem:cut} with $M=2$ give
a mean bounded by $\mathcal B(c,2;n,r)$ in the very wide case.
In the ordinary case of Proposition~\ref{f:trial}, the trial exponent is
$D_0+14$ and $M=O(L_r^2)$. The cutoff gives a mean bounded by
$\mathcal B(c_0,d_0;n,r)$ for $d_0=D_0+17$ and a fixed $c_0$.
The overhead $H_b$ is also covered by these budgets, hence
\eqref{eq:log} suffices for the worst case.

We still have to justify the large-rank assumptions in the ordinary
case. Set $a=578r$, $J=L_n+10$, $u$ as in Section~\ref{w:time} and
$Z=2^{1000}+10^8$. If $a<2^{1000}$ or $u<30000\cdot128J$, then
\[
  r\le (ZL_r)^{20}
\]
by $r\le a\le u^{20}$ and $J\le16L_r$. Hence
$nr^3\le\mathcal B(Z^{40},d_0;n,r)$ since $d_0\ge40$.
The program therefore tests whether
\begin{equation}\label{eq:gate}
             nr^3\le\mathcal B(c_0+Z^{40},d_0;n,r).
\end{equation}
When it holds use deterministic augmentation immediately. Its cost,
including constant overhead, fits the expected bound with coefficient
$96010(c_0+Z^{40})$. When it fails the large-rank assumptions hold,
so the paired trial is available (\code{Resources.enough}).
This threshold is for the asymptotic existence proof. The construction
makes no claim of a competitive numerical crossover point.

\begin{figure}[htbp]
\centering
\begin{minipage}{.96\linewidth}
\hrule\smallskip
\textbf{Solve}$(r,n;A,B,w)$ \hfill\emph{Branching by dimension}\\[-3pt]
\rule{\linewidth}{0.25pt}
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=4pt]
\item For $rn=0$ return the empty answers with basis flag $[r=0]$.
\item For $0<n<r$ summarize both matrices in row blocks, solve the
square instance, extend the two independent sets and mark the basis absent.
\item For $r\le n\le r^6$ satisfying \eqref{eq:gate}, return the answers
of deterministic augmentation.
\item For $n>r^6$ choose the masked restriction trial of
Proposition~\ref{prop:wide} and $M=2$. Otherwise choose the two-objective
trial of Proposition~\ref{f:trial} and $M=2(8q)^2$.
\item Take up to $2ML_r$ independent trials, returning at the first
acceptance. After the last rejection return the answers of deterministic
augmentation on the original problem of this call.
\end{enumerate}
\smallskip\hrule
\end{minipage}
\caption{The solver before conversion to membership arrays. The generator
resolves steps 1--4 and allocates the entire source of random bits.}
\label{fig:solve}
\end{figure}

\subsection{Paying for the program itself}

There is a difference between a proof that a family of finite trees
exists and a proof that one program constructs them all. We describe
the construction cost because this distinction affects the dependence
on $n$. Write $m=\max(r,n)$ and
\[
 S=\ceil{\log_2\max(1,m)}+2,\qquad
 W=\begin{cases}NR& n\le r^6,\\1& n>r^6.\end{cases}
\]
\begin{proposition}[Generation]\label{prop:gen}
One finite outer program constructs the tree and tape description of
Figure~\ref{fig:solve} at cost at most
\[
                     28m+15+WS^k
\]
for an absolute integer $k$.
\end{proposition}
\begin{proof}
The initial code compares the dimensions and iterates $m$ times,
doubling an accumulator starting at one until it reaches $m$ and
incrementing a counter starting at two on these doublings. The final
counter is $S$. Including the inactive iterations costs at most
$28m+15$ (\code{Start.setup_ok}).

For the remaining code the induction invariant is that a fixed
generator produces the prescribed handle from the current parameters
at cost $WS^{O(1)}$. The exponent is uniform over parameters.
A short quantity is bounded by $S^{O(1)}$. For a general index used
as a dimension we also permit a bound $2^{S^{O(1)}}$ on its value.
Such bounds are closed under sums, products and raising to short powers.
All index computations have to be generated. For instance powers use
a loop of multiplications, integer logarithms can use successive powers
and comparisons, and the prime $q$ is found by trial division up to
$2\ell$, a short bound (\code{Ix.degree}). Large indices here specify
dimensions, offsets or time bounds. They never serve as encodings of
collections of scalar data.

Here are the closure steps of the induction.
\begin{enumerate}
\item For a primitive, construct its tag and parameters. For a fixed
composition or a case split, add the costs of the required children and
a constant per constructor. A loop in the generated program uses a bound
and a body handle. When constructing a sequence of different bodies
over a short range we instead iterate in the generator, multiplying
the bound by at most a short factor. Passing a handle never erases
the execution cost of any use of its body.
\item For equal recursive shapes, build bottom up with the previous
handle available. This gives the fixed bilinear powers and quadrant
elimination. For halves of a length $v\le2^h$, there are only two
possible lengths at depth $j$, namely $\floor{v/2^j}$ and its successor,
clipped to the valid interval $[1,2^{h-j}]$. The halves at the next
depth are again in this pair of possibilities at that depth. Build
both handles together from the bottom up, starting with singletons.
This pays a short factor in $h+1$ for the merge sort, even on the
branch with $W=1$ (\code{Makes.halves}).
\item For different bodies at the leaves of a full binary recursion,
a per-node bound $w S^c$ gives at most
$2^{h+1}wS^c$ at height $h$. We use this rule only with
$w2^h\le WS^{O(1)}$. For example, a padded interval tree for $v+1$
positions has $2^h\le2(v+1)$ leaves. The search construction uses
this allowance for arrays of subprograms indexed by an interval and
a buffer position. The per-position bound can be propagated down
the tree because both subtrees are charged in the rule.
\end{enumerate}

To check the last resource condition, in the ordinary branch the
position bound is $m_0+1$ and the buffer bound is
$K=2^{\ceil{\log_2 z_a}}$. We have
$K^2\le16a$ and
\[
 K(m_0+1)\le(16\cdot578)579\,nr .
\]
This is the estimate in \code{Request.widths}. Smaller projections
inherit it. Dyadic choices of projection size, recursion levels for
products, digit lengths, and the parameters $J,L,\ell$ range over
short lengths. The two thin-product generators use the computed radius
$h\le2J$ of their local construction. They emit the code for the formula
search whose execution was charged in Section~\ref{sec:products}
(\code{Setup.Offer.catalog}). The unrestricted depth allowances
$4$ and $100$ are fixed. Repetitions of an identical body use the
loop constructor. Thus composing the search, projected calls, alarm
and verifier preserves the invariant. In the very wide branch the
same sort, elimination and product bodies are reused across all groups
and blocks. In the tall branch the square request uses at most
$n^2\le nr$ units of multiplicity. Zero dimensions require only the
fixed empty-output construction with the given bounds.

These inductions on the commands produce both the tape and code
handles. The formal composition is \code{Request.package},
\code{Request.candidate} and \code{Request.all}. Since $S\ge2$,
a fixed multiplicative constant can be absorbed by increasing $k$.
This proves the claimed bound (\code{Setup.prepared}).
\end{proof}
\subsection{Conclusion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the finite product formulas, their generators and the constants
from the preceding bounds. Use the program of Proposition~\ref{prop:gen}.
By Propositions~\ref{prop:det}, \ref{prop:inspect}, \ref{f:trial}
and~\ref{prop:wide}, every accepted answer is correct. The cutoff,
the dimension test and the treatment of tall and empty instances show
that the interior cost, including sampling and pairing with the input,
has mean at most $\mathcal B(C_*,d_*;N,R)$ and worst case at most
$D_*NR^3$ for fixed natural constants. All recursion in the generated
code has finite bounds. The alarms of Lemma~\ref{lem:clock} enforce
the required caps even on an unsuccessful simulation.

For clarity, transferring this argument to an arbitrary universe of
fields requires no change of program. The finitely many input entries
generate a countable subfield, since finite expressions over finitely
many symbols form a countable set. Take an isomorphic copy in the
small universe. A field embedding preserves and reflects all zero
tests, and commutes with arithmetic including totalized inversion.
Induction over commands therefore transports the output and duration
on each tape. Every independent-set test is preserved and reflected
by the minor criterion. The real weights are unchanged. This proves
the transfer used in \code{Scalar.restrict_input} and \code{solution},
without computing the subfield.

Set $A_k=43+8^k+3^k(4k^k)$. The first two terms $28m+15$ in the
generation cost are at most $43NR$. If $n\le r^6$, then $S\le8L_R$.
Otherwise $W=1$, $S\le3L_N$, and \eqref{eq:log} bounds $S^k$ by
$3^k4k^kN$. Hence the whole generation cost is at most
$\mathcal B(A_k,k;N,R)$. By Proposition~\ref{prop:run}, loading and
reading out together cost at most $73NR$. Reading out selects exactly
the labels in the internal slots. In particular the determinant
condition is equivalent to common independence of size $r$.

Finally use \eqref{eq:log} for the worst case and
$z_R\le2\sqrt R$ for the expectation. The constants
\[
 C=2(A_k+C_*+73),\qquad d=k+d_*,\qquad
 D=8A_k k^k+D_*+73
\]
suffice in \eqref{eq:time}. All three projections of the answer,
the universal time bound and the mean refer to the run in
\eqref{eq:cost}. This is the composition in \code{WLMI.uniform}.
\end{proof}
\section{Polynomial bit length on rational inputs}\label{sec:bits}

We prove Theorem~\ref{thm:strong}. There are two reasons to examine
the computation itself. First, a sequence of $t$ squarings starting
at two produces a number with $2^t+1$ binary digits. Second, a
rejected proposal can have been computed using incorrect support
answers. Correctness of the final verifier alone gives no information
about the sizes of the discarded values.

\subsection{Input size and the choice of implementation}\label{sec:implementation}
Write $\ell_{\rm in}$ for the input length in this section. For a
rational $a/b$ in lowest terms with $b>0$ count the binary digits
of $|a|$ and $b$, counting zero as one digit. Include a sign and
use an explicit array encoding with row and column delimiters.
Up to constant factors we can take
\[
 \ell_{\rm in}=1+r+n+\sum_{i,j}\bigl(\operatorname{bits}(A_{ij})
          +\operatorname{bits}(B_{ij})\bigr)
          +\sum_j\operatorname{bits}(w_j).
\]
In particular the convention also covers empty dimensions. An
encoding with only the two dimensions on a completely empty input
can instead handle that case directly. We take $P$ to be a fixed
polynomial in $1+r+n$ bounding the number of executed operations
on every tape, enlarged to cover the bookkeeping described below.
In formulas about a particular matrix we retain the local notation
of the earlier sections. All height estimates in this section are
bounds on magnitudes by powers of two. Exponent $b$ allows a magnitude
of $2^b$ and hence $b+1$ digits.

Use the concrete bilinear maps, eliminations and searches described
above. On rational data all three alphabets will be distinct, so
the formula selected in Theorem~\ref{p:thin} satisfies the entire
predicate of~\eqref{p:id} on every tape. The search itself can still
evaluate many unsuccessful candidates. Use
the additional checks of Sections~\ref{sec:heights}
and~\ref{sec:pivotbits} before propagating a new matrix state.
When a check fails, use the specified safe state. For example, a
rejected lift returns the saved parent with zero notes. A rejected
wide pivot leaves the walk unchanged. The caller can continue. The
independent input-field verifier excludes every incorrect proposal.
A timeout or a failed verification leaves the subsequent
methods available. The final fallback is unchanged.

The checks consist of field tests, comparisons, scans and
rank information from the same eliminations. They are applied
over every field. They never examine a numerator, denominator or
bit length. For the third method implement them in the same
coordinate arithmetic as the rest of the candidate. The additional
work and the validity of the success estimate are detailed in
Section~\ref{sec:bitfinish}. We first bound the sizes of the
numbers, including every prefix before or after a failed check.

\subsection{The auxiliary field on every tape}\label{sec:height-ring}
Over $\mathbb Q$ method 1 has a distinct alphabet. Nevertheless its
candidate can time out or fail verification. The program can then
reach both other methods. The modified sampling in
Section~\ref{sec:field} ensures that even a rejected attempt in
method 3 admits a field interpretation.

\begin{lemma}[The second alphabet]\label{lem:second}
On rational data all $2^\ell$ binary sums of the powers supplied
by method 2 are distinct, including for an empty random subset.
\end{lemma}

\begin{proof}
The base $z$ avoids $0,1,-1$. Write $z=a/b$ in lowest terms with
$b>0$. If two different binary sums coincide, subtract them and
remove the lowest common power of $z$. The resulting relation
has constant and leading coefficients equal to $1$ or $-1$.
For degree $k$, clearing the denominator gives $a\mid b^k$ and
$b\mid a^k$. Coprimality forces $|a|=b=1$, a contradiction.
The formal proof \code{Uniform.BinaryWords.separate} uses the
first differing digit in each of the two orders.
\end{proof}

\begin{lemma}[Integral coordinates]\label{lem:height-ring}
For each ticket of method 3 over $\mathbb Q$ there is a number
field $F=\mathbb Q(\theta)$ of degree $q$ with the prescribed
power basis. Put $H=3q+2$ and $L=(q-1)(H+1)+q$.
In the order $\mathbb Z[\theta]$, addition of integral vectors
of exponents $b,b'$ costs at most $\max(b,b')+1$ in exponent,
and multiplication costs at most $b+b'+L$.
Suppose a table of elements of $F$ has a common nonzero denominator
in this order, with the denominator and all integral numerators of
exponent at most $b$. Its rational coordinates have one nonzero
integer denominator and integer numerators of exponent at most
\[
                        q(b+L).
\]
The two base-field methods use $F=\mathbb Q$ and can take $L=0$.
\end{lemma}

\begin{proof}
For raw words $0\le a_i<2^{3q}$ the polynomial is
\[
                  X^q-\sum_{i<q}(4a_i+2)X^i.
\]
All lower coefficients are even and its constant coefficient is
nonzero modulo four. Eisenstein's criterion at two and Gauss's lemma
give irreducibility over $\mathbb Q$. Its lower coefficients have
absolute value less than $2^H$. This is the argument of
\code{Uniform.Equation.irreducible}, \code{adjusted_bound}
and \code{has_basis}. In particular all inversions in the coordinate
simulation have the indicated field interpretation, including the
zero convention.

Addition is coordinatewise. Multiplication by $\theta$ shifts a
vector and folds back the last coordinate using the relation. This
raises the exponent by at most $H+1$. Multiplying by a general
integral element is a sum of $q$ multiples of the first $q$ shifts,
including the unshifted vector. Allowing $q$ bits for the sum gives
the stated bound. To divide by a nonzero integral denominator $d$,
form its multiplication matrix. Column $j$ represents $d\theta^j$,
so every entry has exponent at most $b+(q-1)(H+1)$. The matrix is
invertible. Cramer's rule gives one common denominator, its
determinant, and the same bound for the replacement determinants
since $q!\le 2^{q^2}$. This is \code{Height.Table.decode}.
The determinants need never be computed. Reducing the coordinates
can only decrease the magnitudes.
\end{proof}

An element of $F$ is stored as $q$ reduced rationals. Conversely,
given polynomially many coordinates of polynomial bit length, the
product of their denominators clears them all with polynomial bit
length. The reciprocal of a nonzero fraction in the order exchanges
its numerator and denominator. A zero reciprocal gives zero. Thus
a fixed number of field operations on polynomial-height elements
has polynomial height. The work \emph{inside} a simulated operation
also needs a bound. The powers $P_c^jv$ in Section~\ref{sec:field}
are obtained by successive shifts, with a common rational denominator
and polynomially bounded exponent at each shift. Their partial dot
products satisfy the same estimate by clearing the two input vectors.
Inverting the resulting $q\times q$ rational matrix uses the
base-field elimination estimate of Section~\ref{sec:pivotbits}.
That estimate over $\mathbb Q$ uses no extension-field simulation.
Hence it applies here without a circular dependence.
The bounds on the stream of columns and the partial dot products,
including the update following the last emitted column, appear in
\code{Uniform.Rational.scalar_components}. The target of the actual
rectangular elimination is treated in \code{Uniform.Rational.elimination}.

In method 3 the first $\ell<q$ basis vectors are linearly
independent. Together with Lemma~\ref{lem:second} and ordinary
binary expansion this gives distinct alphabets on every rational
tape. In particular \code{Uniform.Rational.all_formulas} gives the
validation predicate for all three formula searches in their
prescribed size range. Incorrect random support answers or singular
changes of basis can still occur. We treat those next.
\subsection{Maximal minors through the weight recursion}\label{sec:heights}

A fresh determinant estimate after every change of basis would multiply
the preceding bit bound by the row count. We keep a single scale for all
the maximal minors of a matrix. This also controls both factors in
\eqref{w:pack}.

Use the integral coordinates of Lemma~\ref{lem:height-ring}. Write
$S_b$ for the integral elements whose coordinates have absolute value
at most $2^b$. We use
\[
       S_b+S_b\subseteq S_{b+1},\qquad
       S_b S_h\subseteq S_{b+h+L},\qquad -S_b=S_b .
\]
The multiplication loss $L$ is zero over $\mathbb Q$ and
$(q-1)(H+1)+q$ in the auxiliary field. These are the bounds of
\code{Height.Coords.shift}, \code{Height.Coords.mul} and
\code{Height.powerGauge}.

A table has \emph{height at most $b$} if some $0\ne d\in S_b$ puts
every entry in $S_b$ upon multiplication by $d$. An $m$-row table
$D$ has \emph{projective height at most $b$} if a single nonzero
field element $\lambda$ satisfies
\[
             \lambda\det D_f\in S_b
       \qquad\text{for every ordered $m$-tuple of columns $f$.}
\]
There is no size requirement on $\lambda$. The multiplier and the
list of minors are used only in the proof. Both definitions include rank-deficient
tables. A table of height $b$ has projective height at most
$m(b+L+m)$. Indeed, use $\lambda=d^m$ and expand the integral
determinants along a row. At size $j$ multiplication costs at most
$b+L$ additional bits and summing the terms costs at most $j$ more.
The empty determinant is one. See \code{Height.Gauge.det} and
\code{Height.Table.frame}.

\begin{lemma}[Changing and projecting a dictionary]\label{lem:minorheight}
Let $D$ have projective height at most $b$. Each mixing letter $x_j$
has a common denominator $0\ne t\in S_h$ with $t x_j\in S_h$.
Put $\Delta=h+L+1$.
\begin{enumerate}[label=(\roman*)]
\item Column selection, relabelling, invertible row operations and
the equality cut of Lemma~\ref{w:cut} under its entrywise domination
hypothesis preserve the bound $b$.
\item Projecting away the span of $c$ external mixtures from
Section~\ref{w:lift} gives projective height at most $b+c\Delta$.
Additional columns can accompany the internal columns through the
projection.
\item If a basis consisting of pure columns or mixtures
$U_j+x_j V_j$ is normalized to the identity, the resulting table has
height at most $b+m\Delta$. For an entirely pure basis, height $b$
suffices.
\end{enumerate}
\end{lemma}

\begin{proof}
Selection only restricts the list of minors. A row permutation can
be accompanied by the same permutation of tuple positions. A row
change $R$ replaces $\lambda$ by $\lambda/\det R$. Under domination
the cut keeps an entire determinant or replaces it by zero, by
Lemma~\ref{w:cut}. In particular cancellation in the old determinant
causes no difficulty.

With $s$ slots already mixed the common multiplier is
$\lambda t^s$. Mixing one more slot replaces an old scaled determinant
by $t z_0+(t x_j)z_1$, where $z_0,z_1$ are the two scaled determinants
for its pure choices. This costs at most $\Delta$ bits regardless of
cancellation. To project, choose $s\le c$ of the external mixtures
forming a basis of their span. Change coordinates to make them the
last $s$ unit columns. Complete each internal tuple with these columns.
By block triangularity, its determinant equals that of the internal
restriction. The cost is at most $s\Delta$, proving (ii).

For (iii), append the basis mixtures conceptually and retain all
original columns. In a maximal minor at most $m$ slots are mixed.
Pad the remaining slots by using coefficient zero so the multiplier
$\lambda t^m$ is the same for every minor, with the adjustment for
the common row change in (i). Each entry of the normalized table is
the ratio of a one-column replacement minor to the basis minor.
The scaled basis minor therefore supplies a common nonzero denominator.
For pure columns apply this argument directly with $\lambda$.
The Lean proofs are \code{Height.Frame.select}, \code{relabel},
\code{row}, \code{cut}, \code{mix}, \code{project},
\code{mixedEntries} and \code{entries}, with the same namespace
prefix throughout. The rational versions of the two height predicates
are identified by \code{Height.rational_frame} and
\code{Height.rational_table}.
\end{proof}

\paragraph{The invariant for two factors.}
Write $D=[U\mid V]$ with $V=XY$ and keep projective bounds on
\[
                 [D\mid X]\qquad\text{and}\qquad [Y\mid I_a].
\]
These distinguish the two factors even when $XY$ vanishes.
During a row change of $D$ apply the same change to $X$.
The new left factor $X'$ is exactly the one obtained from the small
inverse formula of Section~\ref{w:lift}. For example,
$(I+LR)^{-1}L=L(I+RL)^{-1}$ by multiplication on both sides,
where in this formula $L,R$ denote the two matrices in that section.
On projecting, retain all auxiliary columns $X'$ in (ii) and restrict
$Y$ to the internal columns. This charges $c\Delta$ to the first
bound and zero to the second. Permuting the order of pairs changes
neither bound.

For a lift let $s,p$ be the row and column prices in the full chart,
let $q_j=p(j,1)$, and take the selected basis $N$ of $[Y\mid I_a]$
with prices $d_k$ as in Section~\ref{w:lift}. The columns of $X'N$
are selected columns of $[D\mid X']$ in this chart. They are either
red columns or columns of $X'$ with price zero. The new left-hand
table, before the cut, is thus obtained by selection. For the other
table select $[Y\mid N]$ and multiply by $N^{-1}$, giving
$[N^{-1}Y\mid I_a]$. Use row prices $d_k$ and give the identity
columns those same prices. Both augmented cuts preserve the old
projective bounds when the support inequalities hold. The trimmed
factors still multiply to the cut red matrix because every nonzero
summand satisfies $s_i\ge d_k\ge q_j$. This uses
\code{Height.Frame.panelRow}, \code{Height.leftUpper},
\code{Height.Frame.factors}, \code{Height.Frame.withId} and
\code{Skin.BasisFor.cut}.

\paragraph{Guards on unsuccessful trials.}
The inverse used here is zero on a singular square matrix. Raw
elimination may still produce a nonzero partial inverse. The test
\code{Gauss.det_test} checks the selected diagonal, and
\code{Flag.invCode} returns zero when the test fails. At
initialization a singular $C$ therefore gives $X=0$, $Y=A$,
$V=0$ and $U=I$. At a dense projection a singular mixed basis
sends the all-zero matrix to the child. Both outcomes are allowed.
Neither needs to represent the intended family on this tape.

On a dense lift let $F$ consist of the proposed internal basis and
external mixtures. Compute $H=F^{-1}D$ once. Selecting and mixing the
same columns of $H$ gives $F^{-1}F$. Require this to equal $I$,
which is equivalent to $\det F\ne0$ even in dimension zero.
See \code{Height.Local.complete_iff}. In factored form check the
changes at projection, lifting and final mixed normalization. For
a change $I+LR$ the small inverse already gives the transformed
panel $Z=L(I+RL)^{-1}$. Check that $Z=0$ implies $L=0$.
Indeed, if $I+LR$ is singular then so is $I+RL$, so $Z=0$, whereas
$L=0$ would give the identity. If $I+LR$ is invertible then
$(I+LR)Z=L$.
One can test the implication separately for each block of columns.
These are the tests in \code{Height.Test.image_inv} and
\code{Height.Test.pair_rank}. Before using this identity for the
chart of the returned internal basis, verify that the list of $a$
panel positions contains every pure red choice.
Use the actual columns selected from $[Y\mid I_a]$ for $N$, including
when a price is zero. Test the support inequalities for every cut.
A temporary computation used only to read prices from the supplied
hint may use the totalized elimination even if the hint fails to give
a basis. Its matrix is discarded and never becomes a new dictionary.

If a check fails, return the saved parent dictionary with three zero
price arrays. In particular a failed factored projection skips the
child, and a failed final normalization discards the whole proposed
update, including its factors. The caller can continue with the
usual interface. No validity of these zero prices is asserted.
All later lifts run their checks even if a child has returned an
incorrect proposal. The final verifier still decides acceptance.

In a dense table scan all entries. With factors, check $s_i\ge0$
for each row and require
\[
 (X'N)_{ik}\ne0\ \Longrightarrow\ s_i\ge d_k,\qquad
 (N^{-1}Y)_{kj}\ne0\ \Longrightarrow\ d_k\ge q_j .
\]
The first implication is tested directly. The second holds for every
input by the basis selection guarantee \code{Skin.BasisFor.major}.
Together they imply the red inequalities without forming the product.
For a selected red label the red column is the corresponding unit
vector. Check its price equality and the support inequality on the
actual blue column, computed from the exceptional panel and this unit
vector. For each other position the blue column is
$e_j-\beta_j V'_j$. Check $s_j=p(j,0)$ and require either $\beta_j=0$
or $p(j,0)=q_j$. These conditions give the blue inequalities as well.
They justify the exceptional-panel and diagonal updates by
\code{Skin.Board.Respect.trim_ok}. A repeated active label in the
padded list gives identical transformed columns in every occurrence.
Thus a scan of the slots suffices even with repetitions.
The checks cost $O(m^2)$ in dense form and
$O(ma)$ in factored form apart from already budgeted eliminations and
products. They fit Section~\ref{w:time}. The successful events of
Lemma~\ref{w:ext} and the basis selections there give all these
conditions. The Lean statements \code{Height.WideGate.test} and
\code{Height.kit_selects} justify the narrow test and the concrete
choice of columns. The original local failure bounds still hold with
the guard included in the success event. See \code{Height.initialGate},
\code{Height.denseProjection}, \code{Height.wideProjection},
\code{Height.denseLift}, \code{Height.wideLift} and \code{Height.wideKeep}.
In particular a support query alone need never certify an inequality
on an unsuccessful trial.

\begin{proposition}[Height along a recursive execution]\label{prop:recheight}
On rational inputs the guarded weight recursion preserves polynomial
bit lengths in its matrix states on every random tape, including
the computations before and after any failed check.
\end{proposition}
\begin{proof}
Let $m_0$ bound the number of pairs. All letters used on one trial
admit a common height $h$ polynomial in $\ell_{\rm in}$. In the first
alphabet they are short integers. In the second they are binary sums
of powers of a subset sum of padded entries or of the replacement
base two, with exponents less than $\ell$. Use the product of the
input denominators for this base and its $\ell$th power for all the
letters. In the power basis the
third alphabet has coordinates zero or one. A pure basis position
can use coefficient zero. Thus $\Delta$ is polynomial. The three
estimates are \code{Height.Letters.radix}, \code{subsetPowers}
and \code{rootPowers}.

Initialize \eqref{w:pack} by the product, inverse and product given
there, allowing zeros in padded coordinates. These are a fixed number
of stages on tables of polynomial height. Their internal arithmetic
is covered by Section~\ref{sec:pivotbits}. Form the two initial
projective bounds once by determinant expansion and denote their
maximum by $b_0$, increasing it to cover the initial tables too.
The dense representation uses the bound on $D$ alone. We can pass
to this representation by column selection. The same initialization
bound holds for a singular $C$ by the zero-inverse convention.

Follow the ancestry of any retained table, including all successive
rounds in its call. At $m$ pairs, let $b$ be the current projective
bound on the left table or on $D$ in dense form. We maintain
\[
                    b+m\Delta\le b_0+m_0\Delta .
\]
A nonsingular projection eliminating $c$ pairs raises $b$ by at
most $c\Delta$ and reduces $m$ by $c$. A singular dense projection
resets $b$ to zero. Indeed the zero table has height and projective
height zero, including when the child has no rows and the empty
minor is one. An accepted lift uses the child's labels and prices
to filter a chart of the saved parent. It preserves the parent's
projective bound by (i). Reapplying the mixed normalization is a row
change. A rejected round keeps the parent bound unchanged. Thus the
same inequality holds for each subsequent round. The bound on the
right table stays at most $b_0$.
By (iii), the normalized matrices and both factors therefore have
height at most $b_0+m_0\Delta$ at every depth, independently of
the number of lifts. In dense form also keep this ordinary height
bound explicitly, so it persists when coordinates are copied from
a singular projection. The identity in the second table already gives
a pure basis. Immediately after a cut, the stored entries are copied
or zeroed. The exceptional panel comes from transforming unit vectors
in the preceding mixed chart, and the diagonal coefficients are
selected letters or zero. Between normalized states each update uses
a fixed number of products, eliminations and selections on these
bounded inputs. Section~\ref{sec:pivotbits} bounds their intermediate
values even on a singular query or an interrupted check. Thus these
local costs in height never compound along the sequence of retained
tables.
\end{proof}

\paragraph{Correspondence with the formal statements.}
The algebraic transitions for nonsingular charts are collected in
\code{Height.Lineage.bound}. To include all tapes,
\code{Height.PackOK.startAll} covers the initial specialization and
\code{Height.Local.projectionSafe} includes the singular dense
projection. The recursive calls use \code{Height.Local.denseCall}
and \code{Height.Local.wideCall}. The latter uses
\code{Height.Test.roundW} internally and replaces its failure tag
by the saved parent and zero prices. The dense call uses
\code{Height.Local.note_eq} for the same choice on return.

The height bounds for the messages actually sent to the children
are \code{Height.Local.denseOfferSafe} and \code{Height.Test.safe_sendW}.
The bounds on the returned dictionaries are
\code{Height.Local.denseCallSafe} and \code{Height.Local.wideCallSafe}.
They hold on every tape even with arbitrary child programs.
\code{Height.ProgramPath} follows these program outputs starting from
the initial specialization. It allows permutations and conversion to
dense form, and tracks the alphabet supplied with each message.
\code{Height.ProgramPath.bound} gives one bound for every such sequence.
\code{Height.ProgramPath.padded} includes the binary dummy columns
without increasing the common input height. For reduced numerators
and denominators see \code{Height.ProgramPath.reduced} over
$\mathbb Q$ and \code{Height.Ticket.compiled} for the rational
coordinates of the auxiliary field. These theorems concern the
retained matrices, factors and mixing coefficients. The estimates
inside a single update also use Section~\ref{sec:pivotbits}.

The proofs for the surrounding control flow are in the namespace
\code{Height.Origin}. The theorem \code{submitted} identifies the
initial dictionary used in both calls, including the call with a
hint. The theorems \code{dChild}, \code{wChild} and \code{borrow}
cover the messages on descent and the change to dense form.
The ordering and adaptive selection of a cut preserve membership
in \code{ProgramPath} on either branch of each comparison.
In particular, the plot calculation for a wide instance can
rewrite prices and still transmits the same two matrices.
The theorems \code{dCombine} and \code{wCombine} follow the
actual tapes of the loops. At a continuation the next round and
both saved return frames carry dictionaries in \code{ProgramPath}.
They also identify the arguments of the return operations on those
frames. The theorems \code{solve}, \code{localRun}, \code{paired}
and \code{dProceed} instantiate the loop invariants for the concrete
factored and dense programs. These statements require no success
of a digit call or a support query.

Under the original success hypothesis for the child,
\code{Height.Local.denseCall_ok} and \code{Height.Local.wideCall_ok}
preserve the local failure bounds. The dense overhead is unchanged.
The factored overhead before sorting is at most three times the
original one. The child's work is charged once in either case, and
the tape bounds are unchanged. The proofs of field independence
and staged generation include the new calls, with the generation
steps in \code{WLMI.Height.Staged}.
\subsection{Weights, auxiliary computations and generated coefficients}\label{sec:weightbits}

We analyse prefixes of executions. This includes a rejected proposal and
the last instruction executed before a timeout. Increase the dimension
polynomial $P$ by a fixed factor if necessary to count the elementary
updates below. We store each rational in reduced form with a positive
denominator. Say it has exponent at most $b$ if the absolute numerator
and the denominator are both at most $2^b$.

\begin{lemma}[Shared denominators]\label{lem:weight-trace}
Start with rationals of individual exponents summing to at most $b$.
Keep old values available for reuse. A step may choose two of them,
$x,y$, and append
\[
             z=(a x+u y+v)/q,
 \qquad a,u,v\in\mathbb Z,\quad q\in\mathbb Z_{>0},
 \qquad \max(|a|,|u|,|v|,q)\le 2^k .
\]
All choices may depend on the execution so far. After $t$ steps one
positive denominator and all numerators on that denominator are bounded
in magnitude by $2^{b+t(k+2)}$.
\end{lemma}

\begin{proof}
Initially take the product of the input denominators. Scaling one
numerator uses only the other denominators, so the initial bound is
$2^b$. If the old denominator is $D$, change it to $Dq$. Multiply
every old numerator by $q$. For the new one use $aX+uY+vD$, where
$X=Dx$ and $Y=Dy$. Each bound increases by a factor at most
$3\cdot 2^k$. This proves the result by induction. Reducing a fraction
can only decrease the two magnitudes. The common denominator is an
analysis device and no rescaling of stored arrays is charged or required.
\end{proof}

\begin{proposition}[Rational weight arithmetic]\label{prop:weight-bits}
For rational input weights, all computations in the real scalar sort
use $O(\ell_{\rm in}+P^2)$ bits per scalar on every tape. This bound also
applies when the two matrix representations are over an unrelated field.
\end{proposition}

\begin{proof}
First follow the values carrying input weights. Constants zero and one
can be included at exponent zero. A separate integral computation
starting at zero and one with additions, subtractions and selection has
absolute values at most $2^P$, by induction on the number of executed
additions and subtractions. This applies also when comparisons or
support tests determine the next operation. We check where such
integers can multiply a price.

In Sections~\ref{sec:fallback}, \ref{sec:bridge} and~\ref{sec:aspect}
the relevant operations are sums, differences, comparisons and selection.
The cardinality bonus multiplies an extremal range plus one by $2r+1$
using repeated addition. The other component of a lexicographic
distance is an integer updated additively. Neither matrix entries
nor their digits are converted to prices.

In Section~\ref{sec:weights} the exposing class numbers are ranks,
formed by counting comparisons, including after a lexicographic
refinement. Extending them selects an old rank or zero. The price
corrections and certificates are separate from these ranks. A forest
coordinate is a signed sum of edge weights. Residuals, extrema,
path lengths, seeds, and the shifts in Lemma~\ref{w:repair} use
addition, subtraction and selection. Products such as $C_0\rho\,p(e)$
in lifting use a power of two and an integral rank $p(e)$. The
quantile calculation passes back a correction and an absolute residual.
The tests in Section~\ref{w:round} select a tolerance or divide it by
a power of two. Every power used in the scale parameters is formed
by successive doubling. Consequently its exponent is at most $P$
whenever it is used.

For Section~\ref{sec:search}, separate the remainder $t_e$ from the
integer digit weight $u_e$. The two updates are $2t_e\pm W$ and
$2u_e\mp1$, with $W=2^j\rho$. Only the sign test connects the
remainder to the integer search. Its group prices start at zero.
The initial scores, their shifts, slacks, tentative distances,
truncations, new labels, and unit boosts in the search use integer
addition, subtraction and selection. Thus the $\pi_g$ used to return
$w_e-\rho\pi_g$ in Section~\ref{s:finish} are integers of magnitude
at most $2^P$. This argument concerns the arithmetic instructions
even when a search decision is wrong. In particular it does not use
the potential bound for a successful search.

These operations fit Lemma~\ref{lem:weight-trace} with $t,k\le P$
and $b\le\ell_{\rm in}$. An inverse of $2^j$ taken separately has
exponent $j$. Thus the exponent for the prices is at most
$\ell_{\rm in}+P(P+2)$. Two other computations use the same scalar sort.

\emph{Forest lengths.}
In Section~\ref{w:quant}, edge lengths start at one and change only
by doubling. Their sum $U_0$, the integer $96b$ for a positive
exception budget $b$, and $4j$ have $O(P)$ bits. The radius
$h_0=U_0/(96b)$ and rate $4j/h_0$ have the same bound. At budget
zero one can use a spanning forest. The equivalent implementation
with $L=4(\#\text{vertices}+\#\text{edges}+1)$ uses radius $L^2$
and rate $1/L$. Arrival times are sums of lengths. If clipped at
the radius, they all have a common denominator dividing $96b$ for
the current positive budget. Widths are counts, so the volume
$1+\sum d\,\Delta t$ over all processed intervals in a tree has
this same denominator bound and $O(P)$ bits. The product of rate
and volume is only compared. It is never used as an edge length.
Only the decision to double a length can pass from one sweep to the
next through the residual test.

\emph{Conditional expectations.}
In the coloring of Lemma~\ref{p:primer}, let $N$ be the table size
and $c$ the value in the palette slot. The counting loop gives
$q=\min(N,c)$ even for an invalid assignment. The code evaluates
$(q-1)q^{-1}$, which is zero at $q=0$ by the convention for
inversion (\code{ColorHeight.tally_on}, \code{ColorHeight.miss_on}).
For $q>0$ a color test sums products of factors $0,1,(q-1)/q$.
With at most $B$ factors per product and $A$ summands, pad products
with ones. Every partial product or partial sum admits denominator
$q^B$ and numerator between zero and $(A+1)q^B$. Each factor is
multiplied individually, so $A,B\le P$ for nonempty sums and
products actually processed. Counting uses successive additions,
so $\log_2 q=O(P)$. This gives $O(P^2)$ bits. At $q=0$ only zero
and one occur as factors. Only the chosen color is carried forward.
This covers the auxiliary real computations.
\end{proof}

\paragraph{Counters, addresses and time limits.}
The dimension generator of Proposition~\ref{prop:gen} uses indices
of at most $S^{O(1)}$ bits for $S=\lceil\log_2\max(1,n,r)\rceil+2$.
For a product the bit bounds add, and a sum increases the larger
bound by at most one. The powers in the generator are formed by
multiplying by the fixed base of that power at most $S^{O(1)}$
times, so the same estimate holds for the intermediate products.
The initial doubling stops upon reaching the dimension threshold.
Integer logarithms and the search for a prime use these same
operations and quotient, remainder and comparison. In the
generator's complete binary recursion a child index is $2i$ or
$2i+1$. Hence the index at depth $j$ from the root numbered zero
is less than $2^j$. The depth is short, and the fold counters are
bounded by their requested lengths. These observations apply to
all intermediate index expressions of the construction in
Proposition~\ref{prop:gen}. They include the integer parameters
written to the instruction tree and the description of the random
tape. The remaining state passed recursively consists of handles to
previously constructed code and descriptions.

The inner program uses bounded indices, their sums and products for
addressing, and counts of iterations or events. In the formula search,
slot values and loop indices are bounded by the table side $N\ge1$.
The search for a best color uses sums of indicators. On an invalid
assignment the slots for zero and one may have other values. Even then
a sum starts with a slot value and adds at most $N$ further slot
values, so it is at most $N(N+1)$. Each update of the label table
caps its entries at the table side. This preserves every
admissible label and also bounds the next state on an invalid slot
assignment (\code{NumberHeight.clamp_eval}). The powers in
\code{Design.NatG.pow}, \code{Design.Power.powCode} and
\code{Design.Power.partCode} use a fixed base throughout each loop.
For an $a$-bit base and a $b$-bit initial value, the product
after $j$ updates has at most $b+ja$ bits. In \code{Design.NatG.pow}
the initial value comes from the slot for one, so
$b\le 1+\ceil{\log_2 N}$ even for an invalid assignment. Both
\code{Design.Power} routines start at the literal one.
Strides are updated by the same rule. The inputs to these loops
are dimensions, slot-derived sizes and table indices. Outside the
loops there are only a fixed number of nested coordinate conversions.
Counts, mixed-radix encodings and offsets therefore involve at most
$P$ additions or successive multiplications by dimension bounds. For instance, an
update $i\gets mi+j$ with $m,j<2^a$ increases the bit length by at
most $a+1$. Signed counters add or subtract. A time limit is a
generated integer. The remaining budget only decreases, including
when a simulation restarts an alarm with a separately prescribed
budget as in Lemma~\ref{f:clocks}. Store shared arrays, continuations
and trees by addresses of allocated cells. Their number is bounded
by the input size plus a constant times the work done, using lazy
evaluation for suspended loops. All of these integers have polynomial
bit length.

\paragraph{Field coefficients in the formula search.}
We spell out the choice of implementation for Sections~\ref{sec:products}
and~\ref{sec:field}. This part assumes rational matrix entries and
uses Lemma~\ref{lem:height-ring}. The output specification alone
would allow repeated squarings whose results are discarded before
returning the correct formula. Accordingly, \code{Design.Factory}
also requires a proof of \code{ColorHeight.Controlled} for the
search expression. The proof bounds one operand of each
multiplication and the argument of each inversion, including
at every iteration of a bounded fold (\code{NumberHeight.Inspect}).
The construction in \code{Design.Capsule.builder} supplies this
proof. It expands fixed local coefficient expressions into alphabet
reads, constants and field operations (\code{Design.expand_local}).

In \code{Design.Expr.lock}, each \code{Expr.seekStep} tests the
previous candidate. It keeps that candidate if it passes. Otherwise
it evaluates the expression afresh with the slot set to the next
index. The old coefficients never enter the arithmetic of the
replacement. A replacement in the last iteration need not be tested
again. If some assignment passes, the returned formula satisfies the
entire test predicate by \code{Expr.seek_ok} applied to the nested
searches.

Write $N_0=2^{O(h)}$ for the
local table bound, with $h=O(\log(2r))$. Thus $N_0$ is polynomial
in the dimensions. The estimates below hold for every candidate,
including invalid assignments of the integer slots. Use the bounded
loops and table indices of the search and totalize inversions at zero.

The alphabet for the first method consists of powers of two.
For the second method clear the denominators in the subset sum $y$
of padded entries. The test $y(y-1)(y+1)=0$ takes $O(1)$ rational
operations and its intermediate values have polynomial height by
the fixed degree. Use $2$ if the test succeeds and $y$ otherwise
(\code{Uniform.nudge}). Form successive powers by multiplication
by this corrected base. There are at most $\ell$ factors, so the
exponent is polynomial. In the third method the letters are coordinate
vectors in the integral power basis. The defining polynomial has
polynomial degree and coefficient bit length. Thus every subset sum
used as an interpolation node has polynomial coordinate height.
For rational inputs all three methods have distinct subset sums
on every tape and return valid formulas under the stated size
conditions (\code{Uniform.Rational.all_formulas}). The height
estimates below also apply to coincident nodes.

Here are details controlling the repeated operations in coefficient
generation. Any polynomial list of scalars of polynomial coordinate
height admits a common integer denominator of polynomial bit length,
by taking a product over entries and coordinates. In a sum of products
of length at most $s$, use its $s$th power as denominator, padding
with ones. If the exponent after clearing is $H$, a product has
exponent at most $s(H+L)$ for the multiplication overhead $L$ of
Lemma~\ref{lem:height-ring}. Summing $M$ such products adds at most
$\lceil\log_2\max(1,M)\rceil$ bits by the triangle inequality.
This estimate applies to partial sums too.

For Lagrange interpolation, form the inverses of node differences
first. Each has polynomial height by Lemma~\ref{lem:height-ring}.
At each nonskipped node $j$ the coefficient array for node $i$
is updated from the preceding array $c$ by
\[
       c'_a=(c_{a-1}-\theta_j c_a)(\theta_i-\theta_j)^{-1},
       \qquad c_{-1}=0 .
\]
After $s$ updates each entry is a sum of at most $2^s$ products
of at most $2s$ cleared factors, allowing signs and a constant
initial coefficient. The preceding bound applies for $s\le N_0$.
Any reciprocal of a completed leading coefficient is taken once
at this stage. Evaluation powers and tensor words multiply one
factor at a time. Composition of dense entries uses a sum of
products. Successive layer products of length $s$ have at most
$N_0^s$ paths per entry, again with $s\le N_0$. These estimates
hold for every intermediate layer and for each partial dot product.
All further nesting of the fixed tensor substitutions is of fixed
depth, since the parameters in \eqref{p:sched} are absolute constants.
A table of previously obtained polynomial-height values can therefore
be cleared anew at each such nesting level. The validation sum in
\eqref{p:id} has at most $N_0$ terms of degree three in completed
entries. No trial uses the preceding candidate's coefficients as
new interpolation nodes.

For the actual coefficient recurrence,
\code{FormulaBits.all_coefficients} gives a common denominator for
all intermediate rows, even at repeated nodes.
\code{FormulaBits.validation} bounds the prefix matrices in
\code{Design.compose} and the partial sums in the identity test
before the result of that test is known.

Finally, applying a validated map to data of polynomial height has
the same path bound, now with one input value at the end of each
path. The coordinatewise products multiply two such results. The
remaining maps are linear, and the tensor repetition count in
Theorem~\ref{p:thin} is fixed. Fixed-shape products use fixed
integer coefficients with logarithmically many levels of linear
maps on each side of one bilinear multiplication. This proves the
local polynomial bound for the work inside a product. Across calls
the exact output identity of a validated product permits the use of
the height bound for its mathematical result.

\paragraph{Scope of the formal calculation.}
In the namespace \code{WLMI.WeightBits},
\code{Common.of_budgets} and \code{Trace.common} prove the shared
denominator estimate. \code{AtDen.height} passes to reduced rational
coordinates. \code{Integral.atDen}, \code{Prices.trace} and
\code{Prices.height} prove the reduction of the integer and price
update rules to this estimate. \code{forest_rates}, \code{volume_height}
and \code{risk_height} give the auxiliary bounds. The last bound also
has a variant \code{risk_zero_height} for an empty palette.

There is a separate check directly on the setup and execution
semantics. Write $t_0,t_1$ for their respective charged costs and
$b$ for an exponent bounding $r,n$. In \code{SetupBits.history}
each primitive records the maximum magnitude in its input and
output, including the numerical parameters of handles. Additional
records cover loop and recursion counters. The length bound $t_0$
is unconditional (\code{SetupBits.history_length}). If the literal
parameters and one operand of each executed setup multiplication
are at most $2^m$, the magnitude in every record and every returned
parameter is at most $2^j$ for
\[
                       j=b+t_0(m+2).
\]
Indeed, sum and product increase the running exponent by at most
one and $m$, respectively. A child index increases it by at most
two. The induction uses the actual two child states and the state
passed from the first child to the second (\code{SetupBits.compiler}).

For the dimension compiler of Proposition~\ref{prop:gen} Lean
also proves this hypothesis with $m=S^a$ for a fixed $a$.
The generation invariant \code{Setup.Makes} includes a single
exponent valid over the entire input context. For a product in
\code{Ix.mul} either index has a supplied bit bound. In
\code{Ix.pow} the fixed base of the loop supplies it. The initial
dimension scan multiplies by two. Restricting a context, extending it
with a loop state, or passing the first child's result into the
second preserves the scale $S$. Thus one exponent for the body
of a loop works on every iteration. The translation into extension
arithmetic passes each original setup multiplication through with
its original operands. In the extra multiplication that adjusts an
alarm the pace factor is short. The proof of the relation \code{Setup.Translate.Preserves}
follows the corresponding states of the two programs, including
both children at every recursive call. Consequently
\code{Setup.prepared_polynomial} gives one compiler with the
correctness and cost guarantees and bounds each setup magnitude,
tape parameter and code parameter by
$2^{M(1+r+n)^e}$ for absolute $M,e$. This statement has no
operand hypothesis.

For the body choose $k\ge0$ and put $l=\max(k,j)$. At each natural multiplication
require one operand at most $2^l$. At each real multiplication
require one rational operand of exponent at most $l$, and at a
real inversion require this of its argument. The calculations
above identify these operands. In particular, the forest uses
the width or rate, and the coloring uses the individual probability
factor even when a running product has much larger height.
\code{Atoms.seen} and \code{Within.conditions} transfer the bounds on
the generated code to executed instruction parameters and loop
lengths. \code{step} handles the entire instruction set for the
nonfield sorts. \code{loaded_good} covers the input and every tape.

Let $b_w$ be the sum of the binary lengths of the absolute
numerators and denominators of the weights, counting a zero as one
bit. With these hypotheses, \code{Execution.compiler} gives a single
denominator for all real values and an exponent
\[
                       l+b_w+t_1(l+2)
\]
for the nonfield scalars in all recorded arguments and results
and the final value.
\code{Execution.Bound.scalars} passes to reduced rational coordinates
and integer magnitudes at arbitrary nesting depths in these values.
The theorem quantifies over compilers and tapes.
For the chosen compiler the proof follows the generated instructions
and bounds the operands of products and inversions in the executed
body. Section~\ref{sec:audit} explains how these bounds cover every
tape, including a trial stopped during coefficient generation.

\paragraph{Bounds from the observed arithmetic.}
There is a second way to state a sufficient condition that avoids
measuring any computed weight. Put $b_*=M(1+r+n)^e$ as above.
Let $u$ be the maximum of the parameters of the generated tree,
including loop bounds, and $t$ the total charged cost. Write $s$
for the number of recorded body instructions, including those
completed in interrupted attempts. Thus $u\le 2^{b_*}$ and $s\le t$.
In \code{WLMI.BodyHeight} the initial set of scalars consists
of the input weights, real zero and one, and the natural numbers
through $\max(1,u)$. From a set at level $i$, start a pass with
this set available and scan the recorded instructions in execution
order. Retain the output scalars of an instruction when its
nonfield scalar arguments are available and the following extra
tests hold. A real or natural multiplication needs one operand at
level $i$, and a real inversion needs its argument at level $i$.
The set at the end of the pass is level $i+1$. This permits an
entire sequence of additions, or successive multiplications by
previously available factors, within one pass.

Let $d$ be the least level supplying the required operands for
every such multiplication and inversion. Then $d\le s$. Indeed,
each pass covers at least one further instruction of the execution
prefix, since structural operations introduce only indices bounded
by $u$. With
\[
              R=b_w+3s+b_*+4,\qquad H=R^{d+1},
\]
\code{BodyHeight.level_common} gives exponent $H$ at level $d$.
For the induction, a pass starting at exponent $k\ge1$ with a
common denominator ends with exponent at most $k+s(k+2)\le kR$.
In particular, applying the previous execution bound once more gives
a common denominator and exponent $H+b_w+s(H+2)$ throughout the
observed nonfield arithmetic. Independently, every signed integer
has magnitude at most $2^t$, since only addition and subtraction can
increase its magnitude beyond one. Both conclusions hold on every
tape of the chosen compiler (\code{BodyHeight.prepared_body}).

A local certificate (\code{BodyHeight.Segment}) requires the
necessary operands to be available using only earlier instructions
in the segment. Arbitrary preceding and following events are
allowed. Such certificates compose by concatenation and persist
under truncation, so they apply through counted loops, nested alarms
and branches. For example, repeated doubling in \code{Flag.powerOfTwo}
and counting in \code{Ball.indexCost} supply first-level factors.
Division by the doubled scale needs only one additional level
(\code{BodyHeight.lower_scale}). For \code{Design.Power.powCode},
a base in the initial set suffices for the whole loop
(\code{BodyHeight.power_code}).

For the actual \code{Flag.fitter}, Lean proves a local certificate
at level six for every input and both budget cases
(\code{BodyHeight.fit}). The positive-budget proof tracks an
additive invariant of the entire length table through successive
trials. The sum of lengths is available at level one. In the
denominator of \code{Ball.radiusCode} the counts give a product
at level two and its reciprocal at level three. This puts the
radius at level four, its reciprocal at level five and the rate
at level six (\code{BodyHeight.rate}). In the sparse forest loop
the rate stays in the context. Each queue update changes the
width by adding or subtracting indicators, preserving a level-one
certificate. The two products in a growth decision can therefore
use the width and rate respectively. The accumulated volume
does not have to supply a factor certificate
(\code{BodyHeight.engines}). The same argument applies at zero
budget with the separately constructed rate $1/L$.

The certificate for the adaptive search \code{Flag.planCode}
preserves any common level $i\ge2$ of the individual fitters
at every recursion depth (\code{BodyHeight.search}). In particular
the concrete family \code{Tiers.Pool.ff} gives level six for the
whole plan at the recursion boundary
(\code{BodyHeight.opening_plan}). The continuing branch
\code{Flag.againCode} has level one
(\code{BodyHeight.continue_prices}). For \code{Flag.lastCodeD}
and \code{Flag.undoCode} a certificate for the supplied matrix
normalization routine at any level $i\ge1$ suffices at that same
level (\code{BodyHeight.final_prices}, \code{BodyHeight.undo_prices}).

For coloring, the probability factors are computed afresh from a
count, with at most one reciprocal and one product before accumulation.
The slot search and coloring loops pass along selected indices or
test outcomes. They never use the accumulated probability as the
base of a further power.

A constant upper bound on $d$ would yield a polynomial bound for
all nonfield values independently of the field computation
(\code{BodyHeight.levels_only}). The estimate $d\le s$ by itself
can give an exponential exponent. The alternative criterion
\code{BodyHeight.criterion} combines a bound on the levels with
the field estimates specified by \code{BodyHeight.FieldOperands}.
The proof for the whole program uses direct bounds for the
operations within each digit and for the values passed to the
next digit. It does not require a constant global level count.

\paragraph{Bounds across digits.}
In the dense solver the first dictionary follows a single pivot
history across all digits. The second retains only zero and unit
columns, even when the selected minor is singular. The proof of
this invariant (\code{Digits.UnitColumns.transform}) is given in
Section~\ref{sec:pivotbits}.

For the compact factored solver the proof counts the actual
instructions on each tape (\code{Digits.WarmTime.clock}).
For the wide solver one can bound the price change directly.
In a phase on $m$ pairs with buffer length $k$, at most $6m+1$
searches run. Each logs at most one token per turn. The search
limit is $(j+4)^2(3m+1)$ turns, where the chosen depth satisfies
$j\le 2^j\le 2k$ by the split in Section~\ref{s:prefix}.
Replaying a token pushes at most one
stack entry. Undoing one entry increases any given right price
by zero or one. Thus the total increase per right price is at most
$(6m+1)(2k+4)^2(3m+1)$, with left prices and costs unchanged
(\code{Digits.RealTime.Increases.menu}). These bounds hold even
for unsuccessful searches. In \code{WLMI.ThreadBits.Digits},
\code{stockFee_poly} bounds the input heights required of the
rectangular products over all descendant sizes. Given a polynomial
bound for the arithmetic inside those products, \code{totalFee_poly}
gives a polynomial bound for all three solvers.
\subsection{Pivots, delayed updates and ordered elimination}\label{sec:pivotbits}

Use the table heights and multiplication loss $L$ of
Section~\ref{sec:heights}, and write $H_r(b)=r(b+L+r)$.
A family of scalars has joint height at most $b$ if one nonzero
$d\in S_b$ sends every scalar into $S_b$ by multiplication.
We can pass to a common denominator at polynomial cost in height for
any polynomial number of entries. Indeed each numerator is multiplied
by all the other denominators, adding at most the sum of their heights
and one loss $L$ per factor. These common denominators are witnesses in
the analysis. No such product has to be computed by the algorithm.

\paragraph{Affine computations and products.}
Consider any execution of at most $P$ assignments, each a sum of at
most $s$ previous entries multiplied by coefficients of polynomial
height. Include a permanent entry $1$ to allow constants. The choices
can be adaptive. If the old history has height $b$ and the current
coefficients have joint height $a$, the extended history has height
at most $b+a+L+s$. Multiply the two denominators, scale the old entries
by the coefficient denominator and sum the scaled products. The same
bound holds for any partial sum. This proves polynomial growth in
$\ell_{\rm in}$ whenever the initial height, $P$, $s$, $a$ and $L$ are
polynomial. A matrix product of inner dimension $s$ with input table
heights $a,b$ obeys the same bound by this argument.

More generally, a circuit of depth $t$ with addition, negation and
multiplication by a coefficient in one pool of joint height $a$
takes a table of height $b$ to height at most $b+t(a+L+1)$.
At each level use one further copy of the pool denominator, including
on wires simply passed through that level.
Section~\ref{sec:weightbits} gives the required coefficient bounds
for both product implementations. Apply the circuit estimate to each
operand separately, multiply the results once and apply it again to
the output maps. This also covers partial evaluations in the tiled
and transposed circuits. For each completed validated product the
ordinary dot product estimate bounds the mathematical output. See
\code{PivotBits.Joint.advance}, \code{PivotBits.bilinear} and
\code{PivotBits.product_entry}.

\paragraph{Applying the two fast products.}
In the fixed formula let $a,b,c$ count the row, column and inner
blocks, and let $D$ be the number of child products. The literal
builder and each partial lookup are bounded by the sum of the absolute
integer coefficients plus one. Each encoding uses one scalar
multiplication and two nested sums, so over $h$ levels a depth of
$(h+1)(1+a+b+c)$ suffices, including partial sums.
At any decoder, replace each completed child by its exact dot
product on the encoded operands, of length at most the padded inner
dimension $k'$. The remaining depth after the bilinear multiplication
is then at most $k'+1+D$. This applies at every level of the actual
recursion. A partial inner sum is covered by taking a singleton
outer index. In \code{WLMI.ProductBits}, see
\code{Fixed.lookup}, \code{Fixed.decode_suffix} and
\code{Fixed.family} for the literal pool, decoder accumulators
with compiled child calls and the joint bound on the padded recursion.

For a thin product let $N$ be the side of the coefficient arrays.
Each filtered row contains at most $N$ terms, so one layer costs at
most $N+1$ levels, including every prefix of the accumulator.
A book of $R$ layers acting on $d$ digits thus costs at most
$dR(N+1)$ levels. Dense maps take $R=1$. Reversal and transposition
preserve the estimate. The contraction on one orientation uses a
row of ones of length at most the allocated vector length. The
other orientation copies the pointwise products directly to the
next map. These sizes are polynomial. The estimates include both
an interrupted row and the default vector returned on overflow.
See \code{signal_height}, \code{during_height},
\code{generated_left} and \code{generated_right} in the same
namespace. These bounds require only a height bound for the recipe.
At the selected sizes, \code{valid_prepared} and \code{validated}
show that the formula test alone implies exactness of both products,
even with repeated alphabet letters. In particular
\code{panel_flush} gives the exact save needed below.

\begin{lemma}[One bound for a pivot history]\label{lem:pivotbudget}
Start from any $r$-row table $D$ of height $b$. In any order allow
Gauss--Jordan pivots and residual steps
\[
  D_{uf}\gets D_{uf}-D_{ue}D_{if}/D_{ie}\qquad\text{for all }u,f,
\]
where division by zero means zero in both operations. Every resulting
table has height at most $H_r(b)$.
\end{lemma}
\begin{proof}
Adjoin the identity to the original table. Keep a basis whose columns
in the current coordinates are the identity, initially the adjoined
columns. At a nonzero pivot replace the basis column in slot $i$ by
column $e$. The row operation makes this column the $i$th unit vector
and preserves the other unit columns. For a nonzero residual step
perform the same operation and hide row $i$ permanently. A hidden row
is read as zero and cannot supply a nonzero pivot. On every unhidden
row the update agrees with the full pivot. A zero residual step changes
nothing. A Gauss--Jordan pivot at a zero entry hides just the pivot
row under the stated convention. The visible entries throughout are therefore entries of a
basis chart of one fixed augmented table or zeros. Clearing the original
denominator gives integral minors of height at most $H_r(b)$ by
determinant expansion, since $r!\le 2^{r^2}$. Cramer's rule gives one
denominator for each chart. Single divisions, products and differences
inside each pivot have polynomial height by Lemma~\ref{lem:height-ring}.
The corresponding formal statements are \code{PivotBits.Trace.frame}
and \code{PivotBits.Trace.bound}. The conversion to reduced rational
sizes uses \code{PivotBits.Joint.reduced} over $\mathbb Q$ and
\code{PivotBits.Joint.coefficients} in a power basis.
\end{proof}

\paragraph{Quadrant elimination.}
In Lemma~\ref{p:elim}, zero padding costs no height. Let $A$ be a
local input of side $s$ selected by rows $I$ and columns $J$ of an
ambient matrix $Z$. The effect of any partial inverse $B$ built by
the quadrant routine, including the result after each quadrant, is
\[
             Z\longmapsto Z-Z_{:J}B Z_{I:}.
\]
This is a sequence of scalar residual steps on $Z$. At side one this
is the definition. The new local input is $A-ABA$. If the next
quadrant contributes $E$, embedded in the transposed position with
zeros elsewhere, the combined update has coefficient
\[
                 B+(1-BA)E(1-AB)
\]
by multiplying out the two ambient updates. Here and below $1$ in
a matrix formula denotes an identity of the appropriate size.
Restriction to the child indices selects exactly the corresponding
rows and columns of the updated ambient matrix. This proves the
assertion by induction, including partial work in deeper calls.

Consequently each fresh local input anywhere in the recursion is a
restriction of a single residual history on the original padded matrix.
If its side at the root is $r$ and its initial height is $b$, every
local input has height at most $H_r(b)$. To bound a local $B$, apply
the ambient assertion once more with
\[
                       Z=\begin{pmatrix}A&1\\1&0\end{pmatrix}.
\]
The lower right block becomes $-B$. Thus $H_{2s}(H_r(b))$ suffices
uniformly, including singular inputs. In particular one does not
iterate a determinant bound along the recursion depth. Between these
bounded tables the residual and append formulas use a fixed number
of matrix operations, covered above. This proves the internal bound
even when computation stops during a product. See
\code{PivotBits.Sequential.four}, \code{PivotBits.Local.update},
\code{PivotBits.Local.part} and \code{PivotBits.Sequential.bound}.
For the actual padded rectangular elimination with both dimensions
at most $r>0$, the output has height at most $H_{4r}(b)$, since
the padded side is at most $2r$
(\code{PivotBits.power_sweeps}, \code{PivotBits.eliminate_bound}).

\paragraph{Initialization and guards.}
Each digit of the factored search starts from the same factors,
of polynomial height by Section~\ref{sec:heights}. The two ordered
selections, normalizations
and substitutions in Section~\ref{s:digit} use a fixed number of
elimination and product stages. In particular $G^{-1}Y$, $XG$,
the normalized dual and the factors of the normalized primal have
polynomial height. The selection in \code{Copanel.prepare_ok}
supplies the required basis by construction for every input pack.
It needs no separate rank test. Apply Lemma~\ref{lem:pivotbudget}
within each digit, including across all phase boundaries.

In the dense search the left dictionary passes from one digit to the
next. Concatenate its pivot histories across \emph{all} digits and
apply Lemma~\ref{lem:pivotbudget} once to the original left table.
If a refinement returns its input on exhaustion, the retained history
is unchanged. The discarded prefix satisfies the same bound.

Every right column in the dense search is zero or a unit vector,
initially by the partition representation. A nonzero pivot then
changes nothing and a zero pivot clears one row. The normalization
between digits preserves this property even on a singular table.
Indeed the ordered selection meets every nonzero row, by testing
the corresponding coordinate functional. Let $M$ be the selected
square matrix and $B$ its partial inverse from Lemma~\ref{p:elim}.
For every unit column $e_i$ present in the table, $M$ contains $e_i$,
so $MB e_i=e_i$ by $MBM=M$. Hence some $k$ has $M_{ik}\ne0$ and
$B_{ki}\ne0$. Column $k$ of $M$ is $e_i$, and the nonzero row $k$
of $B$ makes column $k$ of $BM$ a unit vector. Thus $B e_i=e_k$.
The work inside each normalization starts with entries in $\{0,1\}$
and is covered by the elimination and product estimates above.
See \code{UnitColumns.method} and \code{Normal.shared} in
\code{WLMI.ThreadBits.Digits}. Neither dictionary bound requires
correct matching, prices or support decisions.

For dense and two-level delayed tables no extra pivot guard is
needed. A pivot at zero is covered by Lemma~\ref{lem:pivotbudget}.
The delayed update uses the full probes in~\eqref{s:delay} and
maintains fresh slots by its own resets, for every sequence of indices.
In the growing representation~\eqref{s:journal}, test the pivot
using the entire buffer, independently of the interval used by the
search. Skip the update if the entry vanishes or if its label occurs
in the image of $\sigma$. A scan of the $m$ positions suffices.
With $s$ coordinates allocated and $u$ records pending, also require
$s+2u+2\le d$ before insertion. A rejected pivot leaves both
the header and journal unchanged for the next step of the unwind.
At a phase end save only if $s+2k\le d$. Otherwise discard the
pending records and keep the current header together with the
previous base and allocation. The checks pass on the histories used
in the probability estimate. Indeed successful pivots have nonzero entries, active
labels are absent from $\sigma$ and both capacity tests follow from
the allocation in Section~\ref{s:wide}. A skip or discard can only
affect other histories, on which the final certificate is still
checked. The full probe and scan cost $O(k(d+k)+m)$, within the
pivot charge in Section~\ref{s:wide}. No check inspects the binary
representation of a field element.

\paragraph{The pending factors near full rank.}
In~\eqref{s:delay} the two logical correction matrices $P,Q$ need
separate bounds, since a bound on $PV$ alone would not control $P$.
Use a superscript $+$ for a new record in slot $t$. Put
$u=hC_{:e}+b\mathbf e_i$, $v=C_{i:}$, with $h=-1/\gamma$,
$b=1/\gamma$ as in Section~\ref{s:near} for $\gamma\ne 0$.
At $\gamma=0$ the executed formulas take $h=0$ and $b=-1$,
so the pivot row becomes zero. Both vectors have polynomial height
by the pivot lemma. Installing the outer record leaves the old $P,Q$
unchanged because the slot was empty. Since $U\alpha=u$ and
$\beta V=v$, the logical updates are exactly
\[
  P^+=P+u(P_{i:}+\mathbf e_t^{\mathsf T}),\qquad
  Q^+=Q+(hQ_{:e}+\mathbf e_t)v .
\]
These are affine in the previous corrections, with coefficients bounded
independently of their heights. A checkpoint copies the logical
corrections, and a full materialization resets them to zero. Hence the
affine estimate bounds every logical entry, every checkpoint and every
stored $\alpha,\beta$. The outer records are formed from the last
materialized chart and the pivot reciprocal. The actual probes and
saves, including partial evaluations of $L_0W_0$, now use bounded
products of bounded tables. The same argument covers repeated use of
one physical row. It is immaterial that a full array of logical entries
is only used in the proof. The number of such entries per instruction
is polynomial in the dimensions. Explicitly, from initial table
height $b_0$ with $m$ rows put $a_0=H_m(b_0)$. The chart entries
and a pivot reciprocal together have height at most $2a_0+L$.
Each of the displayed updates has depth at most five in the
affine circuit estimate, counting the formation of the coefficients
from this pool. The joint height of the stored entries and logical
corrections after $j$ pivots is at most
$b_0+5j(2a_0+2L+1)$
(\code{PivotBits.Near.logical}, \code{PivotBits.Near.run}).
The on-demand rows and columns use at most two further layers
to form $U,V$, then the indicated dot products. Their partial
sums and reduced rational bounds are covered by
\code{PivotBits.Near.probe} and \code{PivotBits.Near.rational}.

This applies equally to the pair of delayed dictionaries used
for a general representation and to the one dictionary used with
the partition matrix. Each stack entry selects a row and a column
of each stored dictionary. No validity condition is needed on the
sequence of choices. At the level of the actual stack programs,
\code{PivotBits.Near.paired} and \code{PivotBits.Near.single}
give such a history of length at most the elapsed time.
The phase programs preserve the same statement, even if the loop
exhausts its iteration allowance and returns its input. See
\code{PivotBits.Near.sparse_phase} and
\code{PivotBits.Near.spine_phase}. Histories concatenate across
calls, with height bounded by \code{PivotBits.Near.Advance.height}.

\paragraph{The growing representation.}
In~\eqref{s:journal} each installed record has the exact meanings
\[
       U_{ut}=([u=i]-C_{ue})/\gamma,\qquad V_{gt}=C_{ig}
\]
in the dictionary immediately before that pivot. Indeed, take the
two inner products in Section~\ref{s:wide}, using the zero coordinates
in all older records at the fresh slot. The guard on $\sigma$ removes
the only possible extra unit term in the pivot column. The second
inner product includes the old unit term in the pivot row. This
argument uses the full dictionary and is independent of the success
of the preceding search. The contribution $U_{:t}V_{:t}^{\mathsf T}$
is therefore the actual pivot correction. At a save, each removed
unit term is restored just once, using the first occurrence of the
row in the saved records. The updated factors consist only of previous
coordinates, zeros, ones and entries of $U,V$ already bounded by
Lemma~\ref{lem:pivotbudget}. In particular saves never repeatedly
multiply the height of a factor.

To check the stored records themselves, fix one coordinate of each
$P_t,Q_t$. Within a buffer the two recurrences in Section~\ref{s:wide}
are affine in earlier records, with coefficients from the saved
factors, the exact $U,V$ above and the pivot reciprocal. Thus the
affine estimate applies. In particular the inner products generating
the next record and the tiled products~\eqref{s:transform} have
polynomial height, even for an interval giving an incorrect support
answer. This also bounds the full probe used in the pivot test.

During an epoch the readers use a fixed base and buffer. Each
interval has width at most $2k$, including for the capped choice in
Section~\ref{s:prefix}. A direct query forms dot products of length
$d+k$ and combines at most $2k$ terms with the original row.
For a batch the two products per tile and the sum across tiles
obey the product and affine bounds, including partial evaluations.
With a distinct alphabet they give exactly these same query vectors
by \code{Bands.group_ok}, for every list of requested rows.
The readers can queue, copy or discard a vector. They use it for
support tests and never feed it back as a factor of a subsequent
batch. The same height bound thus holds by induction over the
requests, including unused parts of a batch and interrupted searches.

For the masked trees in both search regimes take the union of the
coordinate pools over all insertions and initializations in the run.
Its joint height $a$ is polynomial by the common denominator argument.
A leaf is always zero or one of these coordinates, since planting a
row installs its masked values and erasing a column only writes zeros.
Write $b_{\rm tree}$ for the number of leaves, which is $2m$ in
the two-color tree. A node and a prefix sum therefore have the bound
for a sum of at most $b_{\rm tree}$ such terms. For a query of
length $d$ and joint coefficient
height $b$, the digest and each partial accumulator have joint height
at most $a+(b_{\rm tree}+1+d)(b+L+1)$ by the circuit estimate. In
\code{WLMI.PivotBits.Trees} see \code{union}, \code{load},
\code{Leaves.plant}, \code{Leaves.erase} and \code{partial_height}.

For an explicit estimate, suppose $X,Y$ initially have joint height
$b_0$ and put $a_0=H_m(2b_0+L+d+1)$,
$c_0=2a_0+L$, $\rho=3(c_0+L+1)$.
Over at most $j$ insertions and saves the joint height of $X,Y,U,V$
is bounded by $b_0+j\rho$. Each insertion uses a depth-three circuit
over the current dictionary and reciprocal pool, and a save takes
at most one layer of additions with no fresh coefficient. The record
arrays then have joint height at most
\[
      j(k+3)(b_0+j\rho+c_0+2L+1)
\]
by their affine update of depth at most $k+3$.
In Lean, \code{PivotBits.Wide.run} proves these estimates, and
\code{PivotBits.Wide.Accepted.height} applies them to accepted
commands, counting a full insertion with its immediate save as two
steps. The flush must agree with a save using the two mathematical
products. This follows from the validity predicate for the maps
returned on a distinct alphabet. The joint
bound for all these values gives reduced numerator and denominator
bounds in \code{PivotBits.Wide.rational}.
The auxiliary programs in \code{WLMI.PivotBits.Guard} and
\code{WLMI.PivotBits.GuardCode} implement an alternative immediate
failure convention. In the main program \code{Panel.permittedCode}
costs at most $1000(m+1)+1180(k+1)(d+k+1)$ instructions.
The guarded \code{Panel.checkedCode} fits the original per-pivot
charge including this check. The successful-path theorems
\code{Panel.unwind_ok} and \code{Epoch.phase_ok} include the
checks in \code{Panel.undo} and \code{Epoch.closeCode}.

For arbitrary search outcomes retain two histories from the initial
base of the digit, one for the current journal and one for the last
saved base. Both consist of insertions and saves. Charge at most
$s+2u$ steps to the first and at most $s$ to the second. Initially
both are empty. An accepted insertion adds one step and its optional
save adds one more, while $s+2u$ increases by two. At the end of a
phase $u<k$, so a successful save has a new allowance
$s+2k\ge s+2u+1$. A discarded buffer returns to the saved history.
Both lengths are bounded by $d$, independently of all search
decisions. Use $j=d$ above. In \code{WLMI.PivotBits.Wide},
\code{Safe.height}, \code{undo_safe}, \code{phase_safe} and
\code{menu_safe} cover the journal, the actual unwind, the loop,
and the adaptively selected engine. With an alphabet of distinct
letters, \code{rounds_all} and \code{heights} give uniform
bounds across any number of price adjustments for every support
tape. For the retained journal alone, exact flushes suffice for
a single engine. For the internal computations we also use the
bounds on the products in every tile. In \code{WLMI.ThreadBits},
\code{EpochChecks.pipe} propagates the query bounds through the
readers and \code{EpochChecks.MenuReady.run} covers the selected
engine with a distinct alphabet and the stated product bounds.

\paragraph{Fallback, verification and very wide inputs.}
Start both dictionaries of Section~\ref{sec:fallback} at height $b$.
In the inner walk a predecessor lookup either ends the walk with
unchanged tables or performs one pivot on each table, possibly
ending the walk immediately afterwards. Thus each walk prefix
extends the two histories of Lemma~\ref{lem:pivotbudget}. A timeout
discards the partial result. A new outer iteration takes the returned
pair, and a best-so-far record either keeps its tables or copies the
new pair. Induction over both loops bounds all of these states by
$B=H_r(b)$, independently of predecessor choices, weights and labels.
The reciprocal of a pivot has height $B$ by exchanging numerator
and denominator, with zero handled separately. The pool consisting
of the table and this reciprocal has joint height $2B+L$. At depth
three it gives every quotient, product and subtraction of that
pivot joint height at most $B+3(2B+2L+1)$. See \code{Visited},
\code{terms} and \code{deterministic_all} in
\code{WLMI.PivotBits.Solver}.

In the restriction of Section~\ref{sec:aspect}, repetitions, dummy
columns and identities do not increase $b$. Each of the two stored
pairs is expanded by selecting $r$ columns of each dictionary
and multiplying by the corresponding original table. Its height
is at most $B+b+L+r$. The four subsequent scans test field entries
against zero and compute with prices. This proves the same bound
even when the list misses an optimum
(\code{Solver.certify}).

For an arbitrary proposed pair of label arrays, the original-field
verifier forms each square basis candidate by selecting columns
and using unit columns for missing labels. Its height is at most
$b$ even with repeated labels. Quadrant elimination, including
padding, bounds its computed partial inverse by $H_{4r}(b)$
even if singular. Multiplying by the original table gives height
at most $H_{4r}(b)+b+L+r$. The remaining field operations test
entries against zero or subtract a unit-column entry and test the
difference against zero. The subtraction costs at most one further
bit at the same denominator (\code{Solver.tests}). Thus the
height estimate also holds on rejection. See \code{Solver.audit},
\code{Solver.review} and \code{Solver.verdict} for the typed
commands, including decoding and the two padded objectives.
For $K=\mathbb Q$ take $b$ to be the input matrices' total
numerator and denominator bit count and $L=0$. The bounds just
obtained for a pivot expression, an expanded entry and a verification
difference are all at most $20(1+r+b)^2$ by expansion. This bounds
the reduced numerator and denominator exponents directly in
\code{Solver.pivot_bits}, \code{Solver.scan_bits} and
\code{Solver.test_bits}. Intermediate arithmetic within the fast
products and quadrant elimination uses the separate polynomial
estimates above. Price computations are covered by
Section~\ref{sec:weightbits}.

Each masked aggregate~\eqref{eq:aggregate} has polynomial height by
the product estimate. For one pass over a block let $V$ contain
all its aggregate vectors, including any never read. The streaming
state $P$ is precisely the right block in $[PV\mid P]$, initially
$[V\mid 1]$. For an accepted column $v$, the operation
$P\gets P-(Pv)P_{i,*}/(Pv)_i$ is a residual step on this entire
table. A skipped column changes nothing. Apply
Lemma~\ref{lem:pivotbudget} with $r^2$ rows for every choice of the
masks (\code{PivotBits.Stream.bound}, \code{PivotBits.masked}).

\paragraph{Tall inputs.}
Let $A$ consist of the raw rows processed to date. The square
summary $P=GX$ has the same kernel as $A$, is upper triangular and
has column $i$ equal to the $i$th unit vector whenever its row $i$ is
nonzero. In particular $P^2=P$. These data determine $P$ uniquely.
Indeed, for two such summaries $P,Q$ the kernel equality gives
$PQ=P$ and $QP=Q$. Comparing diagonals by triangularity gives the
same diagonal in both, hence the same nonzero rows. The unit columns
then give $PQ=Q$, proving equality. An ordered elimination on the
raw prefix followed by multiplication by that prefix gives another
such summary. It therefore agrees with $P$. Padding to the next
square power-of-two side and trimming the partial inverse gives
polynomial height by the quadrant argument and one product
(\code{PivotBits.tall_single}, \code{PivotBits.tall_prefix}). This bound is independent of the number
of previously compressed blocks. Each actual stack and elimination
thus starts with bounded entries. No additional work on raw prefixes
is part of the program.
\subsection{Combining the bounds}\label{sec:bitfinish}

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
We first justify the operation bound for the chosen implementation.
The dense lift shares the transformed chart between the identity
check and the update. In factored form the checks scan the original
and transformed panels, the two thin factors, a diagonal and an
exceptional panel as in Section~\ref{sec:heights}. The scans cost
$O(m^2)$ in dense form and $O(ma)$ in factored form. A successful
factored check can be followed by recomputation of the local
transformation, including its products and elimination.
The resulting local work before sorting is at most three times
the original allowance in factored form. The dense allowance
is unchanged. In either case the child is charged once and the
tape allowance is unchanged (\code{Height.Local.wideCall_ok},
\code{Height.Local.denseCall_ok}).

The wide pivot check uses a full probe and an $O(m)$ scan per
pivot, already allowed by the search-state bound.
Capacity tests read counters, and the selection of a validated
formula uses the existing validation loops. None of these checks
requires enumerating maximal minors.

On a failed recursive check return the saved parent and zero price
arrays. A failed wide pivot or save follows the rules in
Section~\ref{sec:pivotbits}. A singular specialization in a routine
with a totalized inverse is handled by its zero case.
The checks occur at the indicated transitions, outside the loops
constructing individual entries. Each scan is a Boolean reduction.
The program uses the cases, arrays and bounded loops of
Section~\ref{sec:cost} and a fixed number of copies of the local
generators. The closure rules of
Proposition~\ref{prop:gen} apply with possibly increased constants
and logarithmic exponent. The same holds for the construction of
the companion matrix, which still uses the same $3q^2$ random bits.

On each successful history counted in Sections~\ref{sec:search}
and~\ref{sec:field}, all required pivots, basis changes and
filtrations are valid. The buffer bounds and the absence condition
on active columns hold by the search invariants. The intended
formula passes the validation. In particular these histories pass
the added checks. The temporary calculation at an arbitrary hint
has no extra basis precondition. Take the body budget $T_0$ large
enough for the resulting successful-history bound, still of the
form in Lemma~\ref{f:budget}, and use the corresponding cap $F$
for each method. When simulating a candidate with the third method
apply Lemma~\ref{f:clocks} to the checked candidate. This construction
only needs an upper bound on the work on the successful histories.
On every other tape the cap itself bounds the work. A verified
answer from an earlier method is always sufficient. Thus the
conditional success bound for each objective, the shared-mask
estimate and the cutoff calculation remain valid. In the very
wide branch the same argument applies to the restricted instance.
This proves~\eqref{eq:time} after increasing the absolute constants
and exponent if necessary. The verifier and fallback give correctness
on every tape.

Now let both matrices and all weights be rational. The initial
tables, every alphabet and the auxiliary field of each attempted
method satisfy Lemma~\ref{lem:height-ring} and the input estimates
in Proposition~\ref{prop:recheight}. Across arbitrary recursive
depth the projective estimates of Lemma~\ref{lem:minorheight}
are additive. In the factored search each digit starts with its
supplied factors. In the dense search a single application of
Lemma~\ref{lem:pivotbudget} bounds the left dictionary across all
digits, and the right columns remain zero or unit vectors.
The delayed representations, ordered eliminations and the
rectangular reductions have the local bounds of
Section~\ref{sec:pivotbits}. A new trial starts from the original
or restricted input. A new recursive chart is formed from a saved
parent and labels. These bounds avoid iterating determinant
estimates over the length of the computation.
The local bounds also cover a singular intermediate query, the
tests themselves and interrupted computations. The weight,
coefficient and counter estimates of Section~\ref{sec:weightbits}
do not depend on successful random choices. This proves one
polynomial bound on the bit lengths throughout the computation.

Finally, a rational addition, product, inversion or comparison on
numbers of at most $b$ bits can be performed with integers of
$O(b+1)$ bits before reduction. Euclid's algorithm and exact
integer division take polynomial time in this bound. The input
and the charged steps create at most polynomially many stored
cells and records. Store generated syntax by handles to previously
constructed nodes. Each path has length at most the number of
constructors used in setup. Sequential composition can descend
such a path without a tick, but each completed subtree consumes
at least one tick. A stack of continuations thus incurs polynomial
overhead. Store a suspended loop by its counter and body handle,
without enumerating its future iterations. On a multitape Turing
machine even a linear scan for each addressed cell costs polynomial
time. The time limits count simulated arithmetic steps. The number of fair bits is bounded by the charged
cost of loading the tape. This gives a worst-case polynomial bit
bound on every tape and proves the theorem.
\end{proof}
\section{Formal verification and scope}\label{sec:audit}

The companion development uses Lean~4 \cite{Lean} and mathlib
\cite{Mathlib}. The joint statement \code{WLMI.uniform_rational}
in \code{WLMI.lean} has the quantifier order
\[
 \exists C,d,D,M,e,p\qquad
 \begin{cases}
   \forall\, r,n,\K,A,B,w & \mathcal A(p,A,B,w),\\
   \forall\, r,n,A,B,w\text{ over }\mathbb Q,\ \forall\,\xi
     & \mathcal H(p,A,B,w,\xi,M s^e).
 \end{cases}
\]
Here $p$ is a single dimension compiler. In the first clause, $A,B$
are over $\K$ and $w$ is real. The assertion $\mathcal A$ gives the
three optimal answers on every tape, the worst-case bound with
constant $D$ and the expected bound with constants $C,d$ in
\eqref{eq:time}. Its projection is \code{WLMI.uniform}.
In the second clause $s$ is the explicit input length
\code{History.inputBits}. The predicate $\mathcal H$ bounds the
binary lengths for the same run that yields the answers and the
arithmetic cost. Neither the compiler nor its operation bound takes
$s$ as an argument.

\paragraph{Which values does the bound cover?}
The definition \code{History.BinaryRun} includes the numeric parameters
of the dimension compiler, the random source and the generated code.
It bounds the arguments and results of every completed primitive in
the body and the final value. The bound descends through pairs, arrays,
stacks, options and sums. For each rational $a/b$ in lowest terms,
$b>0$, it includes the binary lengths of $|a|$ and $b$ and one sign
bit. Each real value in the trace has such a rational representation.
Natural and signed integer values have the corresponding digit bounds.
Theorem \code{History.BinaryRun.at_event} states the digit bounds
directly. The file \code{Audit.lean} checks the expanded statements, including
the optimality predicates, the denominator of the finite expectation
and the binary lengths on both sides of every instruction.

The observer \code{History.observe} records each primitive at its
last paid tick. It retains all records made before a time limit
interrupts the computation. Erasing these observations gives the
original interruptible execution (\code{History.erase_observe}).
Thus the tape quantifier includes discarded trials. Let $t$ be the
charged time. Including setup, at most $t$ records are made.

The more detailed theorem \code{WLMI.uniform_trace} also gives a
local estimate. Let $k$ bound the exponents of setup literals, a
smaller operand at each multiplication and the argument of each
inversion, as measured by \code{History.localBits}. Put
\[
             j=s+k+t(k+2),\qquad h=j+s+t(j+2).
\]
The exponents of the recorded values are at most $h$.
Counting the setup peaks and one scalar chosen from each body
record costs at most $t(2h+3)$ bits. The choice may be the widest
scalar at each event (\code{History.BinaryRun.widest}). Composite
values are shared, so using an array handle does not entail copying
all its entries.
A polynomial bound on the local operands suffices for a polynomial
peak bound (\code{History.PolynomialBits}). The result
\code{History.PolynomialBits.total} also bounds the scalar sum.
The joint theorem gives a polynomial in $s$ alone for both bounds.

\paragraph{The retained matrices.}
The proof distinguishes the values retained in a chart from temporary
values used to build or test it. Give $0,1$ cost zero and each entry
of $A,B$ cost one. Negation preserves cost, addition takes one plus
the larger cost, and multiplication adds costs. Allow padding to a
larger bound. If $D$ clears the two input matrices with denominator
and numerators of exponent at most $a$, then $D^m$ clears an
expression of cost $m$ with exponent at most $(a+1)m$. This follows
by induction (\code{FieldHeight.Expression.cleared}).
A quotient of two such expressions with nonzero denominator thus
has exponent at most $2(a+1)m$. Theorems \code{FieldHeight.first_path},
\code{second_path} and \code{third_path} establish these representations
for the retained matrices along the recursive transitions of
Section~\ref{sec:heights}, including the rational coordinates of
the third method.

For example, consider a call with $1\le r\le n\le r^6$ and the
parameters of Section~\ref{sec:field}. Put $m=(578+4\beta)s$.
Then $r,m_0,a,\ell,q\le m$, since $q\le2\ell$ and
$\lambda(r)\le 2r$. Substitution in the three expression bounds
gives costs at most $49m^3,81m^5,695m^5$, respectively. For the
third bound the polynomial before rounding up is
$84m^5+247m^4+254m^3+99m^2+11m$. The common exponent for the
reduced coordinates of all retained dictionaries in this call is
therefore at most
\[
                  1390(578+4\beta)^5s^6 .
\]
Here $s$ uses the size convention of \code{History.inputBits}.
The results are \code{FieldHeight.retained_first},
\code{retained_second} and \code{retained_third}. This degree-six
estimate concerns the retained entries. The temporary operations
on those entries can require higher-degree bounds.

Theorems \code{FieldHeight.invoke_radix}, \code{invoke_mix}
and \code{invoke_roll} apply the retained-state estimate to the
actual padded inputs for both objectives and every mask.
Theorem \code{Invoked.both} includes the second call with the
answer of the first call, and the saved outer frames of both calls.
For a degree-$q$ ticket, \code{GateBits.actual} relates an operation
on the extension field to the recorded rational operations of its
coordinate implementation. The simulation of a time limit is included
in \code{GateBits.roll_ready}.

\paragraph{The executed instructions.}
Theorem \code{Setup.prepared_sourced} fixes the solver resources
and identifies the exact branches and rectangular products emitted
by the compiler. The bounds \code{PivotBits.TraceCheck.deterministic_trace}
and \code{WideBits.wide} cover the deterministic and very wide
programs. For $0<n<r$, \code{Setup.tall_bound} covers row reduction
and \code{TallBits.square_bound} bounds the size passed to the
square solver by $24s^3$. The proof of \code{Setup.CandidateBound.trials}
handles verification on arbitrary proposals, including repeated labels.
It suffices to bound the candidate computations up to their individual
time limits. Three steps provide these bounds.

First, \code{NumberHeight.Tame.executed} transfers a certificate on
the expressions in the formula search to their compiled instructions.
A loop carries a bound on its state together with the increment
allowed per iteration. In particular the estimate for a product
uses a factor independent of the accumulating product. The proof
covers every slot assignment, including a failed search. Theorems
\code{Indexing.search} and \code{Indexing.products} bound the search
and both orientations of the resulting matrix product.
Theorem \code{Indexing.supply} applies these estimates to the
catalog used by the compiler, with a single polynomial for all
admissible dimensions.

Second, the digit routines use the same estimates in both the
direct and coordinate implementations. The fitter
(\code{Fitting.fitters}), dictionary updates
(\code{SparseChecks.Sound.phase} and \code{SpineChecks.Sound.phase})
and searches on the current representation are charged before any
assumption about the final verifier. The proof tracks the real
operands of the product generator (\code{Weave.CommonProduct.trace})
as well as the field and index calculations. The result
\code{EpochChecks.MenuReady.run} covers the actual selection
and execution of products. Theorem \code{Digits.compose} combines
the charges for the three solvers, including these calls.

Third, the estimates propagate through the three dense levels
(\code{DenseTerms.paired}), the switch to dense representations
(\code{NearTerms.run}) and up to one hundred levels of rank reduction
(\code{LongTerms.solve}). Each child is charged to the original
matrices, so changes of chart do not multiply the degree at every
recursive call. Theorem \code{Sourced.closed} supplies the local
estimates simultaneously. Theorem \code{ClosedChecks.polynomial}
then gives the polynomial bound for the full rational trace. No
hypothesis about the operands, success of a trial or outcome of a
random draw occurs in \code{WLMI.uniform_rational}.

\paragraph{Reproducibility.}
The companion repository is
\href{\ArtifactURL}{\texttt{github.com/tomabou/WMI\_strong\_nr32}}.
The distribution pins Lean 4.34.1 and the package revisions.
The version 2 proof can be identified independently of the branch
name by the SHA-256 digest of its source inventory \code{SHA256SUMS}.
\begin{center}
\code{97304a068cd1d7e339f29020d94deb808e37c5a815828e1fc5e30dc4d9c9e4ba}
\end{center}
From the project root, \texttt{bash replay.sh -{}-check} checks
the source inventory and local import closure offline. Run
\texttt{bash replay.sh -{}-release} to build the theorem, audit the
declarations, test boundary cases and request a fresh kernel replay.
The replay record for the joint statement is
\code{docs/verification-v2.txt}. The older \code{verification.txt}
documents the first version. The axiom dependencies of the joint theorem are
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
Classical choice fixes finite witnesses outside the generated
instructions. The integral tensor results used by Lemma~\ref{p:fixed}
are included with attribution and license.

The Lean result concerns the arithmetic language and binary lengths
of the numbers it uses. The polynomial-time simulation on a
multitape Turing machine at the end of Section~\ref{sec:bits}
is a mathematical argument. The large fixed parameters and
asymptotic tensor constructions leave open the problem of obtaining
practical constants. A further question is whether one can remove
randomness while keeping the same bound over arbitrary fields with
signed real weights.

\paragraph{Use of AI tools.}
OpenAI Codex was used extensively to develop the Lean formalization
from a Japanese mathematical draft, draft the exposition and prepare
the reproducibility checks. The Hexagon record also lists OpenAI
ChatGPT. OpenAI Codex assisted with this editorial revision, including
the account of the two versions and the comparison with the matching
algorithms. The formal verification applies to the
Lean statements. The interpretation of the computational model and
the mathematical exposition remain matters for scholarly review.

\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt plus 1pt}

\bibitem{Lean}
L.~de Moura and S.~Ullrich.
The Lean 4 theorem prover and programming language.
In \emph{Automated Deduction -- CADE 28}, LNCS 12699,
pp.~625--635, Springer, 2021.
\doi{10.1007/978-3-030-79876-5_37}.

\bibitem{Edmonds}
J.~Edmonds.
Matroid intersection.
\emph{Annals of Discrete Mathematics} 4 (1979), 39--49.
\doi{10.1016/S0167-5060(08)70817-3}.

\bibitem{Ene}
A.~Ene and H.~L.~Nguyen.
A faster scaling algorithm for maximum weight matroid intersection.
Preprint, 2026.
\href{https://arxiv.org/abs/2611.15822v1}{arXiv:2611.15822v1}.

\bibitem{Eppstein}
D.~Eppstein.
Fast hierarchical clustering and other applications of dynamic closest pairs.
\emph{ACM Journal of Experimental Algorithmics} 5 (2000), article 1.
\doi{10.1145/351827.351829}.

\bibitem{Frank}
A.~Frank.
A weighted matroid intersection algorithm.
\emph{Journal of Algorithms} 2(4) (1981), 328--336.
\doi{10.1016/0196-6774(81)90032-8}.

\bibitem{Furue}
H.~Furue and H.~Hirai.
On a weighted linear matroid intersection algorithm by deg-det computation.
Preprint, 2019, revised 2020.
\href{https://arxiv.org/abs/1908.11529v2}{arXiv:1908.11529v2}.

\bibitem{GabowXu}
H.~N.~Gabow and Y.~Xu.
Efficient theoretic and practical algorithms for linear matroid intersection problems.
\emph{Journal of Computer and System Sciences} 53(1) (1996), 129--147.
\doi{10.1006/jcss.1996.0054}.

\bibitem{Harvey}
N.~J.~A.~Harvey.
\href{https://www.cs.ubc.ca/~nickhar/papers/WMI/WMI.pdf}{An algebraic algorithm for weighted linear matroid intersection}.
In \emph{Proceedings of the Eighteenth Annual ACM--SIAM Symposium on
Discrete Algorithms (SODA)}, pp.~444--453, 2007.

\bibitem{HKK}
C.-C.~Huang, N.~Kakimura and N.~Kamiyama.
Exact and approximation algorithms for weighted matroid intersection.
\emph{Mathematical Programming} 177 (2019), 85--112.
\doi{10.1007/s10107-018-1260-x}.

\bibitem{Lawler}
E.~L.~Lawler.
Matroid intersection algorithms.
\emph{Mathematical Programming} 9 (1975), 31--56.
\doi{10.1007/BF01681329}.

\bibitem{Mathlib}
The mathlib Community.
The Lean mathematical library.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference
on Certified Programs and Proofs (CPP)}, pp.~367--381, 2020.
\doi{10.1145/3372885.3373824}.

\bibitem{Matoya}
K.~Matoya.
Deterministic weighted linear matroid intersection on a word RAM.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.04348v2}{hexagon:2612.04348v2}.

\bibitem{OAI}
OpenAI.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/107.md}{Exact square and rectangular matrix multiplication exponents over every field}.
Lean formalization, 2026. Revision \code{0a7d702ba75d},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/LinearAlgebra/MatrixExponent/Integral/UpperBound.lean}{\code{MatrixExponent/Integral/UpperBound.lean}}.

\bibitem{Schrijver}
A.~Schrijver.
\emph{Combinatorial Optimization: Polyhedra and Efficiency}.
Algorithms and Combinatorics 24, Springer, 2003, Chapter~41.

\bibitem{Tardos}
\'E.~Tardos.
A strongly polynomial algorithm to solve combinatorial linear programs.
\emph{Operations Research} 34(2) (1986), 250--256.
\doi{10.1287/opre.34.2.250}.

\bibitem{Terao}
T.~Terao.
Faster approximate linear matroid intersection.
In \emph{20th Scandinavian Symposium on Algorithm Theory
(SWAT)}, LIPIcs 370, article 39, 2026.
\doi{10.4230/LIPIcs.SWAT.2026.39}.

\bibitem{TeraoQuery}
T.~Terao.
Weighted matroid intersection in $n^{1+o(1)}\sqrt{r}\log(W)$ independence queries.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.02222v1}{hexagon:2612.02222v1}.

\bibitem{Tunc}
B.~Tunc.
Optimal bilinear rank and fast circuits for thin matrix products.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.03138v1}{hexagon:2612.03138v1}.

\bibitem{Bipartite}
K.~Matoya.
Strongly polynomial weighted bipartite matching in $O(m\sqrt n)$ operations.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.05948v2}{hexagon:2612.05948v2}.

\bibitem{Isolation}
K.~Matoya.
Strongly polynomial weighted bipartite matching in
$O_\varepsilon(m^{1+\varepsilon})$ operations by binary isolation.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.06996v1}{hexagon:2612.06996v1}.

\end{thebibliography}
\endgroup
\end{document}